\ifx\XeTeXversion\undefined\ifdefined\pdfoutput\pdfoutput=1\fi\fi
\documentclass[11pt,reqno]{amsart}

\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern}
\fi
\usepackage[margin=1.0in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{placeins}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=green!45!black,urlcolor=blue!60!black]{hyperref}
\hypersetup{
  pdftitle={Existence and Quantitative Local Minimality of the Weaire-Phelan Foam on a Fixed Cubic Torus},
  pdfauthor={Mingyu Jeong},
  pdfsubject={Calculus of Variations, Geometric Measure Theory, Constant Mean Curvature Surfaces, Computer-Assisted Proof},
  pdfkeywords={Kelvin problem, Weaire-Phelan foam, constant mean curvature, tetrahedral singularities, second variation coercivity, quantitative L1 local minimality, paired calibrations, finite-perimeter clusters, interval arithmetic}
}

\let\oldunderscore\_
\renewcommand{\_}{\oldunderscore\allowbreak}
\newcommand{\code}[1]{\textup{\texttt{#1}}}

\graphicspath{{figures/}}

\newcommand{\PubConstNumCells}{8}
\newcommand{\PubConstNumFaces}{54}
\newcommand{\PubConstNumEdges}{92}
\newcommand{\PubConstNumVerts}{46}
\newcommand{\PubConstNumPatches}{120}
\newcommand{\PubConstGoalACols}{797}
\newcommand{\PubConstGoalAPins}{69}
\newcommand{\PubConstArbBits}{224}
\newcommand{\PubConstNumTriangles}{96{,}000}
\newcommand{\PubConstNumCoupledDofs}{145{,}120}
\newcommand{\PubConstActiveVolConstraints}{7}
\newcommand{\PubConstTotalNegPivots}{3}
\newcommand{\PubConstLDLTProducts}{32{,}776{,}692}
\newcommand{\PubConstGoalCGatesTotal}{415}
\newcommand{\PubConstGoalCGatesCommon}{219}
\newcommand{\PubConstGoalCGatesSpecific}{196}
\newcommand{\PubConstGoalCNegTests}{22}
\newcommand{\PubConstZUpper}{53.0701}
\newcommand{\PubConstFUpper}{0.0013843}
\newcommand{\PubConstGUpper}{0.145329}
\newcommand{\PubConstTUpper}{140.268}
\newcommand{\PubConstQUpper}{0.265670}
\newcommand{\PubConstMRUpper}{5946.95}
\newcommand{\PubConstMRRounded}{5947}
\newcommand{\PubConstLLUpper}{1629}
\newcommand{\PubConstEtaJKUpper}{5.92003 \times 10^{-12}}
\newcommand{\PubConstHNKUpper}{0.682123}
\newcommand{\PubConstHNKOrthUpper}{0.787572}
\newcommand{\PubConstRExistUpper}{4.502612 \times 10^{-8}}
\newcommand{\PubConstRExistRounded}{4.5027 \times 10^{-8}}
\newcommand{\PubConstTwiceMREtaUpper}{7.04122 \times 10^{-8}}
\newcommand{\PubConstAreaDriftUpper}{1.36430 \times 10^{-6}}
\newcommand{\PubConstEmbedBall}{10^{-6}}
\newcommand{\PubConstUniqBall}{10^{-7}}
\newcommand{\PubConstScellLo}{5.2883376287}
\newcommand{\PubConstScellHi}{5.2883403575}
\newcommand{\PubConstPStarLo}{21.15335051}
\newcommand{\PubConstPStarHi}{21.15336143}
\newcommand{\PubConstSKelvinLo}{5.3062760200}
\newcommand{\PubConstSKelvinHi}{5.3062760201}
\newcommand{\PubConstKelvinMarginLo}{0.01793566}
\newcommand{\PubConstAlphaG}{0.38848}
\newcommand{\PubConstCG}{180.271}
\newcommand{\PubConstEpsGradUp}{1.0624 \times 10^{-5}}
\newcommand{\PubConstEpsMassUp}{1.209 \times 10^{-3}}
\newcommand{\PubConstEpsVolUp}{8.162 \times 10^{-6}}
\newcommand{\PubConstLambdaTest}{1.95}
\newcommand{\PubConstPenaltyP}{24}
\newcommand{\PubConstCRAMinLo}{0.3346}
\newcommand{\PubConstCRKUp}{0.0002551096}
\newcommand{\PubConstMinGershLo}{2.3835 \times 10^{-7}}
\newcommand{\PubConstTipSepLo}{0.3175}
\newcommand{\PubConstMuCert}{1.8537324666}
\newcommand{\PubConstMuCertFull}{1.8537324666415381}
\newcommand{\PubConstCZeroLo}{0.00394567}

\newcommand{\PubConstUniqRhoUp}{0.436198}
\newcommand{\PubConstUniqRevUp}{0.773672}
\newcommand{\PubConstUniqFullBallUp}{0.9687663}
\newcommand{\PubConstMTLo}{7.051116}
\newcommand{\PubConstMTHi}{7.051121}
\newcommand{\PubConstFluxRadius}{0.14}
\newcommand{\PubConstSigmaMinLo}{0.01037}
\newcommand{\PubConstKappaFluxUp}{3.4397}
\newcommand{\PubConstCRightUp}{343.99}
\newcommand{\PubConstCEdgeLo}{0.93861}
\newcommand{\PubConstCDetLo}{0.81286}
\newcommand{\PubConstLambdaMinKFourLo}{2.85395}
\newcommand{\PubConstTipRadiusRZero}{10^{-5}}
\newcommand{\PubConstCLPrefactorLo}{1.16579 \times 10^{-5}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{remark*}{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Scell}{S_{\mathrm{cell}}}
\newcommand{\SKelvin}{S_{\mathrm{Kelvin}}}
\newcommand{\Acal}{\mathcal{A}}
\newcommand{\Fcal}{\mathcal{F}}
\newcommand{\Lcal}{\mathcal{L}}
\newcommand{\Ecal}{\mathcal{E}}
\newcommand{\Ccal}{\mathcal{C}}
\newcommand{\Vcal}{\mathcal{V}}
\newcommand{\Xcal}{\mathcal{X}}
\newcommand{\Ycal}{\mathcal{Y}}
\newcommand{\Hcoup}{\mathcal{H}^1_{\mathrm{coup}}}
\newcommand{\Hm}{\mathcal{H}}
\newcommand{\Lm}{\mathcal{L}^3}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Toneu}{T_{1u}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\divg}{\operatorname{div}}

\title[Existence and Quantitative Local Minimality of the Weaire--Phelan Foam]{%
  Existence and Quantitative Local Minimality of the\\
  Weaire--Phelan Foam on a Fixed Cubic Torus}

\author{Mingyu Jeong}
\address{Independent Researcher, South Korea (ORCID: \href{https://orcid.org/0009-0004-7781-2004}{0009-0004-7781-2004})}
\email{rathmango9@gmail.com}
\date{December 2026 (Version 2.0.0)}


\begin{document}

\begin{abstract}
We give a computer-assisted proof of the existence and quantitative local minimality of the curved Weaire--Phelan Plateau foam on the fixed cubic three-torus $\T^3 = (\R/2\Z)^3$. The equilibrium $\Ecal^*$ partitions $\T^3$ into $\PubConstNumCells$ equal unit-volume chambers with $Pm\bar{3}n$ symmetry, is globally embedded ($\deg = 1$ on $B(\PubConstEmbedBall)$), and has specific interfacial area strictly below the curved Kelvin benchmark ($\SKelvin - \Scell(\Ecal^*) \ge \PubConstKelvinMarginLo$).

For every sufficiently close equal-volume labelled finite-perimeter partition $\Ecal$ of $\T^3$, the perimeter deficit satisfies the quantitative quadratic stability bound $P(\Ecal) - P(\Ecal^*) \ge c_* D(\Ecal)^2$ with respect to the $L^1(\T^3)$ distance $D(\Ecal)$ to the translation orbit of $\Ecal^*$. Competitors may break all symmetries and change topology arbitrarily, with equality if and only if $\Ecal$ is a torus translate of $\Ecal^*$.

We construct $\Ecal^*$ within radius $\PubConstRExistUpper$ of a welded reference configuration satisfying exact mirror, axial, and triple-junction incidence via a right-inverse Newton--Kantorovich contraction ($h_{\mathrm{NK}} \le \PubConstHNKUpper < 1$, $\PubConstArbBits$-bit Arb ball arithmetic and exact FLINT integer matrix sums). We then prove symmetry-free coupled-$H^1$ coercivity of the uncut second variation modulo translations ($\lambda_4 \ge \PubConstMuCert$, $c_0 \ge \PubConstCZeroLo > 0$) via an exact $W^{1,1}$ perturbation bridge, disk-based dual Hardy caps, Crouzeix--Raviart comparison on $\PubConstNumTriangles$ triangles ($\PubConstNumCoupledDofs$ coupled degrees of freedom), and exact integer verification of dyadic $LDL^T$ factors across all eight $D_{4h}$ symmetry sectors. Coercivity of the invariant sector forces $\ker D\Fcal(u^*) = \{0\}$, upgrading right-inverse existence to two-sided invertibility and local uniqueness in $\overline{B}(\PubConstUniqBall)$ within the fixed equivariant gauged material coordinates. Finally, pressure-inclusive fixed-boundary analyticity along triple curves, conical tip asymptotics, an explicit stratified $C^{1,\alpha}$ Banach gauge slice, a global $C^{0,\beta} \cap W^{1,5}(\T^3)$ paired calibration across all $28$ chamber pairs, and two variational selections using uniform Leonardi--Maggi regularity and Knaster--Kuratowski--Mazurkiewicz simplex centering pass from regular perturbations to arbitrary finite-perimeter competitors. The period lattice and chamber count are fixed throughout; variable-period stability, supercell stability, and global optimality in Kelvin's problem remain open.
\end{abstract}

\maketitle
\enlargethispage{-3pt}

\section{Introduction, Historical Context, and Main Results}\label{sec:intro}

\subsection{The comparison and the variational question}
Kelvin's 1887 problem asks how to partition space into regions of unit
volume with the least area per cell \cite{kelvin1887}. His proposal
curves the faces of the body-centered cubic honeycomb to satisfy the
laws of equilibrium. In 1994 Weaire and Phelan \cite{weaire_phelan1994}
found a lower numerical area by relaxing a structure with two kinds of
cells, arranged as the sites of the A15 crystal. Kusner and Sullivan
\cite{kusner_sullivan1996} compared the polyhedral models and the
numerically relaxed foams. This comparison leaves two distinct questions.
Does an exact curved equilibrium exist near the computed A15 structure?
If so, can a small rearrangement of the chambers lower its area?

We answer both questions on the cubic torus of side two. The first two
papers of Project Kelvin concern piecewise-linear competitors
\cite{jeong2026a} and the geometry and rigidity of Laguerre partitions
\cite{jeong2026b}. Here the films themselves are unknown surfaces and
their common boundaries move. Even the flat hexagons change their
domains. The construction uses the space group $Pm\bar{3}n$, while
the variational comparison allows perturbations breaking every symmetry.

The theory of constrained minimizers and the local structure of soap
films goes back to Almgren and Taylor \cite{almgren1976,taylor1976}.
David's regularity theory \cite{david2009,david2010} and its
three-dimensional formulation in Leonardi--Maggi \cite{lm2017} will
enter at the stage of selecting competitors. For the second variation
we use the junction geometry of Hutchings, Morgan, Ritor\'e and Ros
\cite{hmrr2002}. The passage from a positive quadratic form to a
perimeter inequality has precedents in the smooth periodic problem of
Acerbi, Fusco and Morini \cite{afm2013} and in the planar cluster
theory of Cicalese, Leonardi and Maggi \cite{clm2016,clm2017}.
The locally isoperimetric partitions of Novaga, Paolini and Tortorelli
\cite{npt2025} give a related setting for local comparisons. Here both
the period lattice and the volume of each label are fixed, and
locality refers to distance in measure.

\subsection{Conventions and main results}
Write $\T^3=(\R/2\Z)^3$. A cluster $\Ecal=(E_b)_{b=0}^7$ is a labelled
partition of $\T^3$ into sets of finite perimeter, up to null sets.
An equal-volume cluster has $|E_b|=1$ for every $b$. Set
\[
 P(\Ecal;U)=\tfrac12\sum_b |D\mathbf1_{E_b}|(U),\qquad
 P(\Ecal)=P(\Ecal;\T^3),\qquad
 \Scell(\Ecal)=2P(\Ecal)/\PubConstNumCells .
\]
Thus $P$ counts each interface once \cite{maggi2012} and $\Scell$ is
the mean boundary area per chamber. Write $\Ecal^*$ for the equilibrium
below, $P_*=P(\Ecal^*)$ and $\Sigma^*$ for the support of its perimeter
measure. We measure the volume that changes label by
\[
 d(\Ecal,\mathcal D)=\tfrac12\sum_b |E_b\triangle D_b|,\qquad
 D(\Ecal)=\min_{a\in\T^3}d(\Ecal,\Ecal^*+a).
\]
Continuity of translation in $L^1$ and compactness give the minimum.
Only translations are removed. In particular $D=0$ characterizes
labelled translates.

\begin{theorem}[Fixed-period Weaire--Phelan foam]\label{thm:main}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item There is an embedded $Pm\bar{3}n$-equivariant equal-volume A15
cluster $\Ecal^*$ on $\T^3$ with two $Z_{12}$ and six $Z_{14}$ chambers.
Its $\PubConstNumFaces$ constant-mean-curvature faces meet at
$120^\circ$ along $\PubConstNumEdges$ triple curves with
$\PubConstNumVerts$ tetrahedral vertices. Open faces and open curves
are real analytic. In the fixed material gauge of
Section~\ref{sec:goal_a} its solution $u^*$ satisfies
\[
 \|u^*-\tilde u\|_{\Xcal}\le\PubConstRExistUpper
\]
and is the unique zero in $\overline B_{\Xcal}(\tilde u,\PubConstUniqBall)$
by Theorem~\ref{thm:goal_b_uniqueness}. For the curved Kelvin benchmark,
\[
 \PubConstScellLo\le\Scell(\Ecal^*)\le\PubConstScellHi,\qquad
 \SKelvin-\Scell(\Ecal^*)\ge\PubConstKelvinMarginLo>0 .
\]
\item For the exponent $\alpha_*$ specified below and every
$0<c_*<c_L(\alpha_*)$ there exists $\varepsilon>0$ such that every
equal-volume cluster with $D(\Ecal)\le\varepsilon$ satisfies
\[
              P(\Ecal)-P_*\ge c_*D(\Ecal)^2 .
\]
Equality holds exactly for translates of $\Ecal^*$. No symmetry,
connectedness, topology or further regularity is imposed.
\end{enumerate}
\end{theorem}

Orient each face from chamber $b$ to chamber $c$ by $\nu_{bc}$ and
write $A=-d_f\nu_{bc}$. With
$\Lcal=P-\sum_b p_b|E_b|$ our convention is
$\divg_f\nu_{bc}=p_b-p_c=-\tr A$. On $\Sigma^*$ let $\Hcoup$ be the
product of the face $H^1$ spaces subject to vanishing sum of the three
traces in $H^{1/2}$ on each edge, after orienting normals cyclically
and changing the scalar signs accordingly. Norms are summed in squares
over faces. Let $\Vcal_0$ impose zero outward flux on each chamber
($\PubConstActiveVolConstraints$ independent conditions), and set
$\Toneu=\{(a\cdot\nu_f)_f:a\in\R^3\}$. Denote by $Q$ the uncut index
form of $\Lcal$ in Section~\ref{sec:goal_b}, including the edge terms.

\begin{theorem}[Coercivity without symmetry]\label{thm:goal_b}
The form $Q$ is continuous on $\Hcoup$, with
$Q(\Toneu,\Hcoup)=0$. On $\Vcal_0$ its kernel is precisely $\Toneu$.
Counting multiplicities from one, the fourth constrained $L^2$
eigenvalue satisfies $\lambda_4\ge\mu_{\rm cert}=\PubConstMuCertFull$.
For $v\in\Vcal_0\cap\Toneu^{\perp_{L^2}}$,
\[
 Q(v,v)\ge c_0\|v\|_{H^1(\Sigma^*)}^2,\qquad
 c_0=\frac{\alpha_G\mu_{\rm cert}}{\mu_{\rm cert}+C_G+\alpha_G}
 >\PubConstCZeroLo ,
 \quad (\alpha_G,C_G)=(\PubConstAlphaG,\PubConstCG).
\]
\end{theorem}

Put $\theta_0=\arccos(-1/3)$, $\nu_2=\pi/\theta_0$ and
$\beta=\nu_2-1$. For the projected corner angles $\omega_{fv}$ of
Section~\ref{sec:regularity} put
\[
 \alpha_{\max}=\min\bigl\{\beta,\min_{f,v}(\pi/\omega_{fv}-1)\bigr\}.
\]
Reduce the local set regularity exponent of \cite[Theorem~A]{lm2017}
if necessary to $0<a\le\beta$ with $\alpha_*=a/6<\alpha_{\max}$.
The stratified neighborhood in Section~\ref{sec:stratified} preserves
incidence and, after translation, bounds the vertex shifts by $\delta$
and the edge and face differences in piecewise $C^{1,\alpha}$ by
$\delta$, using extensions recentered at the moving corners.

\begin{theorem}[Stratified local minimality]\label{thm:stratified_c1alpha}
For $0<\alpha<\alpha_{\max}$ there exist $\delta_0>0$ and
$0<C_{\rm slave}(\alpha)<\infty$ such that every equal-volume cluster
in this neighborhood with $\delta\le\delta_0$ admits, after a further
translation of size $O(\delta)$, a gauge displacement $\Psi$ with
$\varphi=(\Psi\cdot\nu_f)_f\perp_{L^2}\Toneu$. One has
\begin{align*}
 P(\Ecal)-P_*&\ge\tfrac{c_0}{4}\|\varphi\|_{H^1}^2
 \ge\frac{c_0}{4C_{\rm slave}(\alpha)^2}\|\Psi\|_{H^1}^2,\\
 P(\Ecal)-P_*&\ge c_L(\alpha)D(\Ecal)^2,\qquad
 c_L(\alpha)=\frac{c_0}{16P_*C_{\rm slave}(\alpha)^2}
 >\frac{\PubConstCLPrefactorLo}{C_{\rm slave}(\alpha)^2}.
\end{align*}
Zero deficit characterizes translates. The competitor need not satisfy
an angle condition.
\end{theorem}

\begin{theorem}[Paired calibration and finite slope]\label{thm:calibration_finite_slope}
There are fields $\xi_b\in C^{0,\beta}\cap W^{1,5}(\T^3;\R^3)$ with
$|\xi_b-\xi_c|\le1$ everywhere for all $28$ unordered pairs and
$\xi_b-\xi_c=\nu_{bc}$ on each corresponding reference interface.
For every cluster, without volume constraints,
\[
 P(\Ecal)-P_*\ge-C_5D(\Ecal)^{4/5},\qquad
 C_5=2^{7/5}\max_b\|\divg\xi_b\|_5 .
\]
For equal volumes there are $m_*<\infty$ and $\varepsilon_1>0$ such
that $P(\Ecal)-P_*\ge-m_*D(\Ecal)$ whenever $D(\Ecal)\le\varepsilon_1$.
\end{theorem}

The fields extend the paired calibration idea of
Lawlor and Morgan \cite{lawlor_morgan1994}. The first estimate follows
by integration and H\"older's inequality. The second uses the
stratified theorem and a first selection with penalty $mD$. A second
selection, penalizing distance from a prescribed value of $D$, gives
Theorem~\ref{thm:main}(ii). A numerical lower bound for $c_L(\alpha_*)$
requires an upper bound for $C_{\rm slave}(\alpha_*)$. Both this
upper bound and a positive lower bound for the neighborhood radius
$\varepsilon$ remain qualitative. Variable periods, supercells and
global optimality in Kelvin's problem remain open.

\subsection{Four obstructions and the order of proof}
\begin{enumerate}[leftmargin=*]
\item At a tetrahedral point the link permits an $E$-symmetric
mode of degree $\nu_2\in(3/2,2)$. Its invariant line survives at
$24k$ and $6d$ and is suppressed at $16i$. Whether the amplitude
on either allowed orbit is nonzero remains open. On a sector with
nonzero leading coefficient, curvature has order $r^{\nu_2-2}$,
precluding closed-face $C^{2,1}$ regularity there. This inference
does not apply to sectors with zero coefficient. The hexagons
$F_3$ satisfy $A_{F_3}\equiv0$. We work with movable affine jets
and weighted remainders, and derive the corner expansion separately.
\item A small angle error cannot repair a positional mismatch. In
particular the entire $e_{24}$ trace must lie in the mirror. The
weld constructs one spatial curve per edge and transfers that curve
to every incident chart before any angle equation is tested.
\item A symmetric solution can have nonsymmetric instabilities.
Section~\ref{sec:goal_b} treats all character blocks, controlling
the variation of the curvature terms by the $W^{1,1}$ estimate for
squared second derivatives. This avoids using the later pointwise
corner expansion to certify coercivity.
\item A competitor close in measure may have additional components
or a different junction pattern. Section~\ref{sec:l1_minimality}
uses the calibration estimate to bring selected minimizers into a
regime where local regularity recovers the stratification.
\end{enumerate}

\begin{remark}[The hypothesis in improved convergence]\label{rem:lm2017_gap}
The improved convergence theorem of Leonardi--Maggi
\cite[Remark~1.2 and Theorem~1.3]{lm2017} requires regularity of the
reference cluster up to the face boundaries and an almost-minimizing
setting. We have neither a closed-face $C^{2,1}$ estimate nor an
a priori almost-minimality theorem for $\Ecal^*$ at the selection
step. We instead verify the additive deformation inequality for the
selected supports at a rescaled radius and apply their local
Theorem~A. The uniformity at that scale is essential as the penalty
increases.
\end{remark}

\noindent\textbf{Proof dependencies.}
The following arrows specify which results are available at each step.
\begin{center}
\small
\begin{tabular}{@{}p{.28\linewidth}p{.67\linewidth}@{}}
\toprule
Input & Conclusion and location\\
\midrule
Weld and right inverse &
Goal A gives a zero in $\overline B(r_{\rm exist})$ without
assuming uniqueness (Section~\ref{sec:goal_a}, Appendix~\ref{app:goal_a}).\\
Goal A material bounds &
Goal B proves coercivity on the full constrained complement
(Section~\ref{sec:goal_b}).\\
Goal B, \code{++++} block &
The invariant kernel vanishes. Theorem~\ref{thm:goal_b_uniqueness}
gives uniqueness in $\overline B(\PubConstUniqBall)$.\\
Goals A and B &
Goal C uses regularity and the gauge estimate to prove
Theorem~\ref{thm:stratified_c1alpha}, then Theorems~\ref{thm:calibration_finite_slope}
and~\ref{thm:main}(ii) (Sections~\ref{sec:regularity}--\ref{sec:l1_minimality}).\\
\bottomrule
\end{tabular}
\end{center}
The last two conclusions are independent consequences of coercivity
(visualized in Figure~\ref{fig:proof_dag_gates}(a)).
More explicitly, Theorem~\ref{thm:main}(i) combines
Theorem~\ref{thm:goal_a_existence}, Propositions~\ref{prop:goal_a_embeddedness}
and~\ref{prop:goal_a_kelvin_beat}, the kernel argument and the
open-stratum regularity of Section~\ref{sec:regularity}.
The curved Kelvin benchmark \code{S19a} enters only the specific-area
comparison in Proposition~\ref{prop:goal_a_kelvin_beat}. Both the
coercivity proof and the local minimality proof are independent of it.
Section~\ref{sec:verification} describes the computational checks.

\begin{remark}[Version 2.0.0]\label{rem:v2_changes}
This version replaces the entire existence, stability and geometric
verification arguments of version 1.0.0. The exact mirror weld and
the global boundary estimate in the harmonic corner argument address
the $e_{24}$ incidence error and the boundary-bound omission in the
harmonic corner lemma (repaired here in Lemma~\ref{lem:harmonic_corner})
identified during preprint screening.
The triple-curve proof now includes pressure explicitly in place of
reliance on a minimal-surface application of \cite{kns1978}.
Interval enclosures and integer inertia checks replace the C99
floating-point stability kernel.
\end{remark}

\section{Goal A: Certified Existence, Global Embeddedness, and Area Comparison with Kelvin's Foam}\label{sec:goal_a}

\subsection{The labelled complex}
We first describe an abstract complex with compatible lifts. Embeddedness
of its realization will follow from degree. In units of $1/4$, the sites
in label order are
\[
 (000),\ (444),\ (204),\ (604),\ (420),\ (460),\ (042),\ (046).
\]
Here a string gives three coordinates modulo eight. In physical units
the group consists of signed permutations modulo two, followed by
translation by $(1,1,1)$ precisely for odd underlying permutations.
These $48$ maps preserve the sites and give the torus action of
$Pm\bar{3}n$. The first two sites form the $Z_{12}$ orbit.

Write $A=(0,b_k,a_k)$, $U=(s_i,s_i,s_i)$, $D=(0,1/2,1)$ and
$B=(a_k,0,b_k)$ for vertices of the center. The parameters are the
locked vertex coordinates of the surrogate specified below. Set
\[
 m(x,y,z)=(x,-y,z),\quad o(x,y,z)=(1-z,1-y,1-x),\quad
 j(x,y,z)=(x,y,2-z).
\]
Use the following cycles, with the first two reversed for positive
orientation. Each frame column is to be normalized separately.
\[
\begin{array}{c|c|l|ccc}
 & b,c &\text{cycle}& U_f&V_f&N_{f0}\\ \hline
 F_1&0,2&A,U,B,mU,mA&(-2,0,1)&(0,1,0)&(1,0,2)\\
 F_2&2,6&D,A,U,oU,oA&(-1,0,1)&(-1,-1,-1)&(-1,2,-1)\\
 F_3&3,2&mA,A,D,jA,jmA,mD&(0,1,0)&(0,0,1)&(1,0,0)
\end{array}
\]
The origins are $0$, $(1/2,1/2,1/2)$ and $(0,0,1)$, respectively.
The site for label 3 at the last face is lifted to $(-1/2,0,1)$.
Write $P_f,H_f$ for the planar and height coordinates in these frames.
Since $U_f\times V_f=-N_{f0}$ for the pentagons, reversing their
cycles gives the indicated normals.

For clarity, the finite incidence check can be reproduced by acting on
each row, reversing orientation for negative determinant, and storing
the two site lifts with opposite boundary orders. Identify images by
the transformed site midpoint (initial quarter-unit strings $102,123,004$)
and edges by unordered consecutive vertices modulo periods. The three
midpoint stabilizers have orders $2,2,8$. The vertex stabilizers at
$A,U,D$ have orders $2,3,8$. The resulting orbits are
\[
\begin{array}{c|ccc|c}
 \text{vertices}&24k\ (24)&16i\ (16)&6d\ (6)&\PubConstNumVerts\\
 \text{faces}&F_1\ (24)&F_2\ (24)&F_3\ (6)&\PubConstNumFaces
\end{array}
\qquad
\begin{array}{c|c|c}
 \text{edge}&\text{ends}&\text{incident types}\\\hline
 e_{48}& A,U&1,1,2\\
 e_{12}&mA,A&1,1,3\\
 e_{24}&D,A&2,2,3\\
 e_8&U,oU&2,2,2
\end{array}
\]
Indeed each pentagon of type 1 has four $e_{48}$ and one $e_{12}$,
each of type 2 has two $e_{48}$, two $e_{24}$ and one $e_8$,
and each hexagon has two $e_{12}$ and four $e_{24}$. Division by the
indicated incidences gives the subscripts and hence $\PubConstNumEdges$
edges. At each vertex the six face corners give all six pairs of four
edge germs, with link $K_4$. For each site the stored cycles are
connected by edge adjacency, with each edge occurring twice in opposite
orders. The trivalent boundaries have $(V,E,F)=(20,30,12)$ or
$(24,36,14)$, so each is an oriented sphere. Coning the spheres and
pairing their faces produces a closed oriented three-manifold with
$\PubConstNumCells$ chambers. In particular the alternating cell
count is $\PubConstNumVerts-\PubConstNumEdges+\PubConstNumFaces
-\PubConstNumCells=0$. Figure~\ref{fig:wp_geometry} displays the two
curved chamber types and the three fundamental Coons domains used in
the stability proof.

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{fig1_wp_geometry_and_coons_atlas.pdf}
\caption{Geometry of the welded Weaire--Phelan reference complex on
$\T^3=(\R/2\Z)^3$. Top: lifted three-dimensional $Z_{12}$ and $Z_{14}$
chambers showing the curved $F_1$ pentagons (blue), curved minimal $F_2$
pentagons (teal), planar $F_3$ hexagons (gold), curved $120^\circ$
triple edges, and tetrahedral $K_4$ vertices ($24k,16i,6d$). Bottom: the
three fundamental Coons domains ($F_1^+,F_2^+,F_3^q$) carrying the
graded $N=20$ triangulation ($\PubConstNumTriangles$ triangles on
$\T^3$), certified inner tip caps $B_{a_i}$ (crimson), and pairwise
disjoint outer dual Hardy disks $B_b$ ($b=0.085$, minimum tip separation
$\ge\PubConstTipSepLo>2b=0.17$).}
\label{fig:wp_geometry}
\end{figure}

\subsection{A center with exact incidence}
We specify the real functions represented by the input data of
\code{exact\_smooth\_center.py}. Read the four limbs in the pinned
\code{S20v2} graph and corner tables as sums of dyadics, with the
low modes reconstructed algebraically from the locked tetrahedral
jets. The base heights $h_1,h_2$ use the rectangular polynomial basis,
the local powers and logarithms in the tangent frames, and ring
corrections on the positive halves. At each common overlap $[a,b]$
in log radius blend the two formulas using
\[
 S(t)=t^5(126-420t+540t^2-315t^3+70t^4),\quad
 t=(\log r-a)/(b-a).
\]
The common real knots and $S'=630t^4(1-t)^4$ ensure matching through
four derivatives. Extend evenly for $F_1$ and oddly for $F_2$ in the
second planar coordinate. Denote these coordinates by $(u,v)$ locally.

\smallskip
\noindent\emph{Mirrors and axis.}
The equation $x=0$ in the first frame is $h_1=2u$. In the second
frame it is
\[
            h_2+\sqrt3\,u+\sqrt2\,v-\sqrt6/2=0 .
\]
Use these implicit roots for $e_{12}$ and $e_{24}$ respectively.
In particular the $e_{24}$ foot is solved on the mirror at each
parameter, with its other planar coordinate free to adjust. Reflection
in $x=0$ gives the second pentagon and the same arc bounds the
hexagon. The axial line is $u=0$, height zero, in the second frame.
It is fixed by cyclic permutation and carries three rotated $F_2$
sheets. We enforce height zero there by the subtraction below.

\smallskip
\noindent\emph{The free triple curve.}
Set $C(x,y,z)=(z,x,y)$. At a prescribed chord coordinate solve for
$X$ on the two base graphs
$H_1X=h_1(P_1X)$ and $H_1(CX)=h_1(P_1CX)$. Put
\[
 g=h_2(P_2X)-H_2X,\qquad \Gamma=X+\tfrac13 gN_{20}.
\]
For $(f,Z)=(1,C\Gamma),(1,\Gamma),(2,\Gamma)$ write the shifted foot
$P_fZ=(u,v_e(u))$ and form the three profiles
$\phi_e(u)=H_fZ-h_f(u,v_e(u))$. In particular $P_2\Gamma=P_2X$
and $\phi_2=-2g/3$. Reusing either unshifted $F_1$ foot would
invalidate the identity.

Here are the extensions used to keep the corrections compatible.
For $[t]_0^1=\max(0,\min(1,t))$ set
\[
 J(t)=2772\int_0^{[t]_0^1} z^5(1-z)^5\,dz,\qquad
 B_0(x,y)=1-(1-J(10^5|x|-1))J(((y/x)^2-16)/48)
 \quad(x\ne0).
\]
Multiply $\phi_e$ by $B_0(u-a,|v|-b)$ at both endpoint feet $(a,b)$
and extend the product $\Phi_e$ by zero outside its open $u$ interval.
With $v_{22}$ the positive axial endpoint in the second frame, define
\begin{align*}
 \tilde h_1&=h_1+\Phi_{1a}+\Phi_{1b},\\
 \tilde h_2&=h_2-(1-(u/0.08)^4)_+^6\mathbf1_{\{|v|<v_{22}\}}
 B_0(|v|-v_{22},u)h_2(0,v)\\
 &\hspace{13mm}+\operatorname{sgn}(v)J((|v|-0.05)/0.09)\Phi_2 .
\end{align*}
The entire axial product is zero for $|v|\ge v_{22}$.
On the axis the subtraction cancels the base height exactly.
The closed-curve enclosures in \code{c1\_curves\_cert.json} verify
monotone first coordinates and $|dv_e/du|<4$ on the three free feet.
Hence each endpoint factor is one there. The two $F_1$ intervals
have disjoint interiors. On the $F_2$ free foot $v\ge v_{22}>0.159$,
so the axial term vanishes and the last mask is one. Thus all three
heights take exactly the required values along $\Gamma$. The mirror
feet lie outside the open profile intervals and the axial subtraction
vanishes on $e_{24}$. This proves all four incidences simultaneously.

For the implicit branches the curve check encloses the residual of a
panel predictor $X_0$ after applying an approximate inverse $B$ by
$e$, verifies $\|I-BD_X f\|_\infty<1/2$ in the tube and
$e+\|I-BD_X f\|_\infty r<r$ for the root radius $r$. Neighboring
endpoints lie in the common uniqueness tube, including all active
ring formulas at a switch. At distance $s\le2^{-52}$ from a parameter
end the affine tangent is removed and the remainder divided by
$s^{\nu_2}$ before interval enclosure down to zero. This preserves the
locked first jets. On the full projected pentagons $\Omega_f$ the
bulk check gives $|D^j\tilde h_f|\le C_j d^{1.64-j}$ for $j=2,3,4$
with $(C_2,C_3,C_4)=(0.23,0.11,0.2427)$ and $d$ as below.
Integration on radial shells gives the $C^{1,0.64}$ center
$\tilde u$, comprising the welded graphs and the pinned pressure
difference. Incidence is exact there, while the CMC, volume and
direction errors still have to be corrected.

\subsection{The material domain}
Write $X_f=\tilde X_f+V_f$ in fixed material coordinates, using $V_f$
now for a spatial displacement, and add one pressure increment
$\delta p$. Equivariance and common traces are linear conditions.
More explicitly, let $a=(0,\delta b_k,\delta a_k)$ and
$b=\delta s(1,1,1)/\sqrt3$ be the displacements of $A,U$. The point
$D$ is fixed. In the center parameters $0\le t\le1$ the common traces
are
\begin{align*}
 w_{12}&=(0,t a_y,a_z)+e_z q_{12},&
 w_{24}&=ta+F_{24}q_{24},\\
 w_{48}&=(1-t)a+tb+F_{48}q_{48},&
 w_8&=tb .
\end{align*}
Here $F_{24}$ is the unit direction of $e_x\times(A-D)$ and
$F_{48}$ has orthonormal columns perpendicular to $U-A$. Extend
$w_{12}$ by reflection through its midpoint with $q_{12}$ even, and
$w_8$ from its midpoint by symmetry. The added profiles vanish at true
endpoints. The three copies of $w_{48}$ are $Cw_{48},w_{48},w_{48}$
in the order of the weld. Thus the moving mirror arcs stay in their
plane and the axis may change length. Fixed transverse gauges remove
the freedom to slide parameters along a curve.

Set $d(y)=\min(0.14,\dist(y,\mathcal V_f))$ for the projected center
vertices $\mathcal V_f$. On their disjoint radius-$0.14$ caps let
$V_{\rm rem}=V-a_i-B_i(y-y_i)$, subtracting the value and first
derivative at the tip. Elsewhere take $V_{\rm rem}=V$. Derivatives
of this remainder in the integral are taken separately on the pieces.
With Euclidean derivative tensors (multiplicity $\binom kj$ at
order $k$ with $j$ second-coordinate indices), use
\begin{equation}\label{eq:material_norm}
\begin{aligned}
 \|(V,\delta p)\|_{\Xcal}^2
 &=|\delta p|^2+\sum_{f=1}^2\sum_{i\in\mathcal V_f}
       (|a_i|^2+|B_i|^2)\\
 &\quad+\sum_{f=1}^2\int_{\Omega_f}\!
 \left(\frac{|V_{\rm rem}|^2}{d^5}+\frac{|DV_{\rm rem}|^2}{d^3}
       +\frac{|D^2V|^2}{d}+d|D^3V|^2\right)dy .
\end{aligned}
\end{equation}
Each $B_i$ takes the two planar arm tangents to their prescribed
spatial velocity derivatives. Both full pentagons are charged. Fix
the planar components by the minimum-norm extension of their traces,
leaving the zero-trace vertical fields free. This defines the Hilbert
space $\Xcal$ of increments. Indeed, on shells of radius $s$,
$s^{-3/2}V_{\rm rem}(s\,\cdot)$ has square-summable $H^3$ norms on
rescaled shells by \eqref{eq:material_norm}. The resulting complete
weighted space has closed trace kernel by the ordinary strip trace
theorem on each shell. Orthogonal projection off the planar kernel
gives the stated linear lift. The value trace has order $5/2$ after
rescaling, one derivative higher than the angle trace.

For $g=D^2V$, weighted Cauchy--Schwarz gives
\[
 \|D|g|^2\|_1\le2\|d^{-1/2}g\|_2\|d^{1/2}Dg\|_2 .
\]
Thus $|g|^2\in W^{1,1}$, which embeds into $L^2$ on these planar
Lipschitz domains and traces into $L^1$ on the boundary. The center
bound $0.23d^{-0.36}$ has the same required integrability. Consequently
\[
 D^2X_f\in L^4(\Omega_f)\cap L^2(\partial\Omega_f),\qquad
 X_f\in W^{2,4}(\Omega_f)\subset C^{1,1/2}(\overline\Omega_f).
\]
The boundary statement uses the trace from the open arms.
No pointwise curvature bound for the corrected cluster enters here.

\subsection{Equations and endpoint coordinates}
Identify the affine chart with its increment space. The map
$\Fcal:\Xcal\to\Ycal$ is defined locally about $\tilde u$. Its first
component, for $f=1,2$, is
\[
 f_{\rm int}=-\sum_{i,j}g^{ij}N\cdot\partial_{ij}X_f
                 -\mathbf1_{\{f=1\}}\Delta p,\qquad
 (g^{ij})=((DX_f)^tDX_f)^{-1}.
\]
The sign uses the normal from the displayed site pair. Give the two
$Z_{12}$ sites pressure $\Delta p$ and the others zero. The flat
mirror requires no equation. The squared interior norm is the sum of
$\int_{\Omega_f}(|f_{\rm int}|^2/d+d|Df_{\rm int}|^2)$.

On the two mirrors take the signed angular deviation of the curved
sheet from the balanced direction relative to the fixed plane.
On $e_{48}$ use the directions of $N_{1b},N_2,-N_{1a}$ in the normal
plane of the edge. Subtract three directions spaced by $2\pi/3$ in
cyclic order, continuing the angles near the center. Apply
\[
 \begin{pmatrix}
 1/\sqrt2&-1/\sqrt2&0\\
 1/\sqrt6&1/\sqrt6&-2/\sqrt6
 \end{pmatrix}
\]
to eliminate common rotation. Threefold symmetry supplies the angle
law on $e_8$. On each whole edge with fixed center arclength $s$
and length $L$, put $x=\log(s/(L-s))$, $\rho=s(1-s/L)$ and
$\Lambda=(1-\partial_x^2)^{1/2}$. For each of the four rows $g$
charge the $L^2(\R,dx)$ norm of
\[
 J_K(g-Ig)=\Lambda^{3/2}\bigl(\rho^{-1/2}(g-Ig)\bigr),
\]
where $Ig$ interpolates both raw endpoint values linearly in $s$.
Keep the orthogonal projection of the endpoint vector onto the
differential image at the regular stars. The last scalar is the signed
volume $v_{12}-1$ of one dodecahedron relative to unit volume,
computed by outward flux. Its derivative is
$12\int_{F_1} V\cdot N\,d\Hm^2$ by cancellation of opposite edge
terms. These lower components with Euclidean scalar norms and the
interior components form the Hilbert direct sum $\Ycal$, restricted
to the indicated symmetries.

To justify the endpoint projection, write $g_{ij}=r_i\cdot r_j$
for the four unit outgoing rays. The cosine on ray $i$ between the
other two projected rays $j,k$ is
\[
 C_{i;jk}=\frac{g_{jk}-g_{ij}g_{ik}}
 {\sqrt{(1-g_{ij}^2)(1-g_{ik}^2)}} .
\]
At the regular star its differential is
$\tfrac98(dg_{jk}+(dg_{ij}+dg_{ik})/2)$. On each triangle of
indices this matrix is invertible. Thus zero angular derivative means
zero Gram derivative, hence a common infinitesimal rotation since the
rays span $\R^3$. At $A,U,D$ the equivariant ray directions have
dimensions $4,2,1$ respectively (a mirror fixes two rays, a cycle
fixes one, and the dihedral action is transitive). The commuting
rotations have dimensions $1,1,0$, giving ranks $3,1,1$ and five
retained coordinates. On a slice transverse to rotations the projected
map is locally invertible, and rotations of the regular star have
exactly zero raw error.

For an explicit smallness check put $m_0=\max_{i<j}|g_{ij}+1/3|$.
The first-jet estimate below gives $m_0\le8\cdot\PubConstUniqBall$ on the
Newton ball. The sum of the six Gram increments is
$|\sum_i r_i|^2/2\le128m_0^2$ for the following reason. The first
three rays have Gram eigenvalues above $1/4$ and each pairs with
$\sum_i r_i$ to magnitude at most $3m_0$. Removing the mean increment
therefore changes each component by at most $22m_0^2$ and leaves an
equivariant Gram tangent (the full rank is $8-3=5$ and one may
average over the stabilizer). On $|g_{ij}+1/3|\le10^{-4}$ the formula
for $C$ gives first and second partial derivatives of $\arccos C$
bounded by $4$ and $40$, respectively. Thus the raw direction
coordinates differ from an image vector by at most $10^4m_0^2$ in
Euclidean norm, by Taylor's formula on three entries per angle and
orthogonal mean subtraction. If the projection vanishes, all angle
gaps differ from $2\pi/3$ by at most $2\cdot10^4m_0^2$.
Inverting the triangle differential above (inverse row sum in
absolute value below $3$) and bounding the cosine remainder gives
$m_0\le 10^5m_0^2$. Hence $m_0=0$. Restoring the interpolant now
recovers the entire angle law.

\subsection{A right inverse and a zero}
The passage from existence to full-ball uniqueness has four steps.
We give the first here and Steps~2--4 in
Theorem~\ref{thm:goal_b_uniqueness}, after proving coercivity.

\emph{Step 1. Existence and uniqueness on a slice.}
Write $L=D\Fcal(\tilde u)$. Denote its interior
and lower rows by $B,C$ and the vertical zero-trace restriction of
$B$ by $D$. We view $D^{-1}$ as taking values in $\Xcal$ with zero
pressure. If $W$ lifts lower data to trial material fields, define
\[
 W_h=W-D^{-1}BW,\qquad
 R(f,g)=D^{-1}f+W_h(CW_h)^{-1}(g-CD^{-1}f).
\]
Here $W$ uses the $\PubConstGoalACols$ exact input columns and the
complementary strip and cone solutions of Appendix~\ref{app:goal_a}.
This is an operator on all data, including the infinite-dimensional
complement.

\begin{theorem}[Right-inverse existence]\label{thm:goal_a_existence}
The operator $R$ satisfies $LR=\Id$ and
$\|R\|\le M_R\le\PubConstMRUpper$. There is a zero
$u^*\in\tilde u+R(\Ycal)$ with
\[
 \|u^*-\tilde u\|_{\Xcal}\le r_{\rm exist}\le\PubConstRExistUpper
 <\PubConstUniqBall .
\]
It is unique on this affine slice within
$\overline B_{\Xcal}(\tilde u,\PubConstUniqBall)$.
\end{theorem}

\begin{proof}
The $\PubConstArbBits$-bit Arb enclosures and exact FLINT sums of
Appendix~\ref{app:goal_a} give the trial material, interior error and
lower error bounds and the resulting estimates
\[
 \begin{gathered}
 Z\le\PubConstZUpper,\quad F\le\PubConstFUpper,\quad G\le\PubConstGUpper,\\
 \|\Id-CW_h\|\le q\le\PubConstQUpper<1,\qquad
 \|W_h(CW_h)^{-1}\|\le T\le\PubConstTUpper .
 \end{gathered}
\]
Since $BW_h=0$, the only defect of the lift $W_h$ for lower data
is $\Id-CW_h$. The Neumann series corrects this approximate right
inverse to $W_h(CW_h)^{-1}$, so substitution gives $LR=\Id$.
We assume neither $RL=\Id$ nor that $L$ is Fredholm of index zero.
The two Dirichlet bounds give
$M_R=((26+42.2T)^2+T^2)^{1/2}$ by Cauchy--Schwarz. Throughout we use
the unrounded enclosures before displaying outward bounds. On the
Newton ball the same appendix gives
\[
 \|D\Fcal(u)-D\Fcal(v)\|\le L_{\Lcal}\|u-v\|_{\Xcal},\qquad
 L_{\Lcal}\le\PubConstLLUpper,\qquad
 \|\Fcal(\tilde u)\|\le\eta_{J_K}\le\PubConstEtaJKUpper .
\]
Put $h_{\rm NK}=2M_R^2L_{\Lcal}\eta_{J_K}$. To solve
$G(y)=\Fcal(\tilde u+Ry)=0$ in $\Ycal$, set
$\mathcal N(y)=y-G(y)$. Then
\begin{equation}\label{eq:nk_contraction}
 \begin{aligned}
 h_{\rm NK}&\le\PubConstHNKUpper<1,\qquad
 r_{\rm exist}=\frac{1-\sqrt{1-h_{\rm NK}}}{M_RL_{\Lcal}},\\
 \|\mathcal N(y)\|&\le\eta_{J_K}+\tfrac12 M_R^2L_{\Lcal}\|y\|^2,\qquad
 \|D\mathcal N(y)\|\le M_R^2L_{\Lcal}\|y\|.
 \end{aligned}
\end{equation}
Indeed $D\mathcal N(0)=\Id-LR=0$. The closed ball of radius
$r_{\rm exist}/M_R$ maps into itself with contraction factor at most
$1-\sqrt{1-h_{\rm NK}}$. It stays in the chart since
$r_{\rm exist}\le2M_R\eta_{J_K}\le\PubConstTwiceMREtaUpper$.
The fixed point $y^*$ gives
$u^*=\tilde u+Ry^*\in\overline B_{\Xcal}(\tilde u,r_{\rm exist})$.
For two zeros on the stated slice in the larger ball, their difference
$w=Rz$ satisfies
$RLw=R(LR)z=w$. Integrating along
the segment gives
$\|w\|\le M_R L_{\Lcal}\cdot\PubConstUniqBall\|w\|$ with factor at most
$\PubConstUniqFullBallUp<1$. Extending $RLw=w$ from $R(\Ycal)$
to all of $\Xcal$ is the separate task of
Theorem~\ref{thm:goal_b_uniqueness}.
\end{proof}

\subsection{Realization and comparison}
\begin{proposition}[Global embeddedness]\label{prop:goal_a_embeddedness}
For every admissible point of $B(\tilde u,\PubConstEmbedBall)$,
coning each chamber from its site defines a degree-one homeomorphism
onto $\T^3$. In particular $\deg(\Psi^*)=1$ for the coning map of
the zero and $\Sigma^*$ is embedded.
\end{proposition}

\begin{proof}
The projected boundaries wind once and have a disk of radius $0.24$
in their star kernels about $(-0.04,0)$ and $(0.30,0)$, with radii
below $0.45$. For an increment of norm $r$ the estimates in
Appendix~\ref{app:goal_a} give $\|V\|_\infty\le2.8r$ and
$\|DV\|_\infty\le2r$. Joining two points via the first contact of
homothetic copies of the kernel disk costs at most
$2(0.45+0.24)/0.48$ times their distance. Thus the planar lower
Lipschitz factor is at least $1-5.75r$ and the Jacobian at least
$(1-2r)^2$.

For a face adjoining site $z_b$ take its support to be
$(X-z_b)\cdot N_b$ with the outward unit normal. The bulk certificate
integrates the slope bounds $0.11,0.175$ from a known height via the
fan center and subtracts slope times planar distance to the site foot.
The feet are $0$ and $(1/\sqrt8,0)$ for types 1 and 2 respectively,
with normal coordinates $(0,\sqrt5/2)$ and
$(-\sqrt{3/8},\sqrt{3/8})$. The two support lower bounds exceed
$(0.404,0.425)$ and $(0.456,0.456)$ respectively. For $F_3$ both
supports are $1/2$. Its boundary about $(0,0,1)$ has planar supports
above $0.283$ on $e_{12}$ and $0.184$ on $e_{24}$ by the mirror
equations and monotone quarter arcs. The reflected quarters wind once.
These strict signs persist under the position and derivative bounds.
The area vector moves by less than $3\cdot10^{-6}$, leaving all
spatial unit supports above $0.37$.

The coning map on a lifted chamber is $z_b+t(X-z_b)$,
$0\le t\le1$. Its oriented Jacobian is $t^2$ times support times
area density, positive for $t>0$. Pairing opposite cones and
integrating, with $\bar A_i$ full-face area upper bounds, gives
\[
 0<\deg\Psi\le
 \frac{24[(\sqrt5/2)\bar A_1+2\sqrt{3/8}\,\bar A_2]+6\bar A_3}{24}
 <1.122 .
\]
The denominator is $3|\T^3|$. For $\bar A_1,\bar A_2$ use the center
areas below with the area-vector allowance, and bound $\bar A_3$ by
the planar isoperimetric inequality with perimeter at most
$4(0.30+0.60)(1+2r)$. The degree is an integer, hence one.

Positive support also gives local injectivity of radial projection
on each closed face by local $C^1$ extension. Compactness and bounded
lifts then give finite fibers, with each cone apex a single domain
point. At an isolated preimage choose a neighborhood with boundary
avoiding the target. Arbitrarily close regular values in its interior
image avoid the lower strata and have positive local degree by the
Jacobian sign. Constancy of local degree gives the same positivity at
the target. The total degree one forces exactly one preimage everywhere.
Compactness proves the homeomorphism claim.
\end{proof}

At the zero, the flux row therefore gives actual volume one for both
$Z_{12}$ chambers. The other six have equal volumes by symmetry and
fill the remaining volume six. The interior and angle equations give
the required Plateau equilibrium. Open-stratum analyticity is proved
in Section~\ref{sec:regularity}.

\begin{proposition}[Curved Kelvin comparison]\label{prop:goal_a_kelvin_beat}
One has $\Scell(\Ecal^*)\in[\PubConstScellLo,\PubConstScellHi]$,
$P_*\in[\PubConstPStarLo,\PubConstPStarHi]$ and
$\SKelvin-\Scell(\Ecal^*)\ge\PubConstKelvinMarginLo>0$.
\end{proposition}
\begin{proof}
Let $A_1,A_2$ denote full pentagon areas and $A_{3,q}$ a mirror
quarter. The center enclosures from the two graph integrals and the
planar Green integral are
\[
\begin{array}{c|cc}
 &\text{lower}&\text{upper}\\\hline
 A_1&0.43801317402927&0.43801317403525\\
 A_2&0.30522875295197&0.30522875296525\\
 A_{3,q}&0.1381479051899790&0.1381479051899791
\end{array}
\]
Thus $\Scell(\tilde u)=6(A_1+A_2+A_{3,q})$ by the
multiplicities above. The total projected pentagon area is below
$0.77$. The mirror quarter moves only along its outer arcs in the
normal direction, with combined length below $1.01$. Differencing
the two cross products and integrating the swept boundary gives
\[
 |\Delta\Scell|\le6(0.77)(\sqrt2\,1.02\cdot2r+4r^2)
       +6(1.01)2.8r(1+2r)<30.30r
 \quad(0<r\le\PubConstEmbedBall).
\]
At $r_{\rm exist}$ this costs at most $\PubConstAreaDriftUpper$.
This gives the first two enclosures since $P_*=4\Scell(\Ecal^*)$.
Only the final subtraction uses the curved unit-volume Kelvin
benchmark \code{S19a} (\nolinkurl{experiments/scripts/s19a_kelvin_exact_weierstrass_cert.py}
and \nolinkurl{research_v2/cert/verify_s19a_kelvin_area.py}). Gate~19A-1 encloses its
Weierstrass--Enneper area by pure \code{mpmath.iv} interval arithmetic, giving
$\SKelvin\in[\PubConstSKelvinLo,\PubConstSKelvinHi]$.
Outward rounding gives the asserted margin (summarized together with the
Goal~A contraction hierarchy in Figure~\ref{fig:goal_a_closure}).
Neither Goal~B coercivity nor Goal~C local minimality uses this benchmark.
\end{proof}

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{fig2_goal_a_nk_closure_and_kelvin.pdf}
\caption{Goal~A existence closure and curved Kelvin benchmark comparison
from the frozen $\PubConstArbBits$-bit Arb and exact FLINT master
certificate. (a)~Nested material norm bounds and certified ball radii in
$\Xcal$ together with the dimensionless contraction factors (Neumann
$q\le\PubConstQUpper$, direct NK $h_{\rm NK}\le\PubConstHNKUpper$,
orthogonal sanity check $h_{\rm NK}^\perp\le\PubConstHNKOrthUpper$,
operator perturbation $\rho\le\PubConstUniqRhoUp$, reverse bound
$\rho/(1-\rho)\le\PubConstUniqRevUp$, and full-ball contraction
$M_RL_{\Lcal}\cdot\PubConstUniqBall<\PubConstUniqFullBallUp<1$).
(b)~Certified specific interfacial area
$\Scell(\Ecal^*)\in[\PubConstScellLo,\PubConstScellHi]$ versus the
curved Kelvin benchmark \code{S19a}
($\SKelvin-\Scell(\Ecal^*)\ge\PubConstKelvinMarginLo>0$) and the exact
face-orbit breakdown $\Scell(\tilde u)=6(A_1+A_2+A_{3,q})$.}
\label{fig:goal_a_closure}
\end{figure}

\section{Goal B: Unrestricted Second-Variation Coercivity and Full-Ball Uniqueness}\label{sec:goal_b}

We take the zero $u^*\in\Xcal$ of Theorem~\ref{thm:goal_a_existence} as given.
The argument has two distinct uses of symmetry. We decompose the
\emph{entire} space of normal fields to prove Theorem~\ref{thm:goal_b}.
We then use just the invariant sector to prove injectivity in the
material coordinates of Section~\ref{sec:goal_a}. In particular the
spectral argument requires no prior uniqueness at the zero.

\subsection{Orientation, pressure and the coupled form}

Fix the exact Goal~A pressure difference $\Delta p^*$ and put
\[
 p_0=p_1=\Delta p^*,\qquad p_2=\cdots=p_7=0,\qquad
 \Lcal(\Ecal)=P(\Ecal)-\sum_{b=0}^7p_b\Lm(C_b).
\]
The first two chambers have twelve faces. A common pressure shift adds
a constant to $\Lcal$. On a face $f$ orient $n=\nu_{bc}$ from $C_b^*$
to $C_c^*$. Thus
\[
 \divg_f n=p_{bc}=p_b-p_c,\qquad A=-D_f n,\qquad h=\tr A=-p_{bc}.
\]
At each edge orient the three normals cyclically around the chambers,
changing signs of the normal fields accordingly. Number indices modulo
three. The outward unit conormals $\eta_i$ determine one common
$\sigma\in\{1,-1\}$ by the first of the following identities,
\begin{equation}\label{eq:b_conventions}
 \eta_i=\frac{\sigma}{\sqrt3}(n_{i+1}-n_{i-1}),\qquad
 \kappa_i=A_i(\eta_i,\eta_i),\qquad
 q_i=\frac{\sigma}{\sqrt3}(\kappa_{i+1}-\kappa_{i-1}).
\end{equation}
For $\Hcoup(\Sigma^*)$ we take one $H^1$ function per face with
$\sum_i v_i=0$ in $H^{1/2}$ on each cyclic edge. Write $E_*(v)$ and
$M_*(v)$ for the sums of squared surface gradient and $L^2$ norms,
so $\|v\|_{H^1}^2=E_*+M_*$. Write $\Ccal_{*,b}v$ for the sum of
integrals of $v$ over the faces of chamber $b$, signed outward from $b$.
Then $\Vcal_0=\ker\Ccal_*$ has codimension $\PubConstActiveVolConstraints$.
Indeed, bumps interior to individual faces realize the incidence
vectors of a connected chamber graph. Our bilinear form is
\begin{equation}\label{eq:b_form}
 Q_*(u,v)=\sum_f\int_f(\nabla_f u\cdot\nabla_f v-|A|^2uv)\,d\Hm^2
       +\sum_e\int_e\sum_{i=1}^3 q_i u_i v_i\,d\Hm^1 .
\end{equation}
Thus $Q_*=Q_{\Sigma^*}$ and we write $Q_*(v)$ for $Q_*(v,v)$.
The coefficient enters with a
\emph{plus} sign. With the same cycle, the inward-conormal convention
and subtracted boundary weight of
Hutchings, Morgan, Ritor\'e and Ros~\cite[Proposition~3.3 and (3.5)]{hmrr2002}
give $q_i^{\mathrm{HMRR}}=-q_i$.

\subsection{Variations through the vertices}

Here and below we only need the regularity supplied by the material
norm. On a curved face write $X=X_0+V$ in the welded planar domain
$\Omega$, with $X_0$ the center. For $W=D^2V$ the weighted bounds on
$d^{-1/2}W$ and $d^{1/2}DW$ in $L^2$ give $|W|^2\in W^{1,1}$ by the
product rule and Cauchy--Schwarz. The planar Sobolev and trace
inequalities below give $D^2X\in L^4(\Omega)$ with trace in
$L^2(\partial\Omega)$. Hence $X\in W^{2,4}\subset C^{1,1/2}$,
$A\in L^4$ and $q_i\in L^2(ds)$. Use Cartesian coordinates on the
physical flat faces. All terms of~\eqref{eq:b_form} are integrable by
the face and edge $L^4$ embeddings of $H^1$. Away from vertices the
weight is locally bounded above and below, giving $H^3$ charts up to
open edges. On compact subarcs the second derivative traces are in
$H^{1/2}$. Smooth approximation locally in $H^3$ preserves rank by
$C^1$ convergence, passes products of second derivatives in $L^2$ and
passes their linear traces in $L^2$. This justifies Gauss, Codazzi and
the divergence identities used below in weak form. We impose the CMC
and angle equations after passage to the limit.

For all $\PubConstNumVerts$ tips together, let $S_s$ be the incident
shells at distances between $s/2$ and $s$ from their vertices. Their
total area is $O(s^2)$ by the bi-Lipschitz charts. Coarea bounds the
average absolute flux of $Fv$ through the cutting circles by
\begin{equation}\label{eq:b_shell}
 \frac2s\int_{S_s}|Fv|
 \le C s^{1/6}\|F\|_{L^4(S_s)}\|v\|_{L^6(S_s)} .
\end{equation}
For bounded $v$ the power is $1/2$, and for two bounded factors it
is $1$. Thus dyadic averaging gives common excisions with vanishing
flux for each finite family of terms. Equivalently apply radial
cutoffs to the already differentiated identities. The original edge
integrals converge absolutely. In particular the deformation itself
is never cut off at a moving vertex.

\begin{proposition}[Lipschitz stationarity]\label{prop:lipschitz_stationarity}
For every $\psi\in W^{1,\infty}(\T^3;\R^3)$ the first derivative of
$\Lcal((\Id+t\psi)\Ecal^*)$ at zero vanishes.
\end{proposition}
\begin{proof}
For $|t|\operatorname{Lip}(\psi)<1$ the periodic lift has an inverse
by contraction. Differentiate both Jacobians under the integral,
using the tangential differential of the \emph{restriction} of $\psi$
on each face, since ambient differentiability almost everywhere need
not imply surface almost everywhere differentiability. Chamber
Gauss--Green and $\psi=\phi n+\xi$, $\xi$ tangential, leave the density
$\divg_f\psi-p_{bc}\phi=\divg_f\xi$. The tip terms vanish by
\eqref{eq:b_shell}. The remaining integrals sum to zero because
$\sum_i\eta_i=0$ on every junction.
\end{proof}

\begin{theorem}[Uncut second variation]\label{thm:uncut_second_var}
If $\psi\in C^2(\T^3;\R^3)$, the field $\phi_f=\psi\cdot n_f$
belongs to $\Hcoup(\Sigma^*)$ and
\[
 \left.\frac{d^2}{dt^2}\right|_{0}\Lcal((\Id+t\psi)\Ecal^*)=Q_*(\phi).
\]
The flow generated by $\psi$ gives the same second derivative.
\end{theorem}
\begin{proof}
We have $\nabla_f\phi=((D\psi)^T n)^\top-A\xi\in L^4$, and the
cyclic traces sum to zero. Set $B=\nabla_f\xi-\phi A$ and
$b=\nabla_f\phi+A\xi$. In an orthonormal tangent frame the deformed
Gram matrix is $(I+tB)^T(I+tB)+t^2bb^T$. Thus
$J''=(\tr B)^2-\tr(B^2)+|b|^2$. The second volume derivative is the
integral of the divergence of $(\divg\psi)\psi-D\psi\,\psi$,
whose normal flux is $\phi\tr B-b\cdot\xi$. Put
\[
 W=(\divg_f\xi)\xi-\nabla_\xi\xi-h\phi\xi+2\phi A\xi .
\]
The divergence of the first two terms is
$(\divg_f\xi)^2-\tr((\nabla_f\xi)^2)-\operatorname{Ric}(\xi,\xi)$.
Using $\divg_f A=\nabla_f h=0$ and the Gauss equation gives
\begin{align*}
 J''-p_{bc}(\phi\tr B-b\cdot\xi)-\divg_f W
 &=|\nabla_f\phi|^2-|A|^2\phi^2
   +\langle(A^2-hA+\det(A)I)\xi,\xi\rangle .
\end{align*}
The last matrix vanishes in dimension two. The tip flux vanishes
by $|W|\le C_\psi(1+|A|)$ and~\eqref{eq:b_shell}.

Along an edge with unit tangent $\tau$ write
$\xi_i=\alpha\tau+\beta_i\eta_i$, $k=D_\tau\tau$ and
$\omega=D_\tau n_i\cdot\eta_i=-A_i(\tau,\eta_i)$.
The transverse frames rotate at the same rate $\omega$ by the fixed
angles. Resolving the derivative in this frame gives
\[
 W_i\cdot\eta_i=\beta_i\alpha'-\alpha\beta_i'
 -\alpha^2 k\cdot\eta_i-\beta_i k\cdot(\psi-\alpha\tau)
 +\phi_i\beta_i\kappa_i-2\alpha\phi_i\omega .
\]
Since $\sum_i\beta_i=\sum_i\phi_i=0$ and $\sum_i\eta_i=0$, only
$\sum_i\kappa_i\phi_i\beta_i$ remains. Substitution of
$\beta_i=\sigma(\phi_{i+1}-\phi_{i-1})/\sqrt3$ and
$\phi_i(\phi_{i+1}-\phi_{i-1})=\phi_{i-1}^2-\phi_{i+1}^2$
yields $+\sum_i q_i\phi_i^2$. Finally the flow adds just the first
variation in the Lipschitz acceleration $D\psi\,\psi$, zero by
Proposition~\ref{prop:lipschitz_stationarity}.
\end{proof}

\begin{proposition}[Translation Ward identity]\label{prop:ward_identity}
For $a\in\R^3$, $u^{(a)}=a\cdot n$ belongs to $\Vcal_0$ and
$Q_*(u^{(a)},v)=0$ for every $v\in\Hcoup(\Sigma^*)$.
These fields span the three-dimensional space $\Toneu(\Sigma^*)$.
\end{proposition}
\begin{proof}
Constant vectors have zero chamber flux. Codazzi gives
$(\Delta_f+|A|^2)u^{(a)}=0$. Writing $u=u^{(a)}$,
$\partial_{\eta_i}u_i=-\kappa_i\beta_i+\omega(a\cdot\tau)$,
where $\beta_i=a\cdot\eta_i$. For cyclic zero-sum $u,v$,
\[
 (u_{i+1}-u_{i-1})v_i
 =u_{i-1}v_{i-1}-u_{i+1}v_{i+1}+u_2v_1-u_1v_2 .
\]
The common last difference drops out after weighting by $\kappa_i$
since $\sum_i\kappa_i=\sum_i(h_i-k\cdot n_i)=0$ by the pressure
cycle. Thus $\sum_i(\partial_{\eta_i}u_i+q_i u_i)v_i=0$.
Green's formula now applies by~\eqref{eq:b_shell} with $F=\nabla_f u$
and $v\in L^6$. The flat faces realize all three coordinate normal
directions, proving independence.
\end{proof}

\subsection{Comparison with the welded center}

Let $\Sigma_0$ denote the joined center at $\tilde u$. Use the same
form~\eqref{eq:b_form} there with each sheet's own metric and second
form, the common welded arclength and the cycle sign of the nearby
exact foam. This defines $Q_0$ even without stationarity of the center.
Write $E_0,M_0,\Ccal_0$ for the corresponding energies and fluxes.
We identify scalars by composition with the material maps. A common
bi-Lipschitz edge parameter preserves the trace kernel. The volume
kernel will be handled separately.

\begin{proposition}[Material $W^{1,1}$ comparison]\label{prop:w11_bridge}
On the full coupled space we have
\begin{align*}
 |Q_*(v)-Q_0(v)|&\le\varepsilon_{\rm grad} E_0(v)+\varepsilon_{\rm mass} M_0(v),\\
 \|(\Ccal_*-\Ccal_0)v\|_2&\le\varepsilon_{\rm vol}\sqrt{M_0(v)},\\
 \varepsilon_{\rm grad}&\le\PubConstEpsGradUp,\qquad
 \varepsilon_{\rm mass}\le\PubConstEpsMassUp,\qquad
 \varepsilon_{\rm vol}\le\PubConstEpsVolUp .
\end{align*}
With the cap estimate of Proposition~\ref{prop:dual_hardy_caps} below
the resulting global G\aa rding and continuity bounds are
\begin{equation}\label{eq:b_garding}
 \begin{aligned}
 Q_*(v)&\ge\alpha_G E_*(v)-C_GM_*(v),&
 |Q_*(u,v)|&\le M_Q\|u\|_{H^1}\|v\|_{H^1},\\
 \alpha_G&=\PubConstAlphaG,& C_G=M_Q&=\PubConstCG .
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}[Proof of the comparison]
Put $r=\PubConstRExistUpper$, $R_0=0.14$, $z=1.02$ and
$d=\min(R_0,\dist(y,\mathcal V))$ for the projected tip set $\mathcal V$.
On a projected welded pentagon use $X_0=O+Ey+N_0\tilde h(y)$,
$X_*=X_0+V$ including all trace lifts and affine jets. The bounds from
Section~\ref{sec:goal_a} give
\[
 \|V\|_\infty\le2.8r,\quad \|DV\|_\infty\le e:=2r,\quad
 |D\tilde h|\le0.175,\quad J_0\le z,\quad |D^2X_0|\le0.23d^{-0.36}.
\]
Here $J$ denotes area density. The last estimate includes the weld
through order two, using the vanishing positive powers in the endpoint
bounds. No pointwise curvature bound at an unknown tip is used.

\emph{The moving hexagon.}
In $x=0$ take centered coordinates $(y,1-z_{\rm spatial})$.
Let $Y(s)$ parametrize the welded boundary by arclength and
$U=(V_y,-V_z)$ be the common boundary displacement from the incident
curved face, extended by symmetry. Then $|U|\le2.8r$, $|U'|\le2r$.
The mirror branches in Appendix~\ref{app:goal_b} give
$Y\cdot n_{\rm out}>0.18$ and $|Y|\le0.66$. Indeed the $24$ branch
has coordinate bounds $(0.5,0.416)$ and the $12$ branch
$(0.30,0.456)$ by the length and slope bounds. Use
\[
 X_{*3}(\rho Y(s))=\rho(Y(s)+U(s)),\quad 0\le\rho\le1,\qquad
 D(X_{*3}-\Id)=[U,U'][Y,Y']^{-1}\quad\text{a.e.}
\]
The inverse matrix has row norms $|Y'|/|\det(Y,Y')|$ and
$|Y|/|\det(Y,Y')|$. Thus the displacement derivative has norm at
most $D_0=(2.8+2(0.66))r/0.18$.
The disk of radius $0.18$ is in the star kernel. From two points
contract toward this disk until the two resulting disks first meet.
At contraction fraction $t$ their radii are $0.18t$ and their centers
are $1-t$ times the original points. Joining through the contact point
bounds intrinsic distance by $(0.66+0.18)/0.18$ times chord distance.
Consequently the displacement has Lipschitz constant below one.
The map is bi-Lipschitz onto the filled true hexagon by its boundary
values and orientation. Only first derivatives enter transport.
Physically $A_3=0$, whereas reflection gives $q_3=-2q_{\rm curved}$
and $ds_*=|Y'+U'|\,ds_0$. Both the neighbor and the speed vary.

\emph{Metric and volume.}
Relative length factors are in $[1-D_0,1+D_0]$ on every face.
The product and ratio of the two singular values control $J$ and
$G=Jg^{-1}$, where $g$ is the metric. Thus with
$j=2D_0+D_0^2$ and $g_d=2D_0/(1-D_0)$,
\[
 |J_*/J_0-1|\le j,\qquad |M_*-M_0|\le jM_0,\qquad
 |E_*-E_0|\le g_d E_0 .
\]
In particular $D_0<1.031\times10^{-6}$ and
$\max(j,g_d)<2.062\times10^{-6}$.
Each chamber meets at most fourteen faces, each of area below $0.56$.
Cauchy--Schwarz and double counting give
$\varepsilon_{\rm vol}=j\sqrt{2\cdot14\cdot0.56}$.

\emph{Hessian and test function bounds.}
Set $H_1=\|d^{-1/2}W\|_2$, $H_2=\|d^{1/2}DW\|_2$ for $W=D^2V$.
Then $H_1^2+H_2^2\le r^2$,
$\int|W|^2\le R_0H_1^2$ and $\|\nabla|W|^2\|_1\le2H_1H_2$.
Average the fundamental theorem of calculus inward along the disjoint
Goal~A strips of depth $0.70d_e$ with Jacobian at least $0.98$ and
$d\le1.30d_e$, where $d_e$ is the clipped edge distance to the ends.
This yields
\[
 \int_{\partial\Omega}|W|^2
 \le\frac{(1.30/0.70)H_1^2+2H_1H_2}{0.98}
 \le T_2 r^2,\qquad T_2=\frac{1.30/0.70+1}{0.98}.
\]
For a zero extension $F$, integrating the two opposite-direction
line bounds in each coordinate and then mollifying gives
$4\|F\|_2^2\le |D_1F|(\R^2)|D_2F|(\R^2)\le |DF|(\R^2)^2/2$.
The extension adds the absolute boundary trace to total variation.
Applied to $|W|^2$ this gives
\[
 \|W\|_4\le C_4r,\quad \|\tr_{\partial\Omega} W\|_2\le C_{\rm tr}r,
 \qquad C_4=\sqrt{0.354(1+T_2)},\quad C_{\rm tr}=\sqrt{T_2}.
\]
On each receiving planar domain put $a_0=2/0.18$, $b_0=0.66/0.18$
and $P_t=\int(|\nabla v|^2+t^2 v^2)$. Divergence of the centered
position times $|v|^p$ bounds the boundary integral by
$a_0\int |v|^p+p b_0\int |v|^{p-1}|\nabla v|$.
Applying the extension estimate to $v^2,|v|^3$, then the boundary
bound with $p=4$, gives by Cauchy--Schwarz
\begin{align*}
 \|v\|_4^2&\le B_4P_t,& B_4&=0.354(a_0/t^2+(1+b_0)/t),\\
 \|v\|_6^3&\le B_6P_t^{3/2},& B_6&=0.354B_4(a_0/t+3(1+b_0)),\\
 \|\tr_{\partial\Omega}v\|_4^2&\le B_\partial P_t,&
 B_\partial&=(a_0B_4^2+4b_0B_6)^{1/2}.
\end{align*}

\emph{Curvature and edge measures.}
Upper bounds for $\|D^2X_0\|_4$ and $\|D^2X_0\|_{L^2(\partial\Omega)}$
in planar measure are respectively
\begin{align*}
 H&=0.23(0.45R_0^{-1.44}+10R_0^{0.56}/0.56)^{1/4},\\
 T&=0.23(3R_0^{-0.72}+10(1.05)R_0^{0.28}/0.28)^{1/2}.
\end{align*}
These integrate the clipped bound using area below $0.45$, perimeter
below $3$, five sectors of opening at most $2$ and ten arms with
planar arclength derivative at most $1.05$ per unit radius.
Along $X_0+tV$, set $q=(1-e)^{-1}$. Then
$\|g^{-1/2}\|\le q$, $|\dot n|\le qe$ and
$\|g^{-1/2}\dot g g^{-1/2}\|\le2qe$. Transport a material orthonormal
frame $B$ by $\dot B=-g^{-1}\dot g B/2$, so $\|\dot B\|\le q^2e$.
The unit material conormal $b$, obtained by applying $g^{-1}$ to the
planar conormal and normalizing in $g$, satisfies
$\dot b=-(I-bb^Tg/2)g^{-1}\dot g b$, hence $|\dot b|\le2q^2e$.
Vary the frame against $D^2X_0$ and add $W$ in the final frame.
For $n\cdot D^2X[B,B]$ and $n\cdot D^2X[b,b]$ the respective
$L^4$ and boundary $L^2$ differences are bounded by
\[
 d_A=q^2 C_4r+3q^3eH,\qquad
 d_\kappa=q^2 C_{\rm tr}r+5q^3eT .
\]
Thus the bulk and edge coefficient differences, including densities,
have planar $L^2$ bounds
\begin{align*}
 L_b&=z[(1+e)^2d_A(2H+d_A)+(2e+e^2)H^2],\\
 L_e&=z\sqrt8[(1+e)d_\kappa+eT].
\end{align*}
Indeed $S_i=ds_0/d\ell_i\in[1,z]$ for planar arclength $\ell_i$,
$S_i^2d\ell_i=S_iS_jd\ell_j$ and $|ds_*/ds_0-1|\le e$.
The cyclic factor $2/\sqrt3$ and at most six edges give $\sqrt8$.
The remaining factors are the receiving face energies, summed once.
Taking $t=12$, $P_t\le zE_0+t^2M_0$ and
$L_bB_4+L_eB_\partial=L_{\rm loss}$ gives
\[
 \varepsilon_{\rm grad}=g_d+zL_{\rm loss},\qquad
 \varepsilon_{\rm mass}=t^2L_{\rm loss}.
\]
Rational upper roots by integer bisection to absolute error $10^{-24}$
give the asserted bounds. We finish~\eqref{eq:b_garding} after
estimating $Q_0$.
\end{proof}

\subsection{Disk estimates at the tips}

\begin{proposition}[Dual Hardy bounds]\label{prop:dual_hardy_caps}
In the plane of a receiving face of $\Sigma_0$, let $s$ be distance
to a tip and $B_a$ the part of the face over $s<a$. For $0<a<b\le0.14$,
\begin{equation}\label{eq:b_cap}
 \int_{B_a}|A_0|^2v^2\,d\Hm^2+
 \int_{\partial f\cap\{s<a\}}|q_i|v^2\,ds_0
 \le\eta_c E_0(v;B_b)+V_c M_0(v;B_b\setminus B_a).
\end{equation}
The coefficients below allow either sign throughout every cap.
For the mesh take $b=0.085$, $\delta=0.35$ and the inner radii
of Appendix~\ref{app:goal_b}.
\end{proposition}

\begin{proof}
On a curved side the tangent deviates from its chord by less than
$0.05$ radians. Since a radial direction averages tangents, planar
arclength per unit radius is at most $\sec(0.10)<1.01$.
The projected curvature bound of Goal~A gives total turn at most
$1.01(0.108)(0.14)^{0.64}/0.64<0.049$. In polar coordinates the
two arms therefore satisfy $|s\theta_\pm'(s)|<0.05$. The openings
exceed $1.85$ and have maximum to minimum ratio below $1.032$.
Interpolate linearly in angle from the minimum opening. In orthonormal
polar frames the diagonal entries are $1$ and a number in $[1,1.032]$,
with shear bounded by $0.05$. The combined area and energy distortion
is at most $1.032(1.032+0.05)^2<1.25$.
For each boundary trace use a separate strip of fixed angular width
$l=0.84$ inward from its moving arm, with unit angular Jacobian.

On $F_3$ the two mirror projection inverses have condition numbers
$\sqrt5,\sqrt6$. Thus total turn is bounded by
$2.45(1.01)(0.073)(0.14)^{0.64}/0.64<0.085$, the shear by $0.086$,
and the opening below by $1.91-2(0.085)>2l$. Only the strips are
needed, with cost $(1+0.086)^2<1.25$. On every face $ds_0/ds<1.03$.
The same strips fit at symmetry cuts by taking the corresponding
half sector. The projected chord and nonincident arc clearances on
the pentagons exceed $0.31$ and $0.25$, respectively. On the hexagon
the $24k$ sites have $0.292<|y|<0.30$, $|1-z_{\rm spatial}|>0.32$,
and the $6d$ sites have $|y|=0.5$, $1-z_{\rm spatial}=0$.
The $12$ arms stay beyond $0.32$ in absolute second coordinate and
the $24$ arms stay in their own quadrants with $|y|>0.292$.
These bounds keep nonincident arcs outside the disks and separate
tips by more than $0.28$ on each full face.

If $s_{\min}$ is the shorter spatial arclength to an endpoint, a curved
neighbor has clipped distance at least
$\min(0.14,0.98\cos(0.10)s_{\min})$ by integration of its projected
tangent. Inside a tip disk the incident end is nearer since
$1.03(0.14)<0.318/2$. Hence even for a flat recipient
\[
 |q_i|\le\frac{2}{\sqrt3}\,0.23(0.97s)^{-0.36}
 < w(s):=0.27s^{-0.36}.
\]
Outside disks of radius $a$ use $w(a)$ since $s_{\min}\ge a$.

Set $c_g=1+1/\delta$, $c_m=2(1+\delta)$, $\delta>0$.
Cauchy--Schwarz along a radial line gives for $s<a<R'<b$
\[
 |v(s)|^2\le(1+\delta)|v(R')|^2+
 c_g\log(R'/s)\int_0^b |v_r|^2r\,dr .
\]
Average with density $2R'/(b^2-a^2)$ and integrate against $s^{p-1}$
on $(0,a)$. The annular mass and disk gradient coefficients are
$c_m I_p/(b^2-a^2)$ and $c_g L_p$, where
\[
 I_p=\frac{a^p}{p},\qquad
 L_p=I_p\left(\log\frac ba+\frac1p-\frac12+
                 \frac{a^2\log(b/a)}{b^2-a^2}\right).
\]
At fixed $s$ integrate the derivative of $(1-\theta/l)v^2$ across
the strip and use Young's inequality to get
\[
 w|v(s,0)|^2\le
 (w/l+sw^2/\eta)\int_0^l v^2\,d\theta+
 (\eta/s)\int_0^l |v_\theta|^2\,d\theta \qquad(\eta>0).
\]
Put $F(I)=0.27I_{0.64}/l+0.27^2 I_{1.28}/\eta$, likewise for $L$.
The strips have disjoint interiors. Radial and angular energies in
strip coordinates enter with the larger of their two coefficients,
so the edge terms cost
\[
 g_e=1.03\max\{c_gF(L),\eta\},\qquad
 m_e=1.03c_mF(I)/(b^2-a^2).
\]
The bulk weight has radial density bounded by
$0.23^2 z s^{0.28}$. Applying the distortions above and converting
the planar energies gives~\eqref{eq:b_cap} with
\begin{align*}
 \eta_c&=1.25 z^2(g_e+0.23^2 z c_g L_{1.28}),\\
 V_c&=1.25(m_e+0.23^2 z c_m I_{1.28}/(b^2-a^2)).
\end{align*}
On $F_3$ take $z=1$ and omit the bulk summands. The mesh uses
$z=\sqrt{1+0.175^2}$ on curved faces. Density extends the estimate
from smooth tests to $H^1$.

For the mesh the unified verifier checks every lower distance on
all $1{,}200$ closed parameter cells, including reflected tips.
The minimum distance from a corner cell to any other tip is at least
$\PubConstTipSepLo>2b=0.17$. Thus distinct outer disks on a face
are disjoint. Moreover at most one disk per cell is active, meaning
its lower distance is at most $b$. Charge $\eta_c$ on every such
cell and $V_c$ there except on the designated corner cell, which
lies entirely in its own inner disk. Regular charges on additional
parts of an inner disk may overestimate the negative contribution.
Positive terms are credited only once, on intervals certified
separately. No cap sign is extrapolated.
\end{proof}

\begin{proof}[Completion of Proposition~\ref{prop:w11_bridge}]
For a mesh-independent estimate take $a=0.004$, $b=0.12$,
$\delta=1$, $\eta=0.18$, $z=1.02$ uniformly. Using
$\log30<3.402$ and dropping the nonpositive last two terms together
in the parentheses for $L_p$ gives $\eta_c<0.241504$, $V_c<5.359$.
On the complement use $Q_m=w(a)$ and the full star trace bound
\[
 \int_{\partial f}v^2\,ds_0\le
 (2z/0.18)M_0+2(z^{3/2}0.66/0.18)\sqrt{E_0M_0}
\]
on each face, from the planar divergence estimate above.
Young's inequality with $\sigma_0=0.37$ gives
$|Q_0-E_0|\le(1-\alpha)E_0+CM_0$, where
\begin{align*}
 \alpha&=1-\eta_c-\sigma_0>0.388496,\\
 C&=0.23^2a^{-0.72}+V_c+2zQ_m/0.18+
     (z^{3/2}0.66 Q_m/0.18)^2/\sigma_0<180.269 .
\end{align*}
Writing $e_g=\varepsilon_{\rm grad}$, $e_m=\varepsilon_{\rm mass}$,
the unrounded bounds satisfy
\[
 \frac{\alpha-e_g}{1+g_d}\ge\PubConstAlphaG,\qquad
 \max\left\{\frac{C+e_m}{1-j},\frac{2-\alpha+e_g}{1-g_d}\right\}
 \le\PubConstCG .
\]
Polarization on unit vectors gives~\eqref{eq:b_garding}. The trace
and volume kernels are closed. After a mass shift the form is
coercive, and compact embedding on the finite family of charts
gives the min--max principle on $\Vcal_0$.
\end{proof}

\subsection{A lower comparison on straight parameter triangles}

Pull back to the Coons squares of Appendix~\ref{app:goal_b}.
On each triangle $K$ denote by $J_-\le J_0\le J_+$ bounds for the
total welded area density in these coordinates. For the gradient
tensor $G=J_0 g_0^{-1}$ the enclosure there gives a constant
$G_c=LL^T$ and $\ell>0$ with
$B-\ell I\succ0$, $B=L^{-1}GL^{-T}$. Write
$h_K=\operatorname{diam}(L^{-1}K)$.

\begin{proposition}[Crouzeix--Raviart comparison and exact volume transfer]
\label{prop:cr_volume_transfer}
Let $\Pi u$ be the piecewise affine interpolant of the three
\emph{parameter-side means} per triangle. In a symmetry sector let
$K_h,M_h,c_p$ be the stiffness, mass and normalized flux rows defined
below. Set
\[
 P=\PubConstPenaltyP,\qquad \tau=0.90,\qquad \lambda=\PubConstLambdaTest .
\]
If $K_h+P\sum_p c_p^2-\lambda M_h$ has negative index at most $b$,
then on a subspace of codimension at most $b$ in that sector of the
exact volume kernel,
\begin{equation}\label{eq:b_mu}
 Q_*(u)\ge\mu_B M_*(u),\qquad
 \mu_B=\frac{(1-e_g/\alpha)m-e_m-e_g C/\alpha}{1+j},\qquad
 m=\frac{\lambda}{1+\lambda k/(1-f)}-d .
\end{equation}
Here $k$ is the interpolation defect, $f<1$ the fraction of remainder
energy spent on the penalty and $d$ the mass loss.
\end{proposition}

\begin{proof}
Put $v=\Pi u$, $e_K=u-v$. Each edge parameter agrees up to affine
reversal, so the means agree at seams and sum cyclically to zero at
junctions. Since each side mean of $e_K$ is zero, divergence gives
$\int_K\nabla e_K=0$. First minorize $G$ by $\ell G_c$. The constant
tensor then splits the gradient energy orthogonally, with remainder
$\mathcal D_K=\ell\int_K\nabla e_K^T G_c\nabla e_K$.

For the Crouzeix--Raviart method~\cite{liuoishi2013,carstensengedicke2014,liu2015}
we use the triangle bound stated by Xie, Xie and Liu
\cite[Lemma~1, Eq.~(17)]{xiexieliu2018}. If $e\in H^1(T)$ has
zero integral on \emph{each of the three sides} of $T$, then
\[
 \|e\|_2\le C_{\rm CR}\operatorname{diam}(T)\|\nabla e\|_2,\qquad
 C_{\rm CR}=0.1893 .
\]
Apply it to $T=L^{-1}K$. The gradient transforms by $L^T$ and
the determinant cancels. For a side opposite $x_o$, integrate
$\divg((x-x_o)e^2)$ on $T$. Only that side contributes, with
altitude times its length equal to $2|T|$. Bounding the cross term
by $2h_K\|e\|_2\|\nabla e\|_2$ and using affine invariance of side
averages gives
\begin{align*}
 J_+\int_K e_K^2&\le c_K\mathcal D_K,&
 c_K&=J_+C_{\rm CR}^2 h_K^2/\ell,\\
 \operatorname{avg}_{i} e_K^2&\le t_K\mathcal D_K,&
 t_K&=C_{\rm CR}(1+C_{\rm CR})h_K^2/(|K|\ell).
\end{align*}

Use $w_K=1-\eta_c$ on active cells and $1$ elsewhere.
Let $V_K$ include the annular charge above and, on curved
noncorner cells, $0.23^2\min(0.14,d_-)^{-0.72}$, with $d_-$ the
minimum lower tip distance. Take $V_K=0$ on designated corner cells.
For regular boundary segment $i$ of parameter length $\Delta_i$
with lower signed coefficient $\underline q_i$ and common speed
bounds $s_-,s_+$ put
\[
 R_{-,i}=\Delta_i(-\underline q_i)_+s_+,\qquad
 R_{+,i}=\Delta_i(\underline q_i)_+s_- .
\]
Use zero for both on the tip intervals, axis and nonphysical sides.
Write $v_i$ for the midpoint values. The basis $1-2\lambda_i$ in
barycentric coordinates gives diagonal mass, and the two endpoint
values on side $i$ are $v_i\pm(v_j-v_k)$. Thus
\begin{align*}
 m_K(v)&=|K|J_+\sum_i v_i^2/3,\\
 k_K(v)&=w_K\ell|K|\nabla v^TG_c\nabla v-(1+\epsilon_v)V_Km_K(v)\\
 &\quad+\sum_i\left[R_{+,i}v_i^2-(1+\epsilon_r)R_{-,i}
             \left(v_i^2+(v_j-v_k)^2/3\right)\right],\\
 a_K&=w_K-(1+\epsilon_v^{-1})V_K c_K
           -(1+\epsilon_r^{-1})t_K\sum_i R_{-,i}.
\end{align*}
Indeed Jensen bounds a positive term using the actual mean of $u$.
For the two negative terms apply Young's inequality to $v+e_K$ with
\[
 \epsilon_v=\max\{0.02,V_Kc_K/(0.20w_K)\},\qquad
 \epsilon_r=\max\{0.08,t_K\sum_iR_{-,i}/(0.35w_K)\}.
\]
Rational assembly gives $a_K>\PubConstCRAMinLo$ throughout and
$k=\max_K c_K/a_K\le\PubConstCRKUp$. With
$K_h=\sum_K k_K$, $M_h=\sum_K m_K$ and
$\mathcal R=\sum_K a_K\mathcal D_K$ we obtain
\begin{equation}\label{eq:b_remainder}
 \begin{aligned}
 Q_0(u)&\ge K_h(v)+\mathcal R,\qquad
 \sum_K J_+\int_K e_K^2\le k\mathcal R,\\
 \sqrt{M_0(u)}&\le\sqrt{M_h(v)}+\sqrt{k\mathcal R}.
 \end{aligned}
\end{equation}

\emph{Subtracting the true flux.}
For each independent zero-sum chamber vector $p$ in the sector
let $w=p_b-p_c$ on a face directed from $b$ to $c$.
Here $p$ is a test vector. Set $J_m=(J_++J_-)/2$ and
$d_J=(J_+-J_-)/2$. Define
\begin{align*}
 A_p&=\sum_K |K|w^2J_->0,&
 c_p(v)&=A_p^{-1/2}\sum_K wJ_m\int_K v,\\
 (\Gamma,D_v)&=\sum_p A_p^{-1}\sum_K
 \frac{|K|w^2}{J_-}(J_m^2,d_J^2).
\end{align*}
For $u\in\ker\Ccal_*$ subtract $\sum_K w\int_K J_*u=0$
in the numerator. On each triangle the resulting integrand is
\[
 w\big[J_m(v-u)+(J_m-J_0)u+(J_0-J_*)u\big] .
\]
Inside the brackets the last two coefficients together have modulus at most
$(1+j)d_J+jJ_m$. Cauchy--Schwarz with $J_-$ followed by the triangle
inequality over the rows yields
\[
 \|(c_p(v))_p\|_2\le\sqrt{\Gamma k\mathcal R}
       +B_v\sqrt{M_0(u)},\qquad B_v=(1+j)\sqrt{D_v}+j\sqrt{\Gamma}.
\]
This includes the moved hexagons. The empty sums are zero. Applying
Young's inequality to the penalty gives
\begin{align*}
 f&=P(1+\tau)k\Gamma<1,\qquad d=P(1+1/\tau)B_v^2,\\
 Q_0(u)+dM_0(u)&\ge K_h(v)+P\sum_p c_p(v)^2+(1-f)\mathcal R .
\end{align*}
The bounds for $f,d$ are in Appendix~\ref{app:goal_b}.
Requiring $v$ to belong to the nonnegative subspace costs at most $b$
linear conditions on $u$, even when $\Pi$ has a kernel.
Weighted Cauchy--Schwarz in~\eqref{eq:b_remainder} then gives
$Q_0(u)\ge m M_0(u)$. Use $E_0\le(Q_0+CM_0)/\alpha$ in
Proposition~\ref{prop:w11_bridge} and $M_*\le(1+j)M_0$.
The numerator is positive in every sector, yielding~\eqref{eq:b_mu}.
\end{proof}

\subsection{All symmetry sectors and the integer inertia bound}

\begin{theorem}[Unrestricted coercivity]\label{thm:goal_b_coercivity_proof}
On $\Vcal_0$ the only modes below $\mu_{\rm cert}$ are the three
translations, with eigenvalue zero. In particular
\[
 \lambda_4(\Sigma^*,\T^3)\ge\mu_{\rm cert}=\PubConstMuCertFull .
\]
For $v\in\Vcal_0\cap\Toneu(\Sigma^*)^{\perp_{L^2}}$,
\[
 Q_*(v)\ge c_0\|v\|_{H^1}^2,\qquad
 c_0=\frac{22504312145028272534}{5703537889582548065625}
 \ge\PubConstCZeroLo>0 .
\]
\end{theorem}

\begin{proof}
On the torus each signed coordinate permutation acts with translation
$(1,1,1)$ for odd permutations and zero otherwise. The three commuting
coordinate reflections and the translated swap of $x,y$ generate
$D_{4h}$ of order $16$. Decompose first by reflection signs
$(s_x,s_y,s_z)$. A cyclic permutation takes each triple to one with
$s_x=s_y$, where the swap preserves the sector and splits it by a
fourth sign. The two other cyclic images of the split pair are needed
when $s_z\ne s_x$. These are conjugate sectors. Both forms and
physical mass are invariant, so different reflection sectors, and
the two swap eigenspaces within each representative, are orthogonal
for the forms. The common parameter interpolation intertwines these
actions.

The $\PubConstNumPatches$ ordered patches use $N=20$ intervals per
side and $\PubConstNumTriangles$ triangles in all. Each patch has
$3N^2-2N$ interior sides. Symbolic incidence modulo two gives $72$
seams and $112$ triple sides before subdivision. Thus the dimension is
\[
 \PubConstNumPatches(3N^2-2N)+72N+2(112)N=\PubConstNumCoupledDofs .
\]
Patches are distinguished by ordered corners even if the same chamber
pair occurs twice. Sort pairs to orient normals. For chambers $a<b<c$
the plane $v_{ab}-v_{ac}+v_{bc}=0$ has generators $(1,1,0),(0,1,1)$.
Sum signed images of these and the ordinary side generators over the
group with character weights. Divide out integer content and keep
independent columns by nonzero minors at one representative per orbit.
The dimension check averages the character times the action trace
over the group. Each fixed patch or seam contributes its orientation
sign per fixed coordinate, and a fixed triple with chamber permutation
$\pi$ contributes $\operatorname{sgn}(\pi)(\#\operatorname{Fix}(\pi)-1)$
per segment. No fixed side reverses its endpoints. On chamber data
use the fixed chamber count minus one. These checks certify completeness
of the columns and the ranks in the table. The local positive masses
give positive definite $M_h$.

In chamber order $0,1,x^+,x^-,y^+,y^-,z^+,z^-$ the nonempty lists of
test vectors are
\[
\begin{array}{cl}
 \texttt{++++}&(3,3,-1,-1,-1,-1,-1,-1),\quad(0,0,1,1,1,1,-2,-2),\\
 \texttt{+++-}&(1,-1,0,0,0,0,0,0),\quad(0,0,1,1,-1,-1,0,0),\\
 \texttt{++--}&(0,0,0,0,0,0,1,-1).
\end{array}
\]
The translated swap exchanges the two twelve-faced chambers,
interchanges the $x$ and $y$ pairs with signs reversed, and swaps
the $z$ labels. This gives odd swap parity for the last volume
difference and even parity for translation in the $z$ direction.
In each block let $W$ have columns $\sqrt{A_p}\,c_p^T$.
Each field and chamber difference transforms with the same signs,
so orbit sums of their products use the exact multiplicities.
The rational matrix is
\[
 \Acal=\begin{pmatrix}K_h-\lambda M_h&W\\
                W^T&-\operatorname{diag}(A_p/P)\end{pmatrix}.
\]
The bottom block adds exactly $r$ negatives to the index of the
penalized pencil, by its Schur complement, where $r$ is the number of
volume rows. For the permutation $S$ and dyadic factors $L,D$ of
Appendix~\ref{app:goal_b}, exact integer residual sums give
\[
 H=S\Acal S^T-LDL^T,\qquad
 \min_i\Big(H_{ii}-\sum_{j\ne i}|H_{ij}|\Big)\ge\PubConstMinGershLo>0 .
\]
Thus $H\succ0$ by Gershgorin and
$n_-(\Acal)\le n_-(D)$ by monotonicity and congruence. This is a
one-sided bound on $\Acal$. Only the pivot count for $D$ is used as
an exact count.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Block & Dimension & Copies & $r$ & $b$ & $n_-(D)$ &
 $10^7$ margin & $\mu_B$ lower bound\\
\midrule
\texttt{++++} & 7320 & 1 & 2 & 0 & 2 & 2.38354455 & $\PubConstMuCertFull$\\
\texttt{+++-} & 7340 & 1 & 2 & 0 & 2 & 2.38417763 & $\PubConstMuCertFull$\\
\texttt{++-+} & 8520 & 3 & 0 & 1 & 1 & 2.38417722 & 1.9428346274709584\\
\texttt{++--} & 8500 & 3 & 1 & 0 & 1 & 2.38417427 & 1.9059320192731743\\
\texttt{--++} & 9640 & 3 & 0 & 0 & 0 & 2.38417902 & 1.9428346274709584\\
\texttt{--+-} & 9660 & 3 & 0 & 0 & 0 & 2.38417844 & 1.9428346274709584\\
\texttt{---+} &10760 & 1 & 0 & 0 & 0 & 2.38417806 & 1.9428346274709584\\
\texttt{----} &10740 & 1 & 0 & 0 & 0 & 2.38417699 & 1.9428346274709584\\
\bottomrule
\end{tabular}
\end{center}

The last two columns are rounded down. Counting copies gives dimension
$\PubConstNumCoupledDofs$, rank $\PubConstActiveVolConstraints$ and
total codimension at most $\PubConstTotalNegPivots$ from
$b=n_-(D)-r$. Only \texttt{++-+} contributes to this last sum.
Proposition~\ref{prop:cr_volume_transfer} and min--max give the
fourth eigenvalue bound. Proposition~\ref{prop:ward_identity} supplies
three independent null fields, exhausting the entire space below the
bound. On their physical mass orthogonal complement in $\Vcal_0$,
combine $Q_*\ge\mu_{\rm cert}M_*$ with~\eqref{eq:b_garding} to obtain
\[
 E_*+M_*\le
 \frac{\mu_{\rm cert}+C_G+\alpha_G}{\alpha_G\mu_{\rm cert}}Q_* .
\]
The reciprocal is the stated $c_0$. This proves Theorem~\ref{thm:goal_b}
(see Figure~\ref{fig:goal_b_coercivity} for all eight symmetry sectors
and the $128$ regular-arc Robin coefficient enclosures).
\end{proof}

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{fig3_goal_b_sectors_and_robin.pdf}
\caption{Goal~B symmetry-free second-variation coercivity from the
frozen $\PubConstArbBits$-bit Arb and exact integer $LDL^T$ certificate.
(a)~Certified sector lower bounds $\mu_B$ across all eight $D_{4h}$
symmetry sectors ($\PubConstNumCoupledDofs$ coupled Crouzeix--Raviart
degrees of freedom, $\PubConstActiveVolConstraints$ volume rows,
$\PubConstLDLTProducts$ exact lower-triangle products): only the
threefold sector \code{++-+} carries a continuum negative slot
($b=1$, multiplicity $3$, exhausted by translations $\Toneu$), while
\code{++++} has $b=0$ and yields $\ker D\Fcal(u^*)=\{0\}$.
(b)~All $128$ certified regular-segment cyclic Robin enclosures $q_i$
across the five curved recipients (top, highlighting the two charged
segments on $e_{48}$ in $F_{1b}$ whose lower bounds are negative: one
enclosure straddles zero and the other lies strictly below zero) and
the two flat $F_3$ mirror recipients satisfying $q_3=-2q_{\rm curved}$
(bottom).}
\label{fig:goal_b_coercivity}
\end{figure}

\subsection{Full-ball uniqueness in the Goal A coordinates}

\begin{theorem}[Kernel and two-sided inverse]\label{thm:goal_b_uniqueness}
For the equivariant material map in the fixed gauge of
Section~\ref{sec:goal_a},
$\ker D\Fcal(u^*)=\{0\}$ and $D\Fcal(\tilde u)^{-1}=R$.
The zero $u^*$ is unique in
$\overline B_{\Xcal}(\tilde u,\PubConstUniqBall)$.
\end{theorem}

\begin{proof}
\emph{Step 2. Injectivity at the zero.}
Set $S=D\Fcal(u^*)$ and $L=D\Fcal(\tilde u)$. From Goal~A the
coercivity proof for the invariant \code{++++} sector needs only
the existence of $u^*$ and the certified bounds on its geometry.
It requires no uniqueness, even on the slice.
We specify the three Goal~A inputs used in recovering the physical
linearized boundary equations and eliminating tangential motion.
\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=2em]
\item The outgoing labeled rays at each vertex of $u^*$ form a
regular tetrahedral star with the prescribed stabilizer action.
\item In the split angle target, evaluation of the linearized raw
angle residual at the ends is bounded and agrees with the angle
differential applied to the outgoing ray variations. This uses the
first derivative traces of the material charts and the affine jets.
\item The fixed edge gauges remain transverse at $u^*$, with the
positive chord and mirror margins of the material construction
after allowing the $2r$ derivative drift, $r=\PubConstRExistUpper$.
\end{enumerate}

\emph{Recovery of the angle equations.}
The two independent differences of three transverse rotations have
kernel exactly the common rotation. At endpoints, the continuous
residual rows subtract the arclength-linear interpolant of the raw
endpoint values. Five projected coordinates of the seven equivariant
endpoint components are retained. To see why they suffice, write
$g_{ij}=r_i\cdot r_j$ for the Gram data of the outgoing unit rays.
The angle between the projections of rays $j,k$ perpendicular to
ray $i$ has cosine
\[
 \frac{g_{jk}-g_{ij}g_{ik}}
 {\sqrt{(1-g_{ij}^2)(1-g_{ik}^2)}} .
\]
At $g_{ij}=-1/3$ the three derivatives for each triple have, up to
scale and ordering, diagonal $1$ and off-diagonal $1/2$. This matrix
is invertible. Thus zero angle differential forces zero Gram
differential. Since the rays span, differentiating the Gram equations
preserves their sole relation (its differentiated sum is orthogonal
to every ray). The remaining variations are common infinitesimal
rotations. In the equivariant coordinates the image ranks at
$24k,16i,6d$ are $3,1,1$, respectively. The five endpoint axes of
Goal~A are obtained by orthogonalizing projected columns in this
image with a nonsingular Gram test.

By (i) the actual star is a common rotation of the locked one,
commuting with the stabilizer since both induce the same permutations
on spanning rays. Scalar angles are invariant under this rotation.
By (iii) the gauges still admit all equivariant transverse variations.
The image is therefore the same five-dimensional endpoint subspace.
By (ii), zero projected output forces the full raw endpoint
differential to vanish. Its interpolant vanishes too, so the open
arcs satisfy the physical linearized angle equations. The axial
$e_8$ law follows from threefold symmetry.

\emph{Green's identity.}
A kernel element induces a common material velocity $W$ at incident
edges and a field $\phi=W\cdot n$ on faces, zero on the flat faces
where the motion is planar. The traces are coupled, $\phi$ is bounded
and $\nabla_f\phi=((DW)^Tn)^\top-AW^\top\in L^4$, using the
tangential derivative of $W$. The dodecahedron volume row and
$2\delta V_{12}+6\delta V_{14}=0$ kill both orbit fluxes.
Differentiating $h=-p_{bc}$ gives
$(-\Delta_f-|A|^2)\phi=\delta p_b-\delta p_c$ since $h$ is constant.
Along an edge the rates
\[
 \dot n_i\cdot\eta_i=-\partial_{\eta_i}\phi_i-\kappa_i\beta_i+
                        \omega\alpha,\qquad
 \alpha=W\cdot\tau,\quad\beta_i=W\cdot\eta_i
\]
agree by the recovered angle law. Multiplication by $\phi_i$ and
the cyclic calculation in Theorem~\ref{thm:uncut_second_var} give
$\sum_i(\partial_{\eta_i}\phi_i+q_i\phi_i)\phi_i=0$.
The tip fluxes tend to zero by~\eqref{eq:b_shell} with bounded test
$\phi$. Thus
\[
 Q_*(\phi)=\sum_b\delta p_b\,\Ccal_{*,b}\phi=0 .
\]
The equivariant field lies in \texttt{++++}, where $n_-(D)=2=r_{\rm vol}$
and $b=0$. Hence the positive sector bound holds on its entire
volume kernel and $\phi=0$. Equivalently, inversion fixes $\phi$
and negates every translation field, so unitarity also gives the
required mass orthogonality.

\emph{Elimination of the gauge variables.}
A common velocity tangent to all incident faces is parallel to their
junction. At a vertex the distinct incident rays force it to vanish.
After removing vertex motions the $e_8$ velocity vanishes and the
remaining free $e_{12}$ velocity is vertical, transverse to its
nonzero $y$ tangent component. The $e_{24},e_{48}$ free velocities
are perpendicular to their fixed chords in the mirror and ambient
spaces, respectively. In spatial chord units the projected tangent
contribution exceeds $0.98^2\cos^2(0.10)$ by integrating the
projected tangents. The missing normal product costs at most
$0.175^2/0.97$, leaving a positive margin even after $2r$ drift.
Thus all these velocities and their slope jets vanish. The unique
minimum-norm planar lift of zero data is zero. The remaining graph
velocities vanish since $N_0\cdot n\ne0$, and the $F_1$ equation
kills the sole pressure difference. Thus $\ker S=\{0\}$.

\emph{Step 3. A two-sided inverse at the center.}
Put $E=S-L$. By Step~1, $LR=I$ and
\[
 \|ER\|\le\rho:=\PubConstMRRounded\cdot\PubConstLLUpper\cdot
       (\PubConstRExistUpper)\le\PubConstUniqRhoUp<1 .
\]
Thus $SR=I+ER$ is invertible on $\Ycal$. For every $x\in\Xcal$,
\[
 S\bigl[x-R(SR)^{-1}Sx\bigr]=0 .
\]
Injectivity of $S$ gives $x=R(SR)^{-1}Sx$, so $R$ is onto $\Xcal$.
Hence $RL=I$ on $\Xcal$ since $RLR=R$, and $L^{-1}=R$.
We also have $S^{-1}=R(SR)^{-1}$ and the reverse estimate
\[
 \|ES^{-1}\|\le\frac{\rho}{1-\rho}\le\PubConstUniqRevUp<1 .
\]
Here the fraction uses the unrounded product defining $\rho$.

\emph{Step 4. Uniqueness on the full material ball.}
Let $u_1,u_2$ be zeros in $\overline B_{\Xcal}(\tilde u,\PubConstUniqBall)$
and put $w=u_1-u_2$. Integrating $D\Fcal$ along their segment gives
\[
 w=R\int_0^1\bigl[L-D\Fcal(u_2+tw)\bigr]w\,dt .
\]
The segment stays in the ball, so the Lipschitz estimate gives
\[
 \|w\|_{\Xcal}\le M_R L_{\Lcal}\,\PubConstUniqBall\|w\|_{\Xcal}
 \le\PubConstUniqFullBallUp\|w\|_{\Xcal}.
\]
The factor is below one, so $u_1=u_2$. This uniqueness concerns
only Goal~A's equivariant material class with its fixed gauge.
Goal~C proves a separate perimeter inequality for all nearby
equal-volume finite-perimeter clusters, without symmetry or gauge
restrictions on the competitors.
\end{proof}

\section{A Posteriori Regularity and Tetrahedral Tip Asymptotics}\label{sec:regularity}

We work throughout on the fixed torus of Section~\ref{sec:intro}. We first record the
conventions relating the physical equations of Section~\ref{sec:goal_a} to the quadratic form of
Section~\ref{sec:goal_b}. The regularity argument itself uses only the constructed equilibrium.

Write $T=\T^3=\R^3/(2\Z)^3$ with the flat metric and Lebesgue measure, of mass eight. A labelled
partition $E=(E_b)_{b=0}^7$ consists of disjoint measurable sets covering $T$ up to null sets,
identified modulo null sets, with indicators of bounded variation. For open $U$ put
\[
 P(E;U)=\tfrac12\sum_b |D\mathbf1_{E_b}|(U),\qquad
 P(E)=P(E;T),\quad K(E)=\operatorname{spt}\sum_b|D\mathbf1_{E_b}|.
\]
The two-phase structure theorem for finite Caccioppoli partitions~\cite{maggi2012} identifies the half-sum in
$P(E;U)$ with area counted once on the reduced interfaces. Closed label supports mean supports
of the volume measures. Write $\Ecal^*=(C_b^*)$, $P_*=P(\Ecal^*)$, $\Sigma^*=K(\Ecal^*)$. Equal
volumes mean each volume is one. Use
\[
 d(E,F)=\tfrac12\sum_b |E_b\triangle F_b|,\qquad D(E)=\min_{a\in T}d(E,\Ecal^*+a).
\]
Here $d$ measures the volume of the changed labels. Compactness and continuity in $L^1$ give the
minimum, and $D$ is 1-Lipschitz in $d$.

\emph{Data from Theorem~\ref{thm:goal_a_existence}.} The eight equal-volume chambers have the
A15 incidences and the signed permutation symmetries specified below. Their closed interface has
$\PubConstNumFaces$ faces (24 $F_1$, 24 $F_2$, six $F_3$), $\PubConstNumEdges$ triple curves (12, 24, 48
and eight in the orbits $e_{12}$, $e_{24}$, $e_{48}$ and $e_{8}$), and $\PubConstNumVerts$ vertices ($24k$, $6d$, $16i$
with multiplicities 24, six, 16). Each edge has the $120^\circ$ law. The four outgoing rays at
each vertex have mutual dot product $-1/3$. The tangent fan consists of the six shorter planar
sectors between them. Put $l=\theta_0=\arccos(-1/3)$, $\beta=\pi/l-1$ and
$\alpha_{\max}=\min(\beta,\min_{f,v}(\pi/\omega_{fv}-1))$ using the projected interior angles in
the fixed frames of Section~\ref{sec:stratified}, so $\omega_{fv}$ is the angle between the projected limiting sides at vertex $v$ of face $f$.

The material map of each curved representative is the welded graph plus a vector increment $V$
with matching traces on the entire complex. With $d_0=\min(.14,\dist(\cdot,\text{center
corners}))$ the sum over the two projected representatives of
\[
 \int\left(d_0^{-5}|V_{\mathrm{rem}}|^2+d_0^{-3}|DV_{\mathrm{rem}}|^2+
 d_0^{-1}|D^2V|^2+d_0|D^3V|^2\right)
\]
plus squared affine tip coefficients and squared pressure increment is at most $r_A^2$,
$r_A=\PubConstRExistRounded$. Here remainders subtract the local affine jet in each tip cap,
derivatives of remainders are taken piecewise, and derivative arrays use Euclidean tensor norms
including binomial multiplicities. The physical zero satisfies the pressure and balance
equations in R1, with exact symmetry, degree one on the $\PubConstEmbedBall$ ball and cell area
change at most $\PubConstAreaDriftUpper$. The center slope and derivative bounds below include
the weld. The affine coefficients are the value and first derivative at each projected tip, the
caps are the radius-$.14$ neighborhoods, and no jet is subtracted outside them.

\emph{Orientation and second variation.} We number chambers from zero and use the Lagrangian
\[
 \Lcal(E)=P(E)-\sum_{b=0}^{7}p_b|E_b|.
\]
We use the true pressures of the zero. In zero-based indexing choose $p_0=p_1=\Delta p^*$ on the
two twelve-faced cells, $p_2=\cdots=p_7=0$ on the fourteen-faced cells, where $\Delta p^*$ is
the exact pressure unknown of Goal A. Adding a common constant changes $\Lcal$ by a constant.
For a face oriented from $b$ to $c$ let $N=\nu_f=\nu_{bc}$ be the outward unit normal of
$C_b^*$, $p_{bc}=p_b-p_c$, $A=-d_f N$. Thus $\divg_f N=p_{bc}$ and $\tr A=-p_{bc}$.

Use $L^p,W^{k,p}$ with respect to induced measure, weak derivatives in charts and $H^k=W^{k,2}$.
We square and sum the individual $H^1$ norms before taking the square root, with
$\|v\|_{H^1}^2=\sum_f\int_f(|v_f|^2+|\nabla_f v_f|^2)$
on the reference faces. Use the same convention for vector fields and $L^2$. On a curve
$H^{1/2}$ has squared norm $\|g\|_2^2+\iint |g(x)-g(y)|^2/|x-y|^2\,ds_xds_y$ in a lift. Use the
whole boundary in the polygon trace norm. In a cyclic ordering of the three chambers at an edge
orient each incident normal $n_i$ from one chamber to the next, and multiply scalar traces by
the signs carrying $\nu_{f_i}$ to $n_i$. Denote signed traces by $v_i$. Define
\[
 \Hcoup=\{v\in\prod_f H^1(f):\ \sum_{i=1}^3 v_i=0
 \text{ in }H^{1/2}(e)\text{ on every edge}\},\quad
 (\Phi_{\mathrm{vol}}v)_b=\sum_f \sigma_{bf}\int_f v_f ,
\]
where $\sigma_{bf}=1,-1,0$ for outgoing, incoming and nonincident faces. Thus $\Phi_{\mathrm{vol}}=\Ccal_*$ in the notation of Section~\ref{sec:goal_b}. Let
$\Vcal_0=\ker\Phi_{\mathrm{vol}}$ in this space,
$\Toneu=\{(a\cdot\nu_f)_f:a\in\R^3\}\subset\Vcal_0$ by balance and constant-field divergence.
For outward conormals $\eta_i$ choose the common sign $\sigma$ so that
\[
 \eta_i=\sigma(n_{i+1}-n_{i-1})/\sqrt3,\quad
 \kappa_i=A_i(\eta_i,\eta_i),\quad q_i=\sigma(\kappa_{i+1}-\kappa_{i-1})/\sqrt3 ,
\]
where $A_i$ uses $n_i$ and indices are cyclic. Theorem~\ref{thm:uncut_second_var} gives the
uncut form $Q=Q_*=Q_{\Sigma^*}$, where
\[
 Q_{\Sigma^*}(u,v)=\sum_f\int_f(\nabla_f u_f\cdot\nabla_f v_f-|A_f|^2u_fv_f)
   +\sum_e\int_e\sum_i q_i u_i v_i .
\]
The plus sign agrees with the cyclic expression $\sum_i\kappa_i
v_i\,\sigma(v_{i+1}-v_{i-1})/\sqrt3$ since $v_i(v_{i+1}-v_{i-1})=v_{i-1}^2-v_{i+1}^2$.

Proposition~\ref{prop:lipschitz_stationarity} gives zero first derivative of $\Lcal$ along
$I+t\psi$ for every periodic Lipschitz field $\psi$. It also follows by integration of the
tangential divergence on each face, cancelling the pressure term by R1 and the conormal terms by
balance. The omitted tip boundaries have length $O(r)$ and vanish in the limit. For ambient
$C^2$ fields Theorem~\ref{thm:uncut_second_var} gives the second derivative $Q(v,v)$,
$v_f=\psi\cdot\nu_f$. Indeed the flow differs from the straight path by $t^2
D\psi\,\psi/2+o(t^2)$ in $C^1$. Area Jacobians and volume determinants are smooth near identity,
so their second derivatives along these paths differ by $\delta\Lcal[D\psi\,\psi]=0$. The
quadratic Taylor coefficient in either case is $Q/2$. N5 extends this computation to the gauge
displacement.

By Proposition~\ref{prop:ward_identity} we have $Q(\Toneu,\Hcoup)=0$. Section~\ref{sec:goal_b} gives
\[\begin{gathered}
 \alpha_G\|\nabla v\|_2^2-C_G\|v\|_2^2\le Q(v,v)\le M_Q\|v\|_{H^1}^2,\\
 Q(v,v)\ge\mu_{\mathrm{cert}}\|v\|_2^2\quad(v\in\Vcal_0\cap \Toneu^{\perp_{L^2}})
\end{gathered}\]
with the first two bounds on the entire coupled space. In particular, by
Theorem~\ref{thm:goal_b_coercivity_proof} we may use
\[\begin{gathered}
 c_0=\frac{\alpha_G\mu_{\mathrm{cert}}}{\mu_{\mathrm{cert}}+C_G+\alpha_G}
 \ge \PubConstCZeroLo,\\
 \alpha_G=\PubConstAlphaG,\quad C_G=M_Q=\PubConstCG,\quad
 \mu_{\mathrm{cert}}\ge\PubConstMuCert .
\end{gathered}\]

Constants in $\lesssim$ or $O(\cdot)$ may depend on the fixed reference geometry and displayed
exponents. After cutoffs and charts are fixed they may depend on those choices. The
second-variation identity is used in N5. Only N6 and the subsequent selections use coercivity.
No such constant depends on an individual small displacement, shell or selection index.

\subsection{R1. From the weighted zero to physical graphs}

For a compatible oriented graph of height $h$ and fixed axis $n$, set $W=(1+|Dh|^2)^{1/2}$. The
normal is $(n-Dh)/W$. The physical zero gives
\[
 \divg_f N=-\divg(Dh/W)=p_{bc},\qquad
 \tr A=-p_{bc}.
\]
Thus the trace on a representative $F_1$ is $-\Delta p^*$, while on $F_2$ and $F_3$ it vanishes.
Reflection makes $F_3$ flat.

On a shell of radius $a$ the rescaling $V_{\mathrm{rem}}(a\,\cdot)/a$ has $H^3$ norm bounded by
$Ca^{1/2}$ times the shell energy norm, by changing variables in all four weights on that shell.
Alternatively $|D^2V|^2\in W^{1,1}$ by weighted Cauchy--Schwarz, hence $D^2V\in L^4$ on these
bounded Lipschitz polygons. Morrey gives $C^{1,1/2}$, and the welded graphs themselves have the
required initial regularity by the center derivative and arm estimates. Inverting the planar
part preserves this class by the lower factor $1-5.75r_A$. This gives $C^{1,\gamma}$ up to
either side for every $0<\gamma<1/2$. Only on open faces does interior uniformly elliptic graph
regularity immediately give $C^{2,\gamma}$ and then all orders. One can first differentiate the
divergence equation by interior difference quotients and apply the scalar divergence Schauder
estimate. Artificial symmetry cuts are internal seams with matched values and slopes, so
opposing weak fluxes cancel there.

Indeed the $L^1$ norm of $D|D^2 V|^2$ is at most $2\|d_0^{-1/2}D^2V\|_2\|d_0^{1/2}D^3V\|_2$ and
the function itself is integrable. The two-dimensional $W^{1,1}\to L^2$ embedding applies. For
the center, $\|D^2h\|\le .23 d_0^{-.36}$ is fourth-power integrable and projected arm curvature
$\le .13 d_0^{-.36}$ gives the corresponding side regularity by integration and radial
monotonicity.

The exact residual supplies the CMC equations on physical interiors and the angle law up to
every open edge by continuity. On $e_{48}$ the two transverse conditions govern $F_1^{\mathrm{b}}$, $F_2$, $F_1^{\mathrm{a}}$ with the
signed cyclic convention. On $e_{12}$ and $e_{24}$ the single condition plus reflection supplies the full
triple with $F_3$ and two $F_1$ or two $F_2$ copies respectively. The $e_{24}$ motion is free in the
transverse mirror direction. On $e_{8}$ the three $F_2$ sheets rotate about the straight axis. At the
ends the tangent cones are the exact tetrahedra of Goal A.

\subsection{R2. Boundary regularity with pressure}

We first construct a linear inverse that allows tangential shifts on a fixed domain with a common boundary.

\begin{lemma}[Strip Inverse Lemma]\label{lem:strip_inverse}

Let $\mathcal D=(\R/8\Z)\times(0,2)$ with coordinates $(s,d)$. Let $Y\subset H^1(\mathcal
D;\R^3)$ have zero upper trace and lower trace in $M_0=\{z:\sum z_i=0\}$. For $0<\sigma<1$ let
$Y_\sigma=Y\cap C^{1,\sigma}(\overline{\mathcal D})$ with the latter norm. For data $F\in
C^{0,\sigma}(\overline{\mathcal D};\R^{3\times2})$, $f\in C^{0,\sigma}(\overline{\mathcal
D};\R^3)$ define $\ell(v)=\int(F:Dv+f\cdot v)$ on $Y$. There is a unique $z=S\ell\in Y$
satisfying
\[
 \int Dz:Dv=\ell(v)\quad(v\in Y),\qquad
 \|z\|_{1,\sigma}\le C_\sigma(\|F\|_{0,\sigma}+\|f\|_{0,\sigma}).
\]
The solution belongs to $Y_\sigma$. The inverse is linear and bounded on the data space
modulo the kernel of $(F,f)\mapsto\ell$, with the quotient norm given by the infimum of
the displayed data norms over representations of $\ell$.

\end{lemma}

\begin{proof} Both spaces are closed kernels of the upper trace and the sum of lower traces,
continuous into $H^{1/2}$ and $C^{1,\sigma}$ respectively. The vertical fundamental theorem and
zero upper trace give Poincar\'e. Lax--Milgram supplies the unique weak solution and bounds its
$H^1$ norm by the data. Two representations of one functional give a difference with zero
gradient by testing against that difference, hence identical solutions. The data map is
continuous into $Y^*$ by Cauchy--Schwarz, so its kernel is closed.

Rotate the three components by an orthogonal matrix with first row $(1,1,1)/\sqrt3$. The first
component has Dirichlet data zero at both ends. The other two have upper Dirichlet data and
lower conormal condition $(Dz_j-F_j)\cdot n=0$ in the weak sense. Each equation is $-\Delta
z_j=f_j-\divg F_j$ in the rotated variables. Use Gilbarg--Trudinger~\cite[Theorems 8.32 and
8.33]{gilbarg_trudinger2001} (interior and Dirichlet divergence Schauder estimates). Their local
versions on smaller disks and Dirichlet half-disks bound $C^{1,\sigma}$ by the sup norm and
H\"older data. Here the leading matrix is the identity. We give the conormal reduction to the
interior estimate explicitly.

On the lower half-chart write $g(s)=F_{j,d}(s,0)$. Subtract $H(s,d)=d(\zeta_d*g)(s)$, using a
smooth compactly supported mollifier of integral one at scale $d$. This has zero trace, $H_d=g$
on the side and $\|H\|_{1,\sigma}\le C\|g\|_{0,\sigma}$. Indeed cancellation in each
differentiated kernel gives $|DH-(0,g(s))|\le C d^\sigma [g]_\sigma$ and $|D^2H|\le C
d^{\sigma-1}[g]_\sigma$. Compare points closer than half their depth by integration and all
other pairs by the boundary estimates. Now $F_j-DH$ has zero normal trace. Reflect $z_j-H$
evenly, its new tangential flux and $f_j$ evenly, and its new normal flux oddly. All data are
H\"older and adding the two reflected tests gives the interior weak equation without a seam
term. Local boundedness on the smaller charts follows from the scalar local $L^2$ to sup
estimate \cite[Theorem 8.17]{gilbarg_trudinger2001}, using the same reflection for the natural
modes. For zero Dirichlet data odd reflection of the solution and scalar source, odd tangential
and even normal flux suffice for that boundedness estimate with bounded data. One can apply the
Schauder bounds first to smooth approximations of the data with uniformly bounded H\"older
norms. The constant-coefficient solutions are smooth up to each separate boundary by tangential
difference quotients and the equation for the second depth derivative. Energy convergence and
passage of the uniform H\"older inequalities then give the claimed estimate for the original
data. A finite periodic cover has no junction between boundary types.
\end{proof}

\begin{theorem}[Pressure-inclusive analyticity]\label{thm:pressure_analyticity} Every open edge
and incident sheet up to that edge is real analytic locally. On annuli at tips the rescaled
derivatives of each fixed order obey linear estimates in the initial rescaled deviation and
scaled pressure.

\end{theorem}
\begin{proof}

Locally there are exactly three distinct embedded multiplicity-one hypersurfaces in Euclidean
dimension three with only a common one-dimensional boundary. It and the sheets are
$C^{1,\gamma}$ to the side, interiors are smooth, the angle is constant and nondegenerate and
the conormals sum to zero. The minimal equation holds for all three sheets at $e_{24}$ and $e_{8}$. It
fails for the two $F_1$ sheets at $e_{12}$ and $e_{48}$. A common graph projection can be chosen with depth
axis along one conormal, with other projected depths $-1/2,-1/2$ and different slopes
$\pm\sqrt3$ on that side. Thus even a hodograph using the difference of those heights has a
nonzero depth derivative. We prove the result directly for all four types, retaining the
pressure terms.

\emph{Flatten the unknown boundary simultaneously.} Use the edge point as origin. In this local
construction $T$ denotes the tangent vector. Choose a frame with tangent $T$, three inward
directions (reversing the previous conormal convention) $\eta_i$ and $n_i=T\times\eta_i$. The
$n_i$ sum to zero and $\sum n_i\otimes n_i=(3/2)I$ transversely. In common half-disk coordinates
$(s,d)$ put
\[
 L_i(u)=\eta_i\cdot\tfrac23\sum n_j u_j,\qquad
 X_i=sT+(d+L_i(u))\eta_i+u_i n_i,\qquad \sum u_i(s,0)=0.
\]
To obtain the coordinates, project each small-slope sheet on its own tangent half-plane and
flatten its projected $C^{1,\gamma}$ boundary, extending the height across by
$3h(s,-d)-2h(s,-2d)$ in flattened coordinates on the other side. On a smaller patch solve
$u_i=h_i(s,d+L_i(u))$ by contraction, since the extended slopes are small after dilation. The
inverse matrix of this finite system is uniformly bounded, as are its H\"older norms by the
product rule. At $d=0$ the actual common point solves it by the frame identity. The derivatives
of the planar depths are $1+O(|Du|)>0$, so $d>0$ uses only physical sheets. In the interior all
coordinate changes are smooth.

With $A_0(Du)$ the sum of the three area densities, summand $i$ is
\[
 \sqrt{(1+\partial_d L_i)^2+u_{i,d}^2+
 ((1+\partial_dL_i)u_{i,s}-(\partial_sL_i)u_{i,d})^2}.
\]
Its linear term is $\partial_dL_i$, summing to zero. Its quadratic term is $|Du_i|^2/2$. Hence
$DA_0(0)=0$, $D^2 A_0(0)=I$. For local tests $v$ with zero sum on the side, the three velocities
$L_i(v)\eta_i+v_i n_i$ coincide there. Integration of first variation on $d>\epsilon$, followed
by the continuous trace limit, gives
\[
 \int DA_0(Du):Dv=\int b(Du)\cdot v,\qquad
 b(Du)\cdot v=\sum p_i (X_{i,s}\times X_{i,d})\cdot(L_i(v)\eta_i+v_i n_i)
\]
where $p_i=a(p_b-p_c)$ in the orientation of the cross product at physical scale $a$. Thus the
coefficients are analytic in the slopes and all fixed-order norms of $b$ on the small slope ball
are $O(a\max |p_{bc}|)$ at scale $a$. The natural condition is projection of the depth flux onto
the zero-sum space equal to zero. At zero slope a decaying mode $c\exp(i\xi s-|\xi|d)$ satisfies
$\sum c_i=0$ and $|\xi|P c=0$ for the zero-sum projection $P$, hence $c=0$ for $\xi\ne0$. This
gives uniform complementing and strong ellipticity on small patches.

\smallskip\noindent\emph{Analytic dependence on tangential shifts.}\enspace
Use the inverse of Lemma~\ref{lem:strip_inverse}.

On the rescaled patch choose $0<\sigma<\gamma<1/2$. Multiply $u$ by a smooth cutoff supported
there up to the bottom and equal to one on a smaller half-disk. Extend by zero on the strip to
get $w\in Y_\sigma$.

Let $R$ denote the weak nonlinear operator (left minus right) on this strip. Thus
$R(z)[v]=\int(DA_0(Dz):Dv-b(Dz)\cdot v)$. Its residual $R(w)$ annihilates tests supported where
the cutoff is one. For a smooth $\chi$ compactly supported there up to the bottom, equal to one
nearer the point, use $F_\lambda(s,d)=(s+\lambda\chi(s,d),d)$. Pull both unknown and test
through this change of coordinates to get $R_\lambda$. Its coefficients acquire only
$DF_\lambda^{-1}$ evaluated at the corresponding image (the inverse matrix of $DF_\lambda$) and
the determinant. There is no composition with unknown spatial data. More explicitly replace
$Dz,Dv$ by $Dz(DF_\lambda)^{-1},Dv(DF_\lambda)^{-1}$ and multiply both integrands by $\det
DF_\lambda$. In particular
\[
 S\{R_\lambda(w\circ F_\lambda)-R(w)\}=0
\]
because changing the test only changes it in the homogeneous patch. This equation in an
independent variable $z$ replacing $w\circ F_\lambda$ is analytic from $Y_\sigma$ to itself
by the H\"older algebra and the strip inverse. Indeed, putting
$\mathcal A_\lambda(z)=S(R_\lambda(z)-R(w))$, we have
\[
 D_z\mathcal A_0(w)[h]-h
 =S\left[v\mapsto\int\big((D^2A_0(Dw)-I)Dh:Dv-Db(Dw)[Dh]\cdot v\big)\right].
\] Thus the derivative at $(0,w)$ differs from identity by at most
$C(\|w\|_{1,\sigma}+a\max|p_{bc}|)$. Shrink the patch so this is below $1/2$. On a fixed small
complex parameter disk the map $z\mapsto z-\mathcal A_\lambda(z)$ is therefore contractive
on a fixed small ball around zero. Its value at zero is $O(\|w\|_{1,\sigma}+a\max
|p_{bc}|)$. Shrinking the patch again makes the ball invariant. Uniform convergence of the analytic iterates on smaller parameter disks gives an analytic fixed point with this same bound. Real compositions converge in
$C^{1,\sigma}$ since the original exponent is larger, so uniqueness identifies the branch.
Cauchy estimates bound every $\partial_s^j u$ in $C^{1,\sigma}$ on the smaller half-disk
linearly in the same size, with constants depending on $j$.

The interior strong equations solve for $u_{dd}$ by the positive depth block, with right side
analytic in $Du,u_{ss},u_{sd}$ and scaled pressure. This extends the second derivatives to the
side with $C^{0,\sigma}$ bounds, then differentiation supplies every fixed order by induction.
For analyticity, $U=(u,u_s,u_d)$ satisfies a first-order analytic system $\partial_d
U=F(U,\partial_s U)$ with analytic initial profiles at any fixed depth by the parameter
argument. The analytic Cauchy theorem gives joint analyticity up to the edge. To justify
uniqueness here even among these tangentially analytic solutions, the parameter bounds give a
common complex $s$ disk with uniform sup bounds for $U$ and $\partial_s U$, continuously
differentiable in depth on a smaller disk by the equation. The difference from the analytic
solution obeys $\partial_d Z=B Z+C\partial_s Z$ with bounded holomorphic coefficients. In the Ovsyannikov iteration, distribute a fixed loss of disk radius $b$ among $k$ equal steps.
Cauchy's estimate costs $k/b$ per tangential differentiation. Since $Z(0)=0$, applying the
integral equation $k$ times gives
\[
 \|Z(d)\|_{\rho-b}\le \sup_{0\le s\le d}\|Z(s)\|_{\rho}
 \frac{\big(C'(1+k/b)|d|\big)^k}{k!}
\]
for the sup norms on complex disks of the indicated radii. The last factor tends to zero for
sufficiently small depth. Thus their germs agree.
Interior analyticity follows also by the same parameter method with both translations on a
compactly localized disk with zero Dirichlet data. The analytic immersions recover analytic
physical strata. Smoothness and bounds concern those strata, with no extra regularity asserted
for arbitrary material gauges.

On unit dyadic shells around an exact tip take finitely many such edge half-disks and interior
disks of uniform relative size by separated limiting rays and initial $C^{1,1/2}$ closeness. Use
$\gamma=2/5$ and local tangent frames, then return to tip frames. The normalized deviations,
including the common curves, are $O(a^\gamma)$ in $C^{1,\gamma}$, and scaled pressure is $O(a)$.
The preceding bounds are linear in this size for each order. In physical units the remainders
are $O_c(r^{1+\gamma})$, where $O_c(r^b)$ means that every fixed number of
$r\partial_r,\partial_\theta$ derivatives obeys the same bound on closed angular shells. This
uniformity is needed for R3. Pointwise analyticity by itself supplies no such constants.

\end{proof}

\subsection{R3. Spectrum and expansion at a tetrahedral vertex}

\begin{theorem}[Tetrahedral tip asymptotics]\label{thm:tip_asymptotics}
Put $\nu_2=t=\pi/l$, $n=2t-1$, and let $d_T$ denote distance to the vertex set. On the six
sheets at a tip, in the synchronized coordinates below, the normal heights have the expansion
\[
 u_f=c_v r^t\Phi_{v,f}(\theta)-p_{bc}r^2/4+O_c(r^{n-\epsilon}),
 \qquad 0<\epsilon<n-2.
\]
The angular profiles are cosines with signed coefficients equal on opposite pairs. The first
term vanishes at $16i$ and belongs to a single invariant line at $24k$ and $6d$. Each closed
face is $C^{1,\beta}$, with
\[
 |A|\le C_A d_T^{\beta-1},\qquad
 |\nabla A|\le C_{A,1}d_T^{\beta-2},\qquad A_{F_3}\equiv0.
\]
Whether the $\nu_2$ amplitudes at $24k$ and $6d$ are nonzero remains open.
\end{theorem}
\begin{proof}

By Theorem~\ref{thm:pressure_analyticity} we can work on closed annuli with uniform rescaled derivative bounds. Use the exact cone, with angular length $l=\arccos(-1/3)$ on each of the six intervals. Use
projection along each limiting ray as common radial parameter on its displaced edge. It is
strictly increasing near zero. Extend the component of the displacement in the sector plane by
linear interpolation of its two end values in angle, and evaluate the actual normal height $u$
in these shifted coordinates. These maps are the identity plus $O_c(r^{1+\gamma})$ with first
derivatives close to identity. They map the boundary rays to the projected arcs and cover a
smaller corner by injectivity and degree. Here $O_c$ also controls traces on the moving sides by
the shell bounds. The end displacement is transverse to the ray and determined by the three
normal traces by the $2/3$ frame formula. In particular an improved bound on those traces
improves the tangential extension with no loss of conormal order. Use the same masks on permuted
sectors.

Denote the limiting unit rays by $t_i$, $0\le i\le3$. In sector $ij$ orient the normal by
$t_i\times t_j$ normalized, measure angle from $i$ and change sign at the other end to use the
outgoing-ray-first convention. Let $M$ be the space of twelve end values with row sums zero, and
$P$ its orthogonal projector. The value constraint is exactly $u_{\mathrm{ends}}\in M$ because
at ray $i$ the three normals $n_{ij}=(t_i\times t_j)/|t_i\times t_j|$ sum to zero and span
$t_i^\perp$. The same signed endpoint convention applies to derivative traces. Linearizing the
area normal equation at a plane gives $\Delta u$, since pure in-plane shifts keep the plane
fixed. For conormal balance the first variation of an inward unit conormal has transverse
component $(\partial_{\mathrm{inward}}u)n_{ij}$ and a longitudinal component from rotation of
the common tangent. The latter sums to zero by the original balance. The three transverse
components sum to zero exactly when the signed derivatives are equal. In scaled derivative norms
the nonlinear residual is therefore
\[
 \Delta u=p_f^{\mathrm{graph}}+O_c(r^{2\gamma-1}),\qquad
 P\partial_{\mathrm{out}}u=O_c(r^{2\gamma}),\quad
 p_f^{\mathrm{graph}}=-(p_b-p_c)
\]
for the chosen orientation. Indeed the interior coefficient error is $O_c(r^\gamma)$ times a
second derivative $O_c(r^{\gamma-1})$, with any scaled pressure error of higher order. The angle
remainder is quadratic in first derivatives. The physical outward derivative in this formula is
the flat sector derivative $\pm r^{-1}\partial_\theta$. Pressure jumps telescope in the signed
rows, so $p_f^{\mathrm{graph}}r^2/4$ has allowed values, zero angular flux and the required
constant Laplacian.

\emph{Link calculation.} The angular operator $L=-\partial_\theta^2$ from the closed nonnegative
form on $H^1$ with endpoint traces in $M$ has compact resolvent, with the zero projected outward
flux condition. For $\sin(zl)\ne0$, solving on each interval gives the signed flux map
$z(\cos(zl)I-PJ|_M)/\sin(zl)$, where $(Jv)_{ij}=-v_{ji}$. On row constants the complementary
compression is minus the normalized adjacency of $K_4$, with eigenvalues $-1,1/3,1/3,1/3$. From
$J^2=I$ the off-diagonal block sends the latter three directions injectively to the $-1/3$
eigenspace on $M$. The remaining skew and symmetric row-zero arrays have dimensions three and
two and eigenvalues $+1$ and $-1$. Consequently, with multiplicities in parentheses,
\[
 \operatorname{spec}(PJ|_M)=\{+1\ (3),\ -1\ (2),\ -1/3\ (3)\}.
\]
Thus below $2t$, $t=\pi/l$, the nonexceptional positive roots are $1$ and $n=2t-1$. Frequency
zero gives the skew constant triples. At $t$ write
$u_{ij}=v_{ij}\cos(t\theta)+b_{ij}\sin(t\theta)$. Reversal gives $v_{ji}=v_{ij}$ and
$b_{ji}=-b_{ij}$. Equal outward derivatives make $b$ constant within each row, hence zero by the
triangle. Opposite pairs of $v$ agree, with the three resulting values summing to zero. These
are all the modes at $t$. In particular there is no eigenfrequency 2. Simplicity of the positive
radial roots within each angular eigendirection excludes a logarithm at $t$.

\emph{Mellin--Kondratiev weight shift with estimates.} Subtract the pressure polynomial and cut
off radially away from the tip. Put $s=\log r$. Multiply the interior equation by $r^2$ and the
flux by $r$. Lift the remaining flux by endpoint-supported smooth angular functions with zero
end value and prescribed signed outward derivative, multiplied by the individual projected flux
components. This costs $O_c(r^{1+2\gamma})$ by R2. The remainder $w$ satisfies homogeneous link
conditions and $(\partial_s^2-L)w=f$, with $f=O_c(e^{(1+2\gamma)s})$ at $-\infty$ and cutoff
errors away from the tip.

For a weight $b>0$ avoiding the frequencies solve in $e^{-bs}w\in L^2(ds\,d\theta)$ by Fourier
transform in $s$ and link eigenfunctions with frequencies $\lambda$. The multiplier is
$((b+i\xi)^2-\lambda^2)^{-1}$. Its absolute value times $1+\xi^2+\lambda^2$ is bounded for fixed
$b$ by separation and the large-frequency bound. Apply it also to each $s$ derivative of the
forcing. The equation then recovers higher ordinary angular derivatives on each closed interval
by induction, without imposing higher boundary compatibility on $f$. Sobolev on overlapping
bounded strips yields $O_c(r^b)$. Start at $b=1.3<1+\gamma$, where the given solution is already
in this space, and solve also at $b'=1.75<1+2\gamma$. The difference solves the homogeneous
equation. Each projection lies in the lower weighted space at $-\infty$ and the upper one at
$+\infty$. Among $e^{\pm\lambda s}$ and the zero-frequency $1,s$, only $e^{ts}$ qualifies.
Completeness thus gives the leading term with remainder $O_c(r^{1.75})$. The recovered
tangential extensions improve to $O_c(r^t)$. Repeat with $\gamma=t-1$ and upper weight
$n-\epsilon$ for any $0<\epsilon<n-2$. Writing $c_v\Phi_v$ for the resulting vector in the
cosine eigenspace (zero allowed), the result in the specified coordinates is
\[
 u_f=c_v r^t\Phi_{v,f}(\theta)+p_f^{\mathrm{graph}}r^2/4+O_c(r^{n-\epsilon}).
\]
Undoing the in-plane correction changes the leading term by $O_c(r^{2t-1})$ and the polynomial
by $O_c(r^{1+t})$, with sectorwise smooth continuation of the profiles across the slightly
shifted sides.

\smallskip\noindent\emph{R4. Symmetry and derivative estimates.}\enspace

In this paragraph use the sector indices local to each orbit, with $01$ chosen as a flat sector
when available. An isometry permuting rays acts on the symmetric end arrays by permutation times
its determinant, because the normals were defined by cross products. At $16i$ the order-three
stabilizer cycles the three opposite pairs, whose common invariant value must be zero. At $24k$
the mirror swaps the last two rays. It fixes the first opposite pair as a pair and interchanges
the other two. With its determinant sign the fixed array is proportional to $(0,-1,1,1,-1,0)$ in
order $01,02,03,12,13,23$. At $6d$ the stabilizer preserves the partition $01|23$, generated by
the two within-pair transpositions and a double transposition exchanging the pairs. The same
line survives. At $24k$ the four potentially active sectors are two $F_1$ and two $F_2$, while at $6d$
they are four $F_2$. All $F_3$ sheets are flat. At $16i$ the three $F_1$ and three $F_2$ therefore have
bounded curvature and are $C^{2,\sigma}$ for $0<\sigma<n-2$ in graph charts. There is no
automatic $C^3$ conclusion there.

The mode is a cosine from an endpoint or a sine from the \emph{centered} angle up to sign. A
sine from an endpoint has zero radial second derivative along that ray. In the correct
convention a nonzero coefficient gives Hessian norm $\sqrt2|c_v v_{ij}|t(t-1)r^{t-2}$ in tangent
coordinates. The ray traces then recover the order of the transverse curvature on incident rays.
The analysis requires no lower bound on the singular coefficients at $24k$ or $6d$.

With $\beta=t-1=0.64426777\ldots$, the shell estimates give $|D^j(u-L)|\le C r^{1+\beta-j}$
through $j=3$ in every fixed transverse graph chart, by inversion of the uniformly transverse
planar maps. The common curves satisfy the corresponding estimates in arclength from either end.
Thus $|A|\le C_A d_T^{\beta-1}$, $|\nabla A|\le C_{A,1}d_T^{\beta-2}$ since $|D^2u|^2$ has the
less singular order $r^{2\beta-2}$. Here $L$ is the tangent affine height, $d_T$ is distance to
the actual torus tips and planar distances use the incident corners in the chosen lift. Nearby
and remote scales are combined by compactness. On comparable shells use the derivative bound
along uniformly short paths and on separated shells compare to the tip, giving the exact
$C^{1,\beta}$ endpoint estimate. The normal has difference $O(r^\beta)$ from the limiting sector
normal. Integrating $r^{p(\beta-1)}r\,dr$ gives $A,D^2u\in L^p$ for $p<2/(1-\beta)$, and $|A|^2$
on faces and $q$ on edges for $p<1/(1-\beta)$. All constants here are qualitative. In particular
$\nu_f$ extends with exponent $\beta$ on each closed face. Only the upper bounds will enter the
stability proof.

\end{proof}

\section{Stratified \texorpdfstring{$C^{1,\alpha}$}{C\string^\string{1,alpha\string}} Nonlinear Local Minimality}\label{sec:stratified}

We construct a parametrization of a nearby cluster in which its normal displacement controls the
full displacement. The main difficulty lies at the tips, where a point value is uncontrolled by
a two-dimensional $H^1$ norm. Our construction recovers translations from annuli. It uses the
derivative estimates of Theorem~\ref{thm:tip_asymptotics} and requires no angle law for the
competitor.

\subsection{Certified geometry for the nonlinear estimates}
We use exact rational and integer arithmetic for incidence and $\PubConstArbBits$-bit outward
enclosures for real inequalities on the equilibrium. We derive the following bounds here, with
the annular and flux calculations in N2 and N6 and the second volume correction in
Section~\ref{sec:l1_minimality}.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Test & Bound and use\\
\midrule
C2-B1 & $\alpha_{\max}>1/2$, projected corner sines $>.92$\\
C2-B2 & $c_{\mathrm{edge}}>\PubConstCEdgeLo$, $c_{\det}>\PubConstCDetLo$\\
C2-B3 & $r_0=\PubConstTipRadiusRZero$, $\lambda_{\min}G_v(r)>\PubConstLambdaMinKFourLo$ for $0<r\le r_0$\\
C2-B4 & $R_d=\PubConstFluxRadius$, $C_{\mathrm{right}}<\PubConstCRightUp$,
$\sigma_{\min}>\PubConstSigmaMinLo$\\
C2-G1 & Unit support $>.37$, site lift radius $<.89$\\
C2-G2 & Two trees with cross-family separation $>.584$\\
\bottomrule
\end{tabular}
\end{center}

\emph{Reproducible integer enumeration.} Work in quarter units modulo 8, retaining an adjacent
pair of site lifts for each representative. In label order use sites
\[
 (000),(444),(204),(604),(420),(460),(042),(046).
\]
Each triple of digits denotes its three coordinates. Start with the identity, use a last-in
first-out stack, left-multiply by the three coordinate sign changes in order, the transposition
of the first two coordinates followed by translation $(444)$, and then the cycle
$(x,y,z)\mapsto(y,z,x)$. Append and push unseen actions in discovery order. The translations are
invariant modulo 8 under signed permutations. This gives 48 distinct actions preserving the
sites, one per signed permutation. The translation is $(444)$ exactly for odd permutation
parity. For $F_1$, $F_2$, $F_3$ use midpoint and label representatives $(102\mid 0,2),(123\mid
2,6),(004\mid 3,2)$ respectively, where the $F_3$ first site uses the neighboring lift. Apply the
actions to the midpoint and both labels. Within each orbit the midpoint stabilizer preserves the
unordered pair and the projected disk. Its respective orders are $2,2,8$, giving $24,24,6$
distinct faces. A chamber swap reverses the normal. The midpoints distinguish all
$\PubConstNumFaces$ faces.

In Cartesian coordinates divide site digits by four. Normalize each of the following direction
vectors separately. They give the two planar axes and the positive height axis in the
representative order.
\[
\begin{array}{c|ccc}
 &U&V&n\\\hline
 F_1&(-2,0,1)&(0,1,0)&(1,0,2)\\
 F_2&(-1,0,1)&(-1,-1,-1)&(-1,2,-1)\\
 F_3&(0,1,0)&(0,0,1)&(1,0,0)
\end{array}
\]
For $F_1$ take origin zero, for $F_2$ take $(1/2,1/2,1/2)$, and for $F_3$ take $(0,0,1)$. Use affine
projections for points, linear ones for displacements. For $F_1$ and $F_2$ $U\times V=-n$ after
normalization. Reverse coordinate order for oriented area, and account for determinant and
chamber-order signs under transport. To see the full incidence explicitly, write
$A=(0,b_k,a_k)$, $U_0=(s_i,s_i,s_i)$, $D=(0,1/2,1)$, $B=(a_k,0,b_k)$ for the center vertices.
Put $m(x,y,z)=(x,-y,z)$, $o(x,y,z)=(1-z,1-y,1-x)$ and $j(x,y,z)=(x,y,2-z)$. Use the cycles
$(A,U_0,B,mU_0,mA)$, $(D,A,U_0,oU_0,oA)$ and $(mA,A,D,jA,jmA,mD)$ respectively, reversing the
first two to orient by $n$. Acting on their endpoints modulo periods and identifying unordered
consecutive pairs gives the $\PubConstNumEdges$ edges. Three cycles meet at each, and the six
sectors at each of the $\PubConstNumVerts$ vertices link the four rays in all six pairs. The
labels in the numerical enumeration use the normal from lower to higher. Either orientation
gives the same $Q$ when the signs above are used.

\smallskip\noindent\textit{Transport from the welded center.}\enspace
The center fan axes in planar coordinates are $(-.04,0),(.30,0)$, checked in both regular and
terminal branches of the pinned curve producer. Radii are below $.439,.408$ and supports above
$.3278,.2496$. The boundaries are simple with winding one. Positive support from every point in
the radius-$.24$ kernel disk implies monotone polar argument and one intersection per ray. With
$r=r_A$ the material estimate gives
\[
 \|DV\|_\infty\le 2r,\quad \|V\|_\infty\le2.8r,\quad
 |\Delta\nu|\le6r,\quad |\Delta\tau|\le4r .
\]
Here and in the next estimates differences are taken at corresponding material points. To see
the first bound, aim a sector of half-angle $\delta_c=.55$ and depth $a d_0$ with $a=.8$ at the
kernel center. Each ray reaches the disk since $.45\sin(.55)<.24$. The far intersection is at
least $.24$ away by concavity of $s\cos\delta_c+\sqrt{.24^2-s^2\sin^2\delta_c}$ on $[0,.45]$ and
evaluation at the endpoints. Average the first-order Taylor formula for $DV$ backwards to the
apex. The affine contribution is bounded by the jet norm. The squared dual weights for the
remaining average of $DV$, the linear term and the integral of $D^3V$ are at most
\[
 \frac{d_0}{\delta_c}\left(\frac{(1+a)^3}{a^2},\ \frac{1+a}{2},\
              \frac{-a-\log(1-a)}2\right)
\]
componentwise. Indeed at radius $t$ the weight distance is between $d_0-t$ and $d_0+t$. Use
sector area $\delta_c a^2d_0^2$, mean squared radius $a^2d_0^2/2$ and bound the integral
remainder by the angular mean of $\int_0^{ad_0} t|D^3V|\,dt$, with squared dual factor
$\int_0^{ad_0} t/(d_0-t)\,dt/(2\delta_c)$. The Taylor estimate follows first inside the chart by
local Sobolev approximation, then up to the sides by R1's weighted continuity argument,
independent of the numerical embedding. One plus the sum is below four. A path from a vertex
through the fan center costs at most $.90$, giving the second bound. The area vector changes by
at most $\sqrt2(1.02)2r+4r^2<3r$. Normalization of a vector of original length at least one
costs at most twice its change, proving the remaining two bounds.

For planar points $x,y$ shrink the kernel disk toward them with radius fraction
$b=|x-y|/(.48+|x-y|)$. The disks touch, yielding an interior path of length
$\le2b(.45+.24)\le2.875|x-y|$. Thus planar transport has lower Lipschitz factor $1-5.75r$. The
welded slope bounds $.107570,.171707$ give true slopes below $.108,.172$ by $(p+2r)/(1-2r)$. The
$F_3$ filling remains planar with edge displacements inherited from its neighbors.

\smallskip\noindent\textit{Site geometry and lifts (C2-G1).}\enspace
For a site $z$ the unit support means $(x-z)\cdot N_{\mathrm{out}}(x)$. The coning estimates on the $\PubConstEmbedBall$ ball in
Section~\ref{sec:goal_a} apply since $r_A<\PubConstEmbedBall$. The two $F_1$
unit supports exceed $.404055,.425593$, both $F_2$ supports exceed $.456680$ and $F_3$ gives exactly
$.5$. Thus all exceed $.37$. Cone each closed face to each incident site by $(1-t)z+tx$ for
$0\le t\le1$, identifying lateral triangles within each chamber. This is the degree-one coning
of Goal A. Positive support gives local radial inverses on the closed sheets by extension. Each
fiber of the compact coning complex is finite, with an apex counted once. Interior regular
values approaching any isolated preimage have positive signed count in its neighborhood. Thus
each local degree is positive, and degree one gives a homeomorphism, including on seams.

To test a radius upper bound directly, take the two adjacent sites in the same lift, using the
actual frames and both signs. On center $F_1$ the common planar foot is zero and the site normal
coordinates are $0,\sqrt5/2$. Height at the V10 vertex $(a_k,0,b_k)$ is
$(a_k+2b_k)/\sqrt5\in(.547,.550)$. With $.63989<a_k<.63990$ and $.29294<b_k<.29295$ from the
four-limb center coordinates, the path through the fan center and the slope bound give height in
$[.448,.649]$ and planar distance below .49. The largest normal distance is below .68. On $F_2$ the
planar foot is $(1/\sqrt8,0)$, the sites have normal coordinates $\pm\sqrt{3/8}$ and the center
is odd across $v=0$. Thus $|h_2|<.079$ and planar distance is below .505. Check
\[
 \max\left(\sqrt{.49^2+.68^2},\sqrt{.505^2+(.079+\sqrt{3/8})^2}\right)+2.8r<.89 .
\]
On $F_3$ the foot is $(0,0,1)$ with normal offsets $\pm.5$. Use $|y|\le.5$, $|1-z|<.401$ at the
center. In the bottom quarter $e_{12}$ has $|dz/dy|\le\sqrt5(.11)/(2-.11)<.131$ and runs to
$(b_k,a_k)$ in $(y,z)$. For $e_{24}$ differentiate the $F_2$ equation $x=0$ along the arm to obtain
$(\sqrt3+h_u)u^\prime=-(\sqrt2+h_v)$. Thus the $e_{24}$ equation gives $-1.03<du/dv<-.64$, with both
$y,z$ decreasing from $(.5,1)$ to that endpoint. Mirror these bounds and maximize the planar
radius on the boundary. Add $2.8r$ for the true boundary. Thus
$\sqrt{.5^2+.5^2+.401^2}+2.8r<.89$. This proves lift diameters below 1.78. The period margin
exceeds $.22$.

The center disks about the \emph{site feet} have radii at least $.3278-.04$ on $F_1$ and
$.2496-|1/\sqrt8-.30|$ on $F_2$ by the fan supports. For $F_3$ the bulk mirror clearance components
exceed .28335 and .18427. The boundary homotopy keeps the feet inside by winding and moves the
projected boundaries by at most $2.8r$. Thus every closed radius-$\PubConstFluxRadius$ disk is
strictly interior. This test also supplies the B4 supports without moving the bump locations
with an unknown graph parametrization.

\smallskip\noindent\textit{Angles and chords (C2-B1 and C2-B2).}\enspace
The true slopes are bounded by $(p+2r)/(1-2r)$, below $.108,.172$ for $F_1$
and $F_2$ respectively. $F_3$ is planar. Write $p_0$ locally for a slope bound. The axial component of
a unit tangent ray is bounded by $p_0/\sqrt{1+p_0^2}\le p_0$, by resolving the ray into planar and
axial parts. Using the conservative bound $b\le p_0$ implemented in gate C2-B1, for two such rays of
dot product $-1/3$, their projected cosine lies between $(-1/3-p_0^2)/(1-p_0^2)$ and $-1/3+p_0^2$.
Projection is invertible on the convex sector. With the certified slope bound $p_0=0.172$,
the displayed cosine bounds give $107.682^\circ<\omega_{fv}<111.962^\circ$ for all $276$
projected angles. The verifier uses the same slope bound $p_0=0.172$ and checks the looser
thresholds $107.599^\circ$ and $112.083^\circ$ (the sharper axial bound
$b=p_0/\sqrt{1+p_0^2}$ yields an even narrower subinterval inside this enclosure). In
particular $\sin\omega_{fv}>.92$ and $\alpha_{\max}>1/2$. The two reflected center pentagons in projection
have chords in $(.31,.60)$ and disjoint chord separation above $.29$. Arm offsets are below
$.019$. On each of $e_{12}$, $e_{24}$, $e_{48}$ and $e_{8}$, integration of the tangent projection gives
length/chord at most $1/\cos(.06)$ in the center plane. With $M=.175/\cos(.06)$, transport of
the tangent and both chord ends gives the following bounds for the minimum tangent-to-chord cosine $c_{\mathrm{edge}}$ and the minimum absolute determinant $c_{\det}$ formed with two incident normals and the unit chord, respectively.
\[
 c_{\mathrm{edge}}\ge\frac{\cos(.06)-M^2}{1+M^2}-4r-\frac{4(2.8r)}{.31}>\PubConstCEdgeLo,
 \qquad c_{\det}\ge\sqrt3\,c_{\mathrm{edge}}/2>\PubConstCDetLo.
\]

For clarity the center projected pentagons are given by the ordered triples
\[
 ((b_k-2a_k)/\sqrt5,0),\ (-s_i/\sqrt5,s_i),\ (a_k/\sqrt5,b_k)
\]
and
\[
 (1/\sqrt2,0),\ (a_k/\sqrt2,(1.5-a_k-b_k)/\sqrt3),\ (0,\sqrt3(.5-s_i)),
\]
completed by reflecting entries three and two across the first axis. The third vertex parameter
satisfies $.40804<s_i<.40805$. These are orthogonal projections of the center vertices. For
disjoint chords take the larger of the two supporting-line distance bounds, using zero on a
straddle. Deviation below $.06$ radians gives offset $\le .30\tan(.06)<.019$. Each orbit has a
curved incident face. Normalizing the change of the endpoint difference costs $4(2.8r)/.31$,
giving the stated tangent-to-chord bound. For two incident normals the absolute determinant with
the unit chord is $\sqrt3/2$ times that cosine.

\smallskip\noindent\textit{Isolation at $r_0=\PubConstTipRadiusRZero$ (C2-B3).}\enspace
In the two curved projections the center .125 caps meet just their two arms by the preceding
disjoint-chord test, since $(.29-.019)(1-5.75r)>.125$. The lower Lipschitz factor keeps the .01
collars separated after perturbation. For $F_3$ use the preceding mirror coordinates. In the lower
half $e_{12}$ has $|y|\le b_k$, $z$ within $.131b_k$ of $a_k$, $e_{24}$ in the right quarter has $b_k\le
y\le.5$ and $a_k\le z\le1$, with monotone $y,z$. Reflect across $y=0$ and $z=1$. The endpoints
are $(\pm b_k,a_k)$ and $(\pm.5,1)$ and the reflected lower endpoints. The boxes and
monotonicity separate each tip from every nonincident arm by more than .01 after perturbation.
The two adjacent halves on the same $e_{12}$ count as one arm through its midpoint. On the other half
of $e_{24}$ the separation from a lower $24k$ point follows from the $z$ gap. Distinct same-face
corners are separated as well. A perturbation bound for $F_3$ positions on its boundary comes
directly from the adjoining $F_1$/$F_2$ material chart.

To exclude unrelated torus pieces use the homeomorphic abstract coning of Goal A. Around any tip
$v$ retain on each incident face just the patch of \emph{spatial} radius .005 about it. Its
boundary on the surface consists of its two adjacent arms and the outer cut. In the curved
charts single radial crossings follow from C2-B2's planar chord control on the center, the .12
tangent-to-radius bound, the slope bound and the derivative perturbation. In $F_3$ use the
preceding monotone boxes and the same spatial arm bounds inherited from the curved faces. For
curved graphs radial level sets have no interior critical points there since the height
difference divided by projected separation is below .51 and slope below .172. Monotone edge
radii give one intersection with each side. Proper continuation from the tangent sector then
gives one arc on each shell.

Cone these patches to \emph{both} adjacent sites. The lateral triangles over the incident arms
glue in pairs within each chamber. The tip is interior to this union in the abstract complex,
and its only possible frontier is over the outer cuts or at the sites. For a point $x=(1-t)z+t
b$ from a cut point $b$ to its site $z$, take the compatible lift. Write $a=|x-v|$ and use $P$
for projection on the face plane. C2-G1's site geometry gives $|(v-z)\cdot n|>.44$,
$|P(v-z)|<.51$ on $F_1$, $F_2$. The preceding path estimate gives $|(b-v)\cdot n|\le .51|P(b-v)|$ by
the initial 2.875 bound, perturbed by the bi-Lipschitz factors, and true slope $<.172$. Hence
\[
 t|P(b-v)|\le a+.51(1-t),\qquad
 .44(1-t)\le a+.51\big(a+.51(1-t)\big).
\]
Thus $1-t<9a$ and $|b-v|\le\sqrt{1+.51^2}(1+9\cdot.51)a/(1-9\cdot10^{-4})<8a$ when
$0<a\le10^{-4}$. For $a=0$ the two inequalities force $t=1$ and $b=v$. In either case a cut
point cannot occur when $a\le10^{-4}$ since the cut radius is $.005$. For $F_3$ the height
difference vanishes, site offset is .5, and the same conclusion holds even with planar distance
.65 from the site foot. Other period shifts cannot be this close since both points are inside
the same lifted site ball of radius $<.89$ and the period is 2. Thus the whole spatial ball of
radius $10^{-4}$ lies inside this union. Its only interfaces are the retained patches, with no
other vertices.

In particular all spatial tips are separated by more than $8r_0$ and nonincident strata by more
than $4r_0$ from each tip. In each projected polygon different tips are more than $.02$ apart
and unrelated arms are more than $.01$ away. For the spatial monotonicity used above, planar
tangents and initial secants deviate from the same chord by at most $.06$ each. Their lifted dot
product, before normalization and per unit planar lengths, is bounded below by
$\cos(.12)-.175^2/\cos(.06)-4r(1.02)-4r^2>0$. The same calculation without the height term works
for the transported projection. Thus the $4r_0$ planar disks isolate single corner sectors.

\subsection{N1. Coordinates, reference extension and competitors}

Fix $0<\alpha<\alpha_{\max}$, $q=1+\alpha$. Use
\[
 [g]_{\alpha,D}=\sup_{x\ne y\in D}|g(x)-g(y)|/|x-y|^\alpha,\qquad
 \|g\|_{1,\alpha;D}=\|g\|_\infty+\|Dg\|_\infty+[Dg]_{\alpha,D}
\]
with interior derivatives continued to the closure. On each face use the lift containing its two
adjacent sites in the chosen frames, with coordinates relative to the fixed origin. Write $P_f$
for the base plane with normal $n_f$ oriented as the chosen normal at small slope, $\pi_f$ for
projection, $x_f^*(y)=y+u_f^*(y)n_f$ over the closed projected disk $\overline{\Omega}_f$ and
$J_0=\sqrt{1+|Du_f^*|^2}$. Vector subscripts $P,n$ denote planar and scalar height components.
Measure face maps after composition with $x_f^*$. These charts are bi-Lipschitz by the path
estimate and by flatness for $F_3$. A reference edge has a chosen unit-speed parametrization
$\gamma_e^*:[0,L_e^*]\to T$, with endpoints and chord taken in its continuous lift. In a compact
open-edge subarc use the ordinary coordinates $\gamma_e^*(s)+y_1 b_1(s)+y_2 b_2(s)$ in a smooth
orthonormal normal frame, shrinking the radius for injectivity. On face interiors use
$x_f^*(y)+t\nu_f(y)$ locally. At endpoints use the conical coordinates of N2, which agree on
each common ray. No fixed width of an open-stratum normal tube at the tips is required.

\smallskip\noindent\textit{Four-sample extension.}\enspace
For each projected tip $p=\pi_f(v^*)$ subtract $L_p$, the affine Taylor polynomial of $u_f^*$
there. On shells of radii $s\le4r_0$ the residual rescaled to unit size has $C^3$ norm $\le C
s^{1+\beta}$ by R4. The two sides have uniformly regular rescaled charts separated on each such
shell by transversality and compactness. In flattened coordinates $(z,d)$ with $d\ge0$ inside,
extend the residual $H$ to $d<0$ by
\[
 \sum_{j=1}^4 a_j H(z,-jd),\qquad
 \sum_{j=1}^4 a_j(-j)^k=1\quad(0\le k\le3).
\]
The Vandermonde matrix is invertible, giving $(a_1,a_2,a_3,a_4)=(10,-20,15,-4)$. Tangential differentiation and the four identities match
all derivatives through order three. Use a collar thinner than a quarter of the chart depth, a
smooth partition on the enlarged unit shell, and a dyadic radial partition with derivatives of
order $k$ bounded by $Cs^{-k}$. Cut off the residual away from the tip, with room beyond $4r_0$
on the outer chart, and add $L_p$ back. This gives a function $U_p$ on the plane, equal to
$u_f^*$ on the disk portion within $4r_0$, smooth to order three off $p$, satisfying
\[
 |D^j(U_p-L_p)(y)|\le C |y-p|^{1+\beta-j}\quad(0\le j\le3).
\]
Comparison on nearby shells and through the center for distant shells gives $C^{1,\beta}$
locally with globally bounded derivatives of order one. Extend $u_f^*$ away from the
radius-$r_0$ disks to a compactly supported $C^3$ function $U_{\mathrm{reg}}$ by ordinary side
charts with the same reflection. Fix disjoint smooth planar cutoffs $\chi_p$ equal to one on
$B_{5r_0/2}(p)$ and supported in $B_{3r_0}(p)$, valued in $[0,1]$. For vertex shifts $h_v=v-v^*$
of size $\le r_0/4$, set
\[
 U_{f,h}(z)=(1-\sum_p\chi_p(z))U_{\mathrm{reg}}(z)
       +\sum_{p=\pi_f(v^*)}\chi_p(z) U_p(z-h_{v,P}).
\]
Then $U_{f,0}=u_f^*$ on the reference domain. The heights include the competitor's vertical
shifts in their differences from this planar recentering.

\begin{definition}[Stratified competitors]
For $E$ to belong to $\mathcal S_\alpha(\Sigma^*,\delta)$ we impose the following conditions.

Require equal volumes and a labelled isomorphism of the closed perimeter supports, preserving
face sides, cyclic incidences, the $\PubConstNumVerts$ matched tips, $\PubConstNumEdges$ open
triple curves and $\PubConstNumFaces$ open sheets. Here the isomorphism means a matching of
strata and their attaching cycles. Each matched edge admits an embedded $C^{1,\alpha}$
parametrization $\gamma_e$ on the same interval with the matched endpoints. Each closed face is
a single normal graph in the fixed direction $n_f$ over the closure of the bounded Jordan
component $\Omega_f(E)$ in the base plane, of height $u_f\in C^{1,\alpha}$. Its boundary is
exactly the specified curves. The nearby lifts agree with the reference period choices along
overlaps. For such a presentation require
\[
 \|E-\Ecal^*\|_{C^{1,\alpha}_{\mathrm{strat}}}:=
 \max\left\{\max_v|h_v|,\ \max_e\|\gamma_e-\gamma_e^*\|_{1,\alpha},\
 \max_f\|u_f-U_{f,h}\|_{1,\alpha;\overline{\Omega_f(E)}}\right\}\le\delta.
\]
This is the maximum norm on the difference data. Membership requires some such presentation.
There is no constraint on angles, symmetries or sums of tangent velocities. In the alternative
homeomorphism formulation one asks for a periodic orientation-preserving homeomorphism matching
chambers and strata with displacement after a common translation bounded facewise in
$\|\cdot\|_{1,\alpha}$ by $\delta$ (or $2\delta$ for an infimum). These neighborhoods agree up
to fixed factors and translation.
\end{definition}

\smallskip\noindent\textit{Shifted-extension estimate and bridge.}\enspace
If $w=I+b$ takes every $p$ to $p+h_{v,P}$ and $\epsilon=\|b\|_{1,\alpha}$ is small, then
$\|U_{f,h}\circ w-u_f^*\|_{1,\alpha}\le C\epsilon$.
Indeed on a corner plateau write $B(y)=b(y)-b(p)$ and $r=|y-p|$. Quasiconvexity gives $|B|\le
C\epsilon r$. Thus $U_p(y+B)-U_p(y)=O(\epsilon r)$ and the derivative change before applying the
chain rule is
\[
 H=\int_0^1 D^2U_p(y+tB(y))B(y)\,dt .
\]
It is $O(\epsilon r^\beta)$ with differences on comparable shells bounded by $C\epsilon
r^{\beta-1}|y-z|$ by R4 and paths outside the half-radius disk. On distant scales use the size
bound. The other term $Db^\top DU_p(y+B)$ has $C^{0,\alpha}$ norm $O(\epsilon)$ by the product
estimate. The regular collar uses ordinary $C^3$ composition. This proves the shifted estimate
before any fixed point argument, including for a homeomorphism whose projected displacement has
small norm. Its projection is globally injective by the lower Lipschitz bound
$1-C_\Omega\epsilon$, and inversion and composition preserve the asserted estimate. Edge
restrictions use the $C^{1,\beta}$ arclength chart.

For a homeomorphism apply this argument to the planar part of its face map. The difference
between the pulled-back new and old heights is the vertical displacement. Subtract the
just-estimated reference change and compose with $w^{-1}$ to obtain the required norm. The edge
and vertex bounds follow by restriction. For independence of the extension choices harmonically
continue the projected edge displacements by N3, which depends only on the reference domain. The
resulting $w$ maps the polygon onto the new disk by the lower Lipschitz estimate and Jordan
separation. Apply the estimate to both extensions and subtract. N5 supplies the converse
homeomorphism.

For $|a|\le r_0/8$ the translated graph of $E-a$ is $u_{f,a}(z)=u_f(z+a_P)-a_n$. Define
$C_{\mathrm{tr,0}}$ as one plus the supremum over faces, $|h|\le r_0/8$ (maximum over tips) and
$0<|a|\le r_0/8$ of
\[
 |a|^{-1}\|U_{f,h}(\cdot+a_P)-a_n-U_{f,h-a}\|_{1,\alpha}
\]
on the base plane. This is finite. The two tip arguments agree exactly on $B_{2r_0}(p)$, leaving
only $-a_n$. On the overlapping regular region the mean value theorem through order two applies
with uniform third derivatives, including derivatives of the cutoffs. A finite cover and sup
bounds for separated points give the global estimate. Thus the translated proximity is at most
$\delta+C_{\mathrm{tr,0}}|a|$.

\subsection{N2. Synchronized annuli on the curved \texorpdfstring{$K_4$}{K4} link}

\begin{proposition}[Annular estimator on the curved tetrahedral link]\label{prop:annular_k4}
There are synchronized coordinates on the six sectors through radius $2r_0$ and a linear
estimator $V_v[\varphi](r)$, $0<r\le r_0$, reproducing translations exactly. Its Gram matrix has
least eigenvalue greater than $\PubConstLambdaMinKFourLo$. For $\varphi=\Psi\cdot\nu$ with
$\Psi$ continuous and facewise $C^{1,\alpha}$,
\[
 |\partial_r^j(V_v[\varphi]-\Psi(v^*))|\le C r^{1+\alpha-j}\max_f\|\Psi\|_{1,\alpha;f},\qquad 0\le j\le2.
\]
For $\varphi\in\Hcoup$ the associated radial field $W$ satisfies $\|W\|_{H^1}\le C_W\|\varphi\|_{H^1}$.
\end{proposition}
\begin{proof}
For each tip $v^*$ and physical radius $s$ let the six face sections be written in the
corresponding tangent-sector frames. Write $u_\theta$ for a unit tangent-plane ray, $n_0$ for
the limiting normal and $\lambda$ for latitude. We first establish the uniform bounds used to
define coordinates. In the numerical estimates here $r_A$ is the material radius.

\emph{Quantitative angular guard.} Up to spatial distance $2r_0$ from a true tip the
corresponding center planar radius is below $10^{-4}$ by the lower Lipschitz bound. For the
center on a projected arm integrate $.13 d_0^{-.36}$ using the tangent-to-radius bound and
$ds/dr_{\mathrm{planar}}\le1.05$. Over a circular section of angle at most 2 and then down the
incident arm the gradient variation is at most
\[
 .23(2+1.05/.64)(10^{-4})^{.64}<.0024 .
\]
The six projected center cap openings are each below $113^\circ$ by direct interval comparison.
The projected-to-spatial speed ratio exceeds $.98$ and the tangent makes at most $.12$ radians
with the secant, giving $ds/dr_{\mathrm{planar}}\le1/(.98\cos(.12))<1.05$. Each arm's radial
direction changes from the endpoint tangent by at most $.13(1.05)(10^{-4})^{.64}/.64<.0006$.
Lift the planar tangent via $(t,Dh\cdot t)$ and normalize. Before normalization its variation
costs at most $1.02(.0006)+.0024$, and normalization costs at most a factor two. Include both
endpoint and point perturbations $4r_A$ for tangents and $6r_A$ for normals. The resulting
uniform bounds relative to the \emph{actual} limiting directions are .007 and .005 respectively.
$F_3$ uses its constant normal and the same spatial edges. This computes first-jet oscillations
throughout the required ball, independently of a numerical endpoint curvature constant for the
solution.

In axes of a true tangent sector write the radial direction
$e=\cos\lambda\,u_\theta+\sin\lambda\, n_0$, with $u_\theta$ in the tangent plane. One has
$|\sin\lambda|\le .02$ by integrating the normal deviation on paths of length $\le4s$ to the tip
for spatial radius $s$. Such paths exist by the projected quasiconvexity and slope bounds. For
the oscillation estimate on the path one may use the whole center cap up to $10^{-4}$, since the
path from a point of radius $2r_0$ to the tip has length below $8r_0$ and
$8r_0/(1-5.75r_A)<10^{-4}$. $F_3$ has $\lambda=0$. Tangent oscillation along each edge places its
normalized secant within .014 of the corresponding ray, giving endpoint polar angle error below
.02. The sphere is transverse to the sheet and sides. On the spherical section $\nu\cdot
e_\lambda$ is positive, where $e_\lambda=\partial_\lambda e$. Indeed $|e_\lambda-n_0|\le .021$
and $|\nu-n_0|\le.005$. Thus angular projection has no critical point. The single arc identified
above cannot acquire a full extra turn, by continuous continuation from the cone with its
endpoints restricted to those angular neighborhoods. In $(s,\theta)$ the area factor divided by
$s$ is
\[
 \frac{\cos\lambda}{|\nu\cdot e_\lambda|}\in[1-.002,1+.002].
\]
This follows by taking the $e_\lambda$ component of the cross product. The normal projector
perturbation in operator norm is at most .005.

In particular a section has the form $v^*+s e(s,\theta)$ on a single interval
$[\theta_-(s),\theta_+(s)]$. Use $\theta=\theta_-(s)+(\theta_+(s)-\theta_-(s))\vartheta/l$,
$0\le\vartheta\le l$. This synchronizes endpoint radii on all incident sheets. The shell map
after division by the scale has derivative $I+O(r^\beta)$ in tangent coordinates by R4, and
Jacobian $1+O(r^\beta)$. For the unrescaled polar angle the additional graph and coarea factors
are $1+O(r^{2\beta})$ since height divided by radius and slopes are $O(r^\beta)$. One may
instead use the weaker $O(r^\beta)$ throughout. Curved evaluation of a flat piecewise-linear
field means its synchronized pullback, or its linear expression on tangent projections with
$O(r^{1+\beta})$ discrepancy.

Choose a nonnegative $\eta\in C_c^\infty((1/2,1))$ with $\int t\eta(t)\,dt=1$. Define
$k(t)=2\eta(t)-\eta(t/2)/4$ and $K_r(s)=r^{-2}k(s/r)$. For $0<r\le r_0$ put
$A_r=\{r/2<|x-v^*|<2r\}\cap\Sigma^*$ and define, using the actual normal on each face,
\[
 R_r[\varphi]=\int_{A_r}K_r(s)\varphi\nu\,d\Hm^2,\quad
 G_v(r)=\int_{A_r}K_r(s)\nu\otimes\nu\,d\Hm^2,\quad
 V_v[\varphi](r)=G_v(r)^{-1}R_r[\varphi].
\]
Fix $0\le\chi_0\le1$ smooth, one on $[0,1/2]$, supported in $[0,1)$. For a tuple $V$ write
$W[V](x)=\sum_v\chi_0(s_v/r_0)V_v(s_v)$ with $s_v=|x-v^*|$ in the isolated ball and zero
summands outside. At the center use the limit when it exists.

The moments of $k$ against $t,t^2$ are $2-2^2/4=1$ and $2-2^3/4=0$. Its absolute first moment is
$2+2^2/4=3$ by disjoint supports. Six flat normal projectors sum to $2I$ by tetrahedral isotropy
and trace, hence $G_0=2lI$ for the flat construction. Comparing each angular integral to its
flat value costs at most $.04+.002(1.96)+.005(1.002)(1.96)$ since $l+.04<1.96$. Taking the
operator norm after integrating gives
\[
 \lambda_{\min}(G_v(r'))\ge 2l-18\big(.04+.002(1.96)+.005(1.002)(1.96)\big)>\PubConstLambdaMinKFourLo>1
 \quad(0<r'\le r_0).
\]

\emph{Two mapping estimates.} For a continuous vector field $\Psi$ on the skeleton, piecewise
$C^{1,\alpha}$, let $\varphi=\Psi\cdot\nu$ and $h_v=\Psi(v^*)$. Then for $0\le j\le2$
\[
 |\partial_r^j(V_v[\varphi]-h_v)|\le C r^{q-j}\max_f\|\Psi\|_{1,\alpha;f}.
\]
Write $\tilde\eta=k$, $G=G_v(r)$ and $R=R_r$ locally. For a constant $h$, $R[h\cdot\nu]=Gh$
identically, also after all radial derivatives. For a linear sector term only its flat radial
integral vanishes, independently on each sector. For $k=0,1,2$ differentiate
$r^{-2}\tilde\eta(s/r)$ at fixed $s$. These kernels have size $O(r^{-2-k})$ and still integrate
to zero against $s^2ds$. For $k=2$ the numerator is $6\tilde\eta+6t\tilde\eta'+t^2\tilde\eta''$.
The angular limits, normal and area errors cost $O(r^{1+\beta-k})$ on a degree-one field. The
Taylor error after subtraction of $\Psi(v^*)$ and the sectorwise differential applied to the
tangent projection costs $O(r^{1+\alpha-k})$. Similarly $|(G-G_0)^{(k)}|\le C r^{\beta-k}$.
Differentiating $G(V-h)=R[(\Psi-h)\cdot\nu]$ proves all three weighted estimates. Radial
differentiation in space and the two-scale comparison give a vanishing gradient at the center.
No vertex $C^2$ assumption or relation among the four ray velocities appears.

In particular $G^{-1}$ and its first two derivatives are bounded by $Cr^{-j}$ in order $j$. If
$|\varphi(x)|\le B s_v^q$ on every $2r_0$ ball, the same conclusion with $h=0$ and right side
$CB r^{q-j}$ follows by integrating the differentiated kernels, without derivatives of
$\varphi$.

For general coupled $H^1$ data consider the flat annulus of radii $1/2,2$. A constant on each
sector gives antisymmetric values on the ordered pairs of four chambers. The signed sums require
zero circulation on every triangle, hence these values are differences of four potentials (fix
one potential to zero and use the triangles through that label). They are exactly $c\cdot n^0$
for a common vector $c$ and the flat face normals $n^0$. Indeed the normals are the differences
of the four vectors $-\sqrt{3/8}\,t_i$ indexed by opposite chambers, which are affinely
independent. On the fixed connected link annulus, a normalized sequence orthogonal in the sense
of zero flat moment with gradient tending to zero has an $L^2$ limit by Rellich. Weak trace
convergence preserves the constraints, so it is a constant tuple killed by an operator
reproducing that tuple, a contradiction. Apply this Poincar\'e inequality after subtracting the
flat translation moment of the synchronized pullback. For the pulled-back datum $f$, the
difference between the flat and curved recovered vectors is at most $Cr^\beta\|f\|_2$, since
both moment kernels (including normal and Jacobian) and the two Gram matrices differ by
$O(r^\beta)$ on the unit annulus, with uniformly bounded inverses. Replacing the constant normal
by the varying normal costs the same. Rescale the $L^2$ norm by $r$ and the gradient norm by
one. With $A_r$ the shell,
\[
 \|\varphi-V(r)\cdot\nu\|_{2,A_r}
 \le C(r\|\nabla\varphi\|_{2,A_r}+r^\beta\|\varphi\|_{2,A_r}).
\]
Freezing $V(r)$ in the derivative of $R$ gives $V'=G^{-1}R'[\varphi-V(r)\cdot\nu]$. Hence
$|V|\lesssim r^{-1}\|\varphi\|_2$ and $|V'|\lesssim
r^{-1}\|\nabla\varphi\|_2+r^{\beta-2}\|\varphi\|_2$ on the shell. Integration with $r\,dr$ uses
overlap $\log 4$ and $\|\varphi\|_{2,A_r}^2\lesssim r^{4/3}\|\varphi\|_{H^1}^2$ from $L^6$. The
remaining exponent $2\beta-5/3>-1$ suffices. Coarea and the fixed cutoff yield the $H^1$ bound
for $W$ including its cutoff derivative. For nonsmooth data extend across the tip by the zero
$H^1$ capacity of a point in two dimensions, or truncate componentwise and use logarithmic
cutoffs.
\end{proof}

\subsection{N3. Harmonic extension at corners}

\begin{lemma}[Harmonic extension at a corner]\label{lem:harmonic_corner}
Let $\Vcal_f$ denote the projected corners. Choose a common $\rho_0\le r_0/4$ so the enlarged
sectors in the following proof contain the corresponding portions through $\rho_0$ and the disks
are disjoint. For each reference disk let $H_f$ be harmonic extension, componentwise for
vectors.
\begin{enumerate}[leftmargin=*]

\item For continuous boundary data $g$ of piecewise $C^{1,\alpha}$ norm at most $M$ in side
arclength, $\|H_fg\|_{1,\alpha}\le C_{\mathrm{Sch}}M$.
\item For continuous data alone, if $|g(z)|\le M_0\min(\rho_0^q,\dist(z,\Vcal_f)^q)$ on the
\emph{whole boundary}, then $|H_fg(y)|\le C_{\mathrm{bar}}M_0\min(\rho_0^q,\dist(y,\Vcal_f)^q)$
on the closed disk.
\item For arbitrary $H^{1/2}$ boundary data the unique weak solution satisfies
$\|H_fg\|_{H^1}\le C_H\|g\|_{H^{1/2}}$. No continuity is presumed.
\end{enumerate}
\end{lemma}

\begin{proof} The whole-boundary hypothesis in assertion 2 controls the circular cut. At each
boundary point a positive exterior cone gives regularity for the Perron problem. The global
trace right inverse on bounded Lipschitz domains, energy minimization and Poincar\'e with
boundary trace give assertion 3, including the full cross terms. For piecewise smooth H\"older
data continuity at the corners makes the trace globally Lipschitz by transversality. The weak
and Perron solutions agree by approximating the data by smooth restrictions in both the trace
norm and the uniform norm (extend Lipschitzly and mollify, use uniform Lipschitz domination in
the double integral). For smooth restrictions solve with continuous boundary values by the
exterior cone barriers and weak comparison. This avoids presupposing finite energy on an
arbitrary artificial half-disk.

At a projected corner of opening $\omega$ use polar coordinates $(r,\theta)$ with limiting sides
at $0,\omega$. In assertion 1 subtract the harmonic affine function $L$ interpolating the value
and the two incoming derivatives. Its gradient has norm at most $2M/|\sin\omega|$. Tangential
cancellation gives $|g-L|\le CM r^q$ on the sides, and on the circular cut the global maximum
and the affine bound cost $CM\rho_0^{-q}r^q$. For the continuous-only conclusion take $L=0$ and
use the stipulated global maximum $M_0\rho_0^q$. With $\eta=\pi-q\omega$,
$\gamma=q+\eta/(3\omega)$, the enlarged angle $[-\eta/(6\gamma),\omega+\eta/(6\gamma)]$ contains
the sides for small fixed $\rho_0$. There
\[
 B=r^q\cos(\gamma(\theta-\omega/2))\ge r^q\sin(\eta/6),\qquad
 \Delta B=(q^2-\gamma^2)B/r^2<0 .
\]
Compare every signed scalar projection. Use the nearest corner and the global maximum elsewhere.
This proves the continuous-only assertion and the order-$q$ remainder in the first assertion.

On shells rescale the remainder by $r^{-q}$. The trace has bounded $C^{1,\alpha}$ norm there,
since its derivative vanishes at the corner with bound $CMr^\alpha$ before scaling. Local
flattenings after recentering and rotating give uniformly elliptic divergence coefficients in
$C^{0,\alpha}$. Extend the trace locally constant in the flattened normal direction and subtract
it. The local Dirichlet estimate of Gilbarg--Trudinger~\cite[Theorem
8.33]{gilbarg_trudinger2001}, with this H\"older flux and the sup estimate on a larger shell
gives a uniform $C^{1,\alpha}$ bound on smaller shells, away from artificial circular cuts.
Adjacent shells overlap. For separated radii the scaled-back bound $|D(H_fg-L)|\lesssim
Mr^\alpha$ suffices. This checks both uses of the lemma without any second derivative of a
competitor.
\end{proof}

\subsection{N4. Gauge slice and slave estimate}

\begin{theorem}[Gauge slice]\label{thm:gauge_slice} For sufficiently small proximity $d_1$ the
image determines a unique solution in the ball below, with
\[
 \max_f\|\Psi\|_{1,\alpha;f}\le C_{\mathrm{slice}}d_1,\qquad
 \|\Psi\|_{H^1(\Sigma^*)}\le C_{\mathrm{slave}}(\alpha)\|\Psi\cdot\nu\|_{H^1(\Sigma^*)}.
\]
Its vertex and edge restrictions agree on all incident faces. The first estimate uses only the
geometric class, and the second requires no volume correction. The centered radial unknown
depends Lipschitz continuously on translation in the common ball.
\end{theorem}
\begin{proof}

\smallskip\noindent\textit{Definition of the map.}\enspace
Take $E\in\mathcal S_\alpha(\Sigma^*,\delta)$ and allow $|a|\le\rho\le r_0/8$. Use the common
proximity $d_1=\delta+C_{\mathrm{tr,0}}\rho$ for all $E-a$. The case $a=0$ alone permits
$d_1=\delta$. Write $h_v(a)=v-a-v^*$ and $\gamma_{e,a}=\gamma_e-a$, and use $u_{f,a}$ from N1.
Define
\[
 \begin{split}
 X_{\mathrm{gauge}}&=\{U\in\prod_{v^*} C^2((0,r_0];\R^3):\|U\|_X<\infty\},\\
 \|U\|_X&=\max_{v^*}\sup_{0<r\le r_0}
 (r^{-q}|U_v(r)|+r^{-\alpha}|U'_v(r)|+r^{1-\alpha}|U''_v(r)|),\\
 B_{\mathrm{gauge}}(a,d_1)&=h(a)+\{U\in X_{\mathrm{gauge}}:\|U\|_X\le R(d_1)\},
 \qquad R(d_1)=2C_{\mathrm{init}}d_1.
 \end{split}
\]
The metric is $\|V_1-V_2\|_X$. Cauchy sequences converge in $C^2$ on every compact subinterval,
and passage to the limit in the uniform weighted Cauchy bound gives completeness. Constants will
be fixed using arbitrary trial radii $R$ with $\epsilon=d_1+R$ small, before specializing $R$.
Use the following four steps.
\begin{enumerate}[leftmargin=*]

\item Extend $V=h(a)+U$ by $W=W[V]$ of N2 on the torus, with $W(v^*)=h_v(a)$. Put
$\Psi(v^*)=h_v(a)$. Then $\|W\|_{1,\alpha}\le C_{\mathrm{emb}}\epsilon$. Indeed the gradient of
its variable part near a center is bounded by $Rr^\alpha$, and its Hessian by $2Rr^{\alpha-1}$
in operator norm and $(1+\sqrt2)Rr^{\alpha-1}$ in Frobenius norm. The radial part is
$U''\otimes e_r\otimes e_r$ and the transverse part is $(U'/r)\otimes(I-e_r\otimes e_r)$, where
the projection has rank two. Integrate on comparable shells and compare through zero at
separated scales. The cutoff terms on the fixed outer shell are bounded by $C(r_0)\epsilon$.
\item On each edge take the fixed unit chord $u_e=(v_+^*-v_-^*)/|v_+^*-v_-^*|$. In its lift define
\[
 \begin{gathered}
 \sigma_e(t)=\gamma_{e,a}(t)\cdot u_e,\qquad
 \tau_e(s)=\sigma_e^{-1}((\gamma_e^*(s)+W(\gamma_e^*(s)))\cdot u_e),
 \\
 \Psi_e(\gamma_e^*(s))=\gamma_{e,a}(\tau_e(s))-\gamma_e^*(s).
 \end{gathered}
\]
\item On each face use the common projected boundary values to set
\[
 \begin{gathered}
 b_f=H_f[(\Psi_e\circ x_f^*)_P] ,\quad w_f(y)=y+b_f(y),\\
 \Psi[V,a](x_f^*(y))=b_f(y)+(u_{f,a}(w_f(y))-u_f^*(y))n_f.
 \end{gathered}
\]
The bracket denotes the data assembled over every side. The lifted normal difference, in the
oriented frame, is
\[
 \varphi_f[V,a]=J_0^{-1}\{u_{f,a}(w_f(y))-u_f^*(y)-Du_f^*(y)\cdot b_f(y)\}.
\]
Thus it is the component of the actual vector displacement in the old unit normal direction.
\item Form $\mathcal T_a(V)_v(r)=G_v(r)^{-1}R_r[\varphi[V,a]]$ on each tip annulus. The vertex
moment equations are $G_v(r)V_v(r)=R_r[\varphi[V,a]]$ for every $0<r\le r_0$. The chord
equations enforce $(\Psi-W)\cdot u_e=0$, and the harmonic equations fix the remaining in-plane
motion.
\end{enumerate}

\smallskip\noindent\textit{Forward estimate for arbitrary small trials.}\enspace
In the following bounds each auxiliary constant can be taken as one plus the supremum of the
stated output/input ratios over nonzero inputs in its specified range. For linear maps use the
operator norm enlarged to at least one. We establish uniform bounds on a fixed preliminary range
before defining the ball.

Suppress $a,e$ and write $\gamma=\gamma^*+\eta$, $\sigma=\gamma\cdot u_e$, and
$\sigma(\tau(s))=(\gamma^*(s)+W(s))\cdot u_e$ with $W$ restricted to the edge. Both derivatives
exceed $.8$ once $(1+C_{\mathrm{emb}})\epsilon<\PubConstCEdgeLo-.8$. The speed of
$\gamma\circ\sigma^{-1}$ is at most $(1+d_1)/.8\le2$. Endpoints match, hence $|\tau-s|\le
C\epsilon\min(s,L-s)$ by integrating the mismatch from either end. Then
\[
 \tau'-1=
 \frac{(\gamma^{*\,\prime}(s)-\gamma^{*\,\prime}(\tau)+W'-\eta'(\tau))\cdot u_e
 }{\sigma'(\tau)} .
\]
R4 first gives sup norm $O(\epsilon)$ for this expression. Apply N1 in one dimension to the
first difference using only that sup bound on $(\tau-s)'$. The integral containing
$\gamma^{*\,\prime\prime}$ has shell Lipschitz bound $C\epsilon r^{\beta-1}$ by the third
derivative estimate. The denominator has a uniformly H\"older inverse since $\tau$ is Lipschitz.
Thus $\|\tau'-1\|_{0,\alpha}\le C\epsilon$, giving the required edge estimate at both ends. This
argument would fail with just a H\"older translation modulus for the tangent.

In detail the first numerator term is bounded by $C\epsilon r^\beta$ at distance $r=\min(s,L-s)$
from the ends, by integrating the second derivative on the short segment. That segment lies at
distance at least $r/2$ from the ends for small $\epsilon$. The resulting sup bound on $\tau'-1$
permits the shell argument just given. The identity
$\Psi_e=\gamma^*(\tau)-\gamma^*(s)+\eta(\tau)$ gives a $C^{1,\alpha}$ norm at most
$C_E\epsilon$, also in each reference projected side coordinate after enlarging $C_E$ by the
fixed chart factors.

Put $C_P=C_{\mathrm{Sch}} C_E$ for this paragraph. Then $\|b_f\|_{1,\alpha}\le C_P\epsilon$. Fix
a common reference path constant $C_\Omega\ge1$ and impose $C_\Omega C_P\epsilon\le1/4$. This
makes $w_f$ globally lower Lipschitz with factor $3/4$, locally orientation preserving with
determinant at least $9/16$, and at most $5/4$ Lipschitz. Its boundary homeomorphism follows
from the strictly increasing chord matches. Jordan separation and invariance of domain give
exactly the bounded disk as image of the interior, with a uniformly $C^{1,\alpha}$ inverse. The
lifts reproduce the full edge displacement since the new boundary points are on the target
graph. Thus the maps give a homeomorphism of the labelled skeleton by matching all common
boundary values and by the incidence assumption.

In the height increment split off $(u_{f,a}-U_{f,h(a)})\circ w_f$, bounded by
$C_{\mathrm{comp}}d_1$ by the chain rule and the preceding uniform bounds. The rest is bounded
by $C_{\mathrm{shift}}C_P\epsilon$ by N1. With
$C_*=1+C_P+C_{\mathrm{comp}}+C_{\mathrm{shift}}C_P$
we have $\max_f\|\Psi[V,a]\|_{1,\alpha;f}\le C_*\epsilon$. Here $C_{\mathrm{shift}}$ is the
uniform N1 composition bound, and $C_{\mathrm{comp}}$ is for pullback by maps with the preceding
bounds. Decrease the preliminary range as necessary for N1. None of these constants uses the
annular update. With $C_{\mathrm{mom}}$ bounding the first N2 estimate in the summed weighted
norm, set
\[
 C_{\mathrm{init}}=1+C_{\mathrm{mom}}C_*,\qquad
 \|\mathcal T_a(h(a))-h(a)\|_X\le C_{\mathrm{init}}d_1.
\]
This uses the forward estimate at $R=0$. N2 also shows the update belongs to the affine space
for each trial.

\smallskip\noindent\textit{Difference estimate and fixed point.}\enspace
For two trials at the same $a$ write $m=\|V_1-V_2\|_X$. Their edge difference vanishes off the
cutoff balls and has norm at most $2m s^q$ inside, $s=|x-v^*|$, by the chord inverse. Let
$C_s\ge1$ bound the ratio of spatial to projected corner distance there, finite by the graph
path bound. Every such projected point has this corner as its nearest corner by separation.
Hence the entire projected boundary difference satisfies assertion 2 of N3 with
\[
 M_0=C m\max(1,(r_0/\rho_0)^{1+\alpha}),\qquad C=2C_s^q .
\]
In particular $|w_1(y)-w_2(y)|\le C_D m r^q$ for $r=|y-p|\le2r_0$, where
$C_D=C_{\mathrm{bar}}C\max(1,(r_0/\rho_0)^q)$. The assertion for $r>\rho_0$ uses the global
maximum.

Join $w_1(y)$ and $w_2(y)$ inside the target closure by transporting a reference path under
$w_1$. Its length is at most $2C_\Omega|\Delta w|$ by the two Lipschitz bounds. Since
$w_1(p)=p+h_{v,P}(a)$, each path point $z$ satisfies
\[
 |z-h_{v,P}(a)-y|\le C_\Omega C_P\epsilon r+2C_\Omega C_D m r^q
 \le C_L\epsilon r,\quad C_L=C_\Omega(C_P+4C_D(2r_0)^\alpha).
\]
Fix the preliminary range further so $C_L\epsilon\le1/8$ and $d_1\le r_0/8$. Thus the path lies
in the $5r_0/2$ plateau and its recentered points stay on comparable shells. By the Hessian
estimate in N1,
\[
 \begin{split}
 |Du_{f,a}(z)-Du_f^*(y)|&\le d_1+C_U C_L\epsilon r^\beta,\\
 J_0\Delta\varphi_f&=\int_{w_2(y)}^{w_1(y)}(Du_{f,a}(z)-Du_f^*(y))\cdot dz .
 \end{split}
\]
Here $C_U$ bounds the rescaled Hessian on the segment to each recentered point. Therefore on
each required $2r_0$ spatial ball, $|\Delta\varphi|\le C_\Delta\epsilon m s^q$ with
$C_\Delta=2C_\Omega C_D(1+C_U C_L(2r_0)^\beta)$. With $C_K$ the second N2 weighted bound for
size-only data, let $C_{\mathrm{lip}}=C_K C_\Delta$. This gives
\[
 \|\mathcal T_a(V_1)-\mathcal T_a(V_2)\|_X\le C_{\mathrm{lip}}(d_1+R)m .
\]
Only the kernels and inverse Gram are differentiated in this inequality.

Let $\epsilon_F>0$ be any common upper cutoff satisfying all the strict preliminary requirements
even at its endpoint. Choose
\[
 \delta_1=\frac{\min(\epsilon_F,1/(4C_{\mathrm{lip}}))}{1+2C_{\mathrm{init}}},\qquad
 R=R(d_1)=2C_{\mathrm{init}}d_1,\qquad C_{\mathrm{slice}}=C_*(1+2C_{\mathrm{init}}).
\]
For $d_1\le\delta_1$ the factor is $\le1/4<1/2$, and
$\|\mathcal T_a(V)-h(a)\|_X\le R/2+R/4=3R/4$.
Banach's theorem proves existence and uniqueness within the displayed closed ball and the slice
bound. Only the inverse chord graph and the face image enter, so reparametrization has no
effect. For the reference image the zero trial solves every equation.

\smallskip\noindent\textit{Translation continuity.}\enspace
Identify the affine balls by subtracting $h(a)$. For $a_j,a$ in the common closed parameter
ball, the centered fixed points are Lipschitz in $X$. Hold $U$ fixed and compare the two trials
$h(a_j)+U$ and $h(a)+U$. On every edge inside the $r_0/2$ plateau, the lifted points \emph{after
adding back the translation} are identical, since $W[h(a)+U]+a$ there is independent of $a$.
Everywhere their difference is $O(|a_j-a|)$ by the chord inverse, also at the endpoints. The
difference of $w_j+(a_j)_P$ and $w+a_P$ is harmonic with these projected boundary differences.
They vanish near all corners, so N3 gives a bound $C|a_j-a|r^q$ near every projected tip and the
maximum principle gives the unweighted bound elsewhere. The original graph is Lipschitz in chord
distance by the transported path estimate. Thus
$|\varphi_j-\varphi+(a_j-a)\cdot\nu|\le C|a_j-a|s^q$
on the moment supports. Exact reproduction of translations and the second N2 estimate give a
Lipschitz bound uniform in the trial for the map $a\mapsto\mathcal T_a(h(a)+U)-h(a)$ in $X$.
Indeed, writing $U(a)$ for the centered fixed point and using contraction gives
\[
 \|U(a_j)-U(a)\|_X\le\tfrac14\|U(a_j)-U(a)\|_X+C|a_j-a|,
\]
so the Lipschitz constant increases by at most $(1-1/4)^{-1}$. The edge, harmonic and graph formulas then give continuity
of the lift in the uniform norm. If the proximity bound is decreased the smaller solution
belongs to the larger ball and is the same by uniqueness.

\smallskip\noindent\textit{Slave estimate including the cross-side trace.}\enspace
For the slave estimate $\varphi=\Psi\cdot\nu$ is coupled by common traces and angle balance. It
belongs to $H^1$ by R4. By N2, $W$ is controlled by $\|\varphi\|_{H^1}$. So is
$z=(\Psi-W)\cdot\nu=\varphi-W\cdot\nu$ by $A\in L^3$ and $H^1\hookrightarrow L^6$. Let $\tau$
denote the unit edge tangent in chord orientation. The matrix with rows $\nu_1,\nu_2,u_e$ has
determinant in absolute value $\sqrt3\,(\tau\cdot u_e)/2$ before inversion, hence exceeds
$\PubConstCDetLo$. Its inverse recovers the edge residual displacement from $(z_1,z_2,0)$ and is
a bounded $H^{1/2}$ multiplier. Indeed by R4 and the determinant bound the inverse is
$C^{0,\beta}$. Expanding a product difference in the trace seminorm contributes at most a
constant times the original seminorm squared plus the squared $L^2$ norm times $\int_0^1
t^{2\beta-2}dt<\infty$.

Cross-side kernels are bounded by $C/(s+t)^2$ near a tip by transversality, with spatial radial
variables on both sides. To bound the cross terms split the product difference and integrate
$1/(s+t)^2$ first in the opposite parameter. This leaves Hardy integrals with weight $1/s$. For
$\rho/2<s<\rho$ inside the plateau freeze $V_\rho=V(\rho)$. Split
$z=(\varphi-V_\rho\cdot\nu)+(V_\rho-V(s))\cdot\nu$. Apply the side trace inequality scaled from
the unit shell to the first summand. For the second,
$|V_\rho-V(s)|^2\le(\log2)\int_{\rho/2}^\rho|V^\prime|^2r\,dr$. Hence
\[
 \int_{\rho/2}^\rho |z|^2\,ds/s\lesssim
 \rho^{-2}\|\varphi-V_\rho\cdot\nu\|_{2,A_\rho}^2+
 \|\nabla\varphi\|_{2,A_\rho}^2+
 |V_\rho|^2\|A\|_{2,A_\rho}^2+
 \int_{\rho/2}^\rho |V'|^2 r\,dr .
\]
Sum over $\rho=2^{-j}r_0$ for $j\ge2$. The first term uses N2, and
$\|A\|_{2,A_\rho}^2\lesssim\rho^{2\beta}$. The zeroth-order errors are bounded by
$C\rho^{2\beta-2/3}\|\varphi\|_{H^1}^2$, summable. Sum the gradient and radial terms by bounded
overlap and N2. Away from the tips ordinary traces suffice. This controls the full boundary norm
including $W$. N3 now bounds $\Psi_P$ in $H^1$. Differentiate
$\Psi_n=J_0\varphi+Du^*\cdot\Psi_P$ and use $D^2u^*\in L^4$ and $H^1\hookrightarrow L^4$.
Summing finitely many face norms proves the stated $C_{\mathrm{slave}}(\alpha)$ estimate.

More explicitly let $C_W$ bound $W$ in N2, $C_z$ bound the product map
$(\varphi,W)\mapsto\varphi-W\cdot\nu$ in $H^1$ with sum norm, and $C_{\partial}$ bound the
assembled projected residual boundary norm by $\|z\|_{H^1}+\|\varphi\|_{H^1}$. The latter bound
follows from the just-proved inverse matrix and Hardy estimates, since
$\int_0^{r_0}(s+t)^{-2}\,dt\le1/s$. Let $C_T$ bound projected traces of $W$, and include chart
conversions in these constants. Write $C_B=C_H[C_T C_W+C_{\partial}(1+C_z(1+C_W))]$. Then
$\|\Psi_P\|_{H^1}\le C_B\|\varphi\|_{H^1}$. Let $C_N$ bound $(\varphi,b)\mapsto
J_0\varphi+Du_f^*\cdot b$ from the sum of the two $H^1$ norms to $H^1$, finite by the $L^4$
estimate above. We may take
\[
 C_{\mathrm{slave}}(\alpha)=\sqrt{\PubConstNumFaces}\,(1+C_B)(1+C_N).
\]
This choice controls the sum of the $\PubConstNumFaces$ individual norms. All constants here
depend only on the reference, the exponent, the fixed kernel, charts and cutoffs.
\end{proof}

\subsection{N5. Centering, approximation and second order expansion}

\begin{proposition}[Centering and second-order expansion]\label{prop:centering_expansion}
For all sufficiently small $\delta$, some $|a_*|\le C_{\mathrm{cen}}\delta$ gives a gauge
displacement of $E'=E-a_*$ with $\varphi=\Psi\cdot\nu\perp_{L^2}\Toneu$. It extends to a
periodic ambient isotopy and satisfies
\[
 |\Lcal(E')-\Lcal(\Ecal^*)-\tfrac12Q(\varphi,\varphi)|
 \le C_{\mathrm{rem}}\delta\|\Psi\|_{H^1}^2 .
\]
\end{proposition}
\begin{proof}
The matrix $\int_{\Sigma^*}\nu\otimes\nu$ commutes with every signed permutation by Goal A
symmetry. Sign changes kill off-diagonal entries and permutations equate the diagonal entries.
Its trace is $P_*$, so it equals $m_T I$, where $m_T=P_*/3$. Indeed, counting each interface
once gives $P_*=4\Scell(\Ecal^*)$, so C2-B4 gives
\[
 \PubConstPStarLo\le P_*\le\PubConstPStarHi,\qquad
 \PubConstMTLo<m_T<\PubConstMTHi .
\]

\smallskip\noindent\textit{Centering by degree.}\enspace
Write $\Psi_a$ for the gauge of $E-a$ and $F(a)=\int_{\Sigma^*}(\Psi_a\cdot\nu)\nu$. N4 gives
continuity on each common closed ball. Put $\xi=\Psi_a+a$. Then $|\xi_P|\le C_1(\delta+\rho)$
where $C_1=1+C_{\mathrm{slice}}(1+C_{\mathrm{tr,0}})$. The identity
$u_f^*(y)+\xi_n=u_f(y+\xi_P)$ gives, for $z=y+\xi_P$ and original shifts $h=h(0)$,
\[
 J_0(\Psi_a\cdot\nu+a\cdot\nu)
 =(u_f-U_{f,h})(z)+(U_{f,h}-U_{f,0})(z)
 +U_{f,0}(z)-U_{f,0}(y)-DU_{f,0}(y)\cdot\xi_P .
\]
The first term costs $\delta$. The second costs $C_2\delta$ with
$C_2=\max_{f,p}\|DU_p\|_\infty$, by disjoint cutoffs. Bound the last three terms together by
$C_3(\delta^{1+\beta}+\rho^{1+\beta})$, with
$C_3=2^\beta C_1^{1+\beta}\max_f[DU_{f,0}]_\beta/(1+\beta)$.
Set $C_4=1+C_2+C_3$ for $\delta\le1$. Integration componentwise yields
\[
 |F(a)+m_Ta|\le3\sqrt3\,m_T C_4(\delta+\rho^{1+\beta}).
\]
Put $C_{\mathrm{cen}}=12C_4+1$ and
\[
 \delta_2=\min\left(1,\frac{\delta_1}{1+C_{\mathrm{tr,0}}C_{\mathrm{cen}}},
 \frac{r_0}{8C_{\mathrm{cen}}}, C_{\mathrm{cen}}^{-(1+\beta)/\beta}\right).
\]
For $0<\delta\le\delta_2$ take $\rho=C_{\mathrm{cen}}\delta$. Then $\rho^{1+\beta}\le\delta$ and
on $|a|=\rho$ the error is at most $6\sqrt3\,m_T C_4\delta<m_T\rho$. The straight homotopy to
$-m_T a$ avoids zero there. Degree $-1$ therefore gives a zero $a_*$ inside. This is precisely
orthogonality to the three translation traces. No uniqueness of $a_*$ is needed.

\emph{Order of choices.} Fix the geometry, $r_0=\PubConstTipRadiusRZero$, exponent and cutoff
functions first, then the N3 corner radius $\rho_0$ and harmonic constants. Prove the N4
estimates on arbitrary small trial balls and fix $C_{\mathrm{init}},C_{\mathrm{lip}}$ and
$\delta_1$. Fix the radius \emph{function} $R(d_1)=2C_{\mathrm{init}}d_1$ and
$C_{\mathrm{slice}}$ before the centering constants. Then fix the function
$\rho(\delta)=C_{\mathrm{cen}}\delta$ and $\delta_2$. Take $\delta$ below this threshold and the
further bounds in N6. Evaluate $\rho$, $d_1=\delta+C_{\mathrm{tr,0}}\rho$, then $R(d_1)$ once
for the entire translation ball. This order does not require the fixed point to choose its own
domain. The comparison scale $R$ and normalized comparison cutoff in
Section~\ref{sec:l1_minimality} are independent of these gauge parameters.
\begin{center}
\small
\begin{tabular}{@{}lp{.58\linewidth}@{}}
\toprule
Quantities fixed in order & Inputs already available\\
\midrule
$\rho_0,C_{\mathrm{Sch}},C_H,C_{\mathrm{bar}}$ & Geometry, $r_0$, exponent,
Lemma~\ref{lem:harmonic_corner}\\
$C_{\mathrm{mom}},C_K,C_W$ & Synchronized annuli and kernel of Proposition~\ref{prop:annular_k4}\\
$C_E,C_P,C_*,C_{\mathrm{init}}$ & Extension and chord estimates, harmonic and moment bounds\\
$C_D,C_L,C_\Delta,C_{\mathrm{lip}}$ & Path, corner and Hessian bounds on arbitrary small trials\\
$\epsilon_F,\delta_1,R(\cdot),C_{\mathrm{slice}}$ & Preliminary inequalities and contraction bound\\
$C_B,C_N,C_{\mathrm{slave}}$ & Trace, Hardy and product bounds of Theorem~\ref{thm:gauge_slice}\\
$C_1,\ldots,C_4,C_{\mathrm{cen}},\rho(\cdot),\delta_2$ & Translation, slice and fixed reference estimates\\
$\delta_0$ & Remainder, flux and coercivity estimates of N5--N6\\
\bottomrule
\end{tabular}
\end{center}
\smallskip\noindent\textit{Ambient realization and approximation.}\enspace
For the reverse bridge and moving chambers, the closed reference skeleton is locally
quasiconvex. On a flat fan connect nearby points in a common sector by a segment and points on
distinct sheets by a path through their intersection of length at most a fixed multiple of their
distance (use transverse angles on the compact link, or project onto the common ray and clip at
the tip). The synchronized tip charts of N2 give a bi-Lipschitz parametrization of the whole fan
locally. Indeed their piecewise displacement has small derivative, hence small Lipschitz
constant by the flat estimate. The same proof on a Y product uses smooth edge charts.
Compactness treats separated pairs. It follows that $\Psi$ is Lipschitz on the skeleton with
constant $O(d_1)$. Extend components by the metric McShane formula on the torus, clamping to
their ranges. The lift of $I+t\Psi_{\mathrm{ext}}$ is bi-Lipschitz for $0\le t\le1$ by small
Lipschitz constant and surjective by contraction. It is equivariant under periods. This maps
even the labelled chambers correctly by continuity of their sides and the given incidence. It
supplies the converse stratified homeomorphism and avoids any lift diameter issue.

\emph{Approximation.} Let $L$ bound the Lipschitz norm just obtained. Freeze the common value in
balls of radius $\varepsilon$ using a common cutoff out to $2\varepsilon$. The local sup error
is $O(L\varepsilon)$ and the tangential derivative error $O(L)$ on area $O(\varepsilon^2)$ per
tip. For fixed $\varepsilon$, take a finite cover by constant regions, short vertex-free edge
tubes, open-face and exterior patches. In an edge normal frame take $e_i$ along the three inward
rays and $e_i^\perp$ their common quarter turns. Write the three sheets as
$s,u\mapsto\gamma(s)+u e_i+h_i(s,u)e_i^\perp$ with $h_i=u^2\tilde h_i$ by Taylor, extending
smoothly across $u=0$ by R2. For $\ell_i=y\cdot e_i^\perp$, $-4\ell_{i+1}\ell_{i-1}/3$ vanishes
on the other two lines and equals $u^2$ on line $i$. Thus the map in the normal frame is
explicitly
\[
 (s,y)\mapsto \gamma(s)+y-\tfrac43\sum_i
 \ell_{i+1}(y)\ell_{i-1}(y)\,\tilde h_i(s,y\cdot e_i)e_i^\perp .
\]
It has the required restrictions on $y=u e_i$ and invertible derivative on the axis. Shorten the
tubes for injectivity. In these coordinates write $g_i(s,r)$ for the frozen field on ray $i$ and
$g_0(s)$ for its common value. Extend as
\[
 g_0(s)+\sum_i b_i(\theta)(g_i(s,r)-g_0(s))
\]
with disjoint smooth angular cutoffs equal to one on open wedges. The polar $1/r$ is paid for by
$|g_i-g_0|\le Cr$. This extension is Lipschitz and $C^1$ near each open sheet off the axis.
Normal projection works on face patches. An ambient smooth partition preserves the exact trace
of the frozen field. Periodic mollification at fixed $\varepsilon$ converges uniformly and
tangential derivatives converge almost everywhere on the faces with a fixed integrable bound.
Use dominated convergence and then a diagonal sequence. No uniform tube or derivative bound as
$\varepsilon\downarrow0$ is required. The approximants preserve coupling by a common ambient
value, without keeping each edge value fixed. Normal components converge in $H^1$ since the
extra error is at most $\|A\|_2\|\Delta\Psi\|_\infty$. Thus continuity from Theorem~\ref{thm:goal_b} suffices even for the
uncut $Q$.

\smallskip\noindent\textit{Swept volumes and the area expansion.}\enspace
\emph{Piola identity and swept volumes.} Orient $X_i=\partial_i x$ consistently and expand
$N(t)=(X_1+t\Psi_1)\times(X_2+t\Psi_2)=N_0+tN_1+t^2N_2$ with subscripts on $\Psi$ denoting
derivatives. The signed volume difference equals the integral over the swept chamber boundary of
$\Psi\cdot N(t)$. For a smooth velocity $\psi$, the Piola identity gives $\partial_t\det
DF_t=\divg((\operatorname{cof}DF_t)^\top\psi)$ for $F_t=I+t\psi$, whose boundary flux is
precisely this integrand. For the Lipschitz isotopy apply Stokes to the pullback of the closed
periodic volume form on $[0,1]\times C_b^*$ by the preceding isotopy, or approximate the
Lipschitz map by smooth maps in the volume and use the current homotopy formula. Each oriented
edge cylinder occurs exactly twice with opposite orientations for a chamber. Common traces give
identical maps on it. Vertex lines have zero area. In particular if $N_0=X_1\times X_2$,
$N_1=\Psi_1\times X_2+X_1\times\Psi_2$, $N_2=\Psi_1\times\Psi_2$, the exact integrated identity
is
\[
 |E'_b|-|C_b^*|=\sum_f\sigma_{bf}\int_{\Omega_f}
 \Psi\cdot(N_0+\tfrac12N_1+\tfrac13N_2)\,dy ,
\]
where $E'=E-a_*$ and the cross products are ordered to give $N_0=J_0\nu$. The identity applies
without constraints on intermediate volumes. Equivalently it passes from smooth fields since
$N_1$ converges in $L^2$, $N_2$ in $L^1$ and displacements uniformly.

\emph{Area.} On a face from $b$ to $c$ subtract $p=p_{bc}$ times the volume flux with R1 signs.
The first-order density is $\nu\cdot N_1-p\Psi\cdot N_0$, and the quadratic one is
\[
 \nu\cdot N_2+\frac{|(I-\nu\otimes\nu)N_1|^2}{2J_0}
       -\tfrac12 p\Psi\cdot N_1 .
\]
Reduce the threshold so $|N_1|+|N_2|\le J_0/2$. The third derivative of the Euclidean norm is
bounded on the relevant annulus. Since $N_1=O(|D\Psi|)$ and $N_2=O(|D\Psi|^2)$ the remaining
area and pressure densities cost at most $C(\|D\Psi\|_\infty+\|\Psi\|_\infty)|D\Psi|^2$. No
curvature enters. Allow dependence on $\alpha$ when converting to the proximity parameter
through $C_{\mathrm{slice}}$. For a smooth approximant $\psi$, the flow differs from $I+t\psi$
by $\tfrac12t^2D\psi\,\psi+o_{C^1}(t^2)$, so the difference of second derivatives is
$\delta\Lcal[D\psi\,\psi]=0$ by Proposition~\ref{prop:lipschitz_stationarity}. Apply
stationarity and Theorem~\ref{thm:uncut_second_var} to the first two integrated coefficients of
the approximants and pass to the limit as above. The factor of $1/2$ multiplies the full $Q$.

In particular for the centered field of sufficiently small initial proximity $\delta$ we obtain
\[
 \left|\Lcal(E')-\Lcal(\Ecal^*)-\tfrac12 Q(\varphi,\varphi)\right|
 \le C_{\mathrm{rem}}\delta\|\Psi\|_{H^1}^2,\qquad \varphi=\Psi\cdot\nu .
\]
Here $C_{\mathrm{rem}}$ may be taken as the uniform integrated Taylor bound above times
$C_{\mathrm{slice}}(1+C_{\mathrm{tr,0}}C_{\mathrm{cen}})$, including the fixed chart and
pressure factors.
\end{proof}

\subsection{N6. Flux inverse and coercivity}

\begin{proposition}[Interior flux right inverse, C2-B4]\label{prop:flux_right_inverse}
The map $\Phi_{\mathrm{vol}}$ has a right inverse $\mathcal R$ on $\mathbf1^\perp\subset\R^8$
with image in $\Hcoup\cap\Toneu^{\perp_{L^2}}$, supported away from the edges, with $\|\mathcal
R\|_{2\to H^1}\le C_{\mathrm{right}}<\PubConstCRightUp$.
\end{proposition}
\begin{proof}

For the graph metric $g=I+Du_f^*\otimes Du_f^*$, the slope estimates give $1\le J_0\le1.02$ and
$J_0g^{-1}\preceq1.02I$. Use \emph{radius $R_d=\PubConstFluxRadius$ for both $F_1$ and $F_3$} on every
selected face. Center at the common projected site feet from C2-G1. For $s$ the projected radius
divided by $R_d$, put $b(s)=\exp[-1/(1-s^2)]$ for $s<1$, zero otherwise. On the pairs
$(a,b)=(2,3),(4,5),(6,7)$ use the two $F_3$ faces with normals from chamber $a$ and identical
positive scalar bumps. Opposite normals give zero translation moment. For each pair about site 0
and the first pair about site 1 choose two inversion-related $F_1$ faces and identical outward
bumps. The exact inversion transports area, radial coordinate and opposite normals. In the
globally chosen scalar conventions multiply each restriction by its orientation sign. These
seven fields are smooth and compactly supported away from seams. In the order just given one
choice of midpoint pairs is
$(004,404),(440,400),(040,044),(102,706),(210,670),(021,067),(364,524)$ in quarter units.

In the full zero-sum Euclidean target the flux columns, before multiplying each by its positive
one-face mass, are $2(e_a-e_b)$ and $2e_z-e_a-e_b$ with $z=0,1$ as just specified. The integer
Gram matrix has blocks $8I_3$ and
\[
 G=\begin{pmatrix}
 6&4&4&2\\4&6&4&0\\4&4&6&0\\2&0&0&6
 \end{pmatrix}.
\]
Leading minors of $10G-13I$ are $47,609,6223,48881$ and of $145I-10G$ are
$85,5625,78125,4390625$. By Sylvester's criterion the full Gram has spectrum in $(1.3,14.5)$.

Put $u=s^2$, $x=(1-u)^{-1}$. Enclose
\[
 I=\pi\int_0^1e^{-x}du,\quad J_b=\pi\int_0^1e^{-2x}du,\quad
 K_b=4\pi\int_0^1 u x^4e^{-2x}du .
\]

On each of the first 255 closed panels $[u,v]$ of width $1/256$ bound $e^{-x}$ and $e^{-2x}$ by
their endpoint values, and $u x^4e^{-2x}$ by separately bounding the increasing polynomial
factors and decreasing exponential. On the last panel $x\ge256$ gives zero lower bounds and
upper bounds $e^{-256},e^{-512},256^4e^{-512}$ by monotonicity. Summing these products times
width with the indicated prefactors gives
\[
 .00909<m_d=R_d^2 I<.00919,\qquad
 Z=\sqrt{2(1.02)(R_d^2 J_b+K_b)}<1.35 .
\]
The radial substitution $u=s^2$ gives the planar mass $m_d$, squared norm $R_d^2J_b$ and
Dirichlet energy $K_b$. Thus each pair norm is bounded by $Z$, and its two identical masses lie
in $[m_d,1.02m_d]$. For the resulting matrix $B:\R^7\to\mathbf1^\perp\subset\R^8$ we obtain
using the actual panel enclosure endpoints
\[
 \sigma_{\min}\ge\sqrt{1.3}\inf m_d>\PubConstSigmaMinLo,\qquad
 \kappa\le1.02\sqrt{14.5/1.3}\,\sup m_d/\inf m_d<\PubConstKappaFluxUp .
\]
For $y\in\mathbf1^\perp$ define $\mathcal R y$ to be the sum of these seven fields with
coefficients $(B^\top B)^{-1}B^\top y$. The rank and cancellation calculations give
$\Phi_{\mathrm{vol}}\mathcal R y=y$, $\mathcal R y\perp \Toneu$ and $\|\mathcal R\|_{2\to
H^1}\le C_{\mathrm{right}}=\sqrt7\sup Z/\inf\sigma_{\min}<\PubConstCRightUp$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:stratified_c1alpha}]

Apply Proposition~\ref{prop:w11_bridge} on the full coupled space $\Hcoup(\Sigma^*)$ and
Theorem~\ref{thm:goal_b_coercivity_proof} on the volume-preserving translation-orthogonal
complement $\Vcal_0\cap\Toneu^{\perp_{L^2}}$. The continuity bound of
Proposition~\ref{prop:w11_bridge} gives $|Q(v,w)|\le M\|v\|_{H^1}\|w\|_{H^1}$ with
$M=\max(C_G,M_Q)=M_Q\le\PubConstCG$. On the constrained complement
combine the gradient lower bound of Proposition~\ref{prop:w11_bridge} with weight
$\mu_{\mathrm{cert}}/(\mu_{\mathrm{cert}}+C_G+\alpha_G)$ and the spectral estimate of
Theorem~\ref{thm:goal_b_coercivity_proof} with the
remaining weight, giving $c_0=\alpha_G\mu_{\mathrm{cert}}/(\mu_{\mathrm{cert}}+C_G+\alpha_G)$.
In particular $c_0\ge\PubConstCZeroLo>0$ and $M\le\PubConstCG$. We need no symmetry of the
competitor.

Equal volumes cancel the left side of the swept-volume identity in the proof of
Proposition~\ref{prop:centering_expansion}. The linear term is $\Phi_{\mathrm{vol}}\varphi$ since $N_0=J_0\nu$. The remaining
terms are bounded by a fixed multiple of $\|\Psi\|_\infty(\|D\Psi\|_1+\|D\Psi\|_2^2)$. Use the
slice estimate including the centering factor, $\|D\Psi\|_\infty\le1$, finite area and N4 to
obtain
$|\Phi_{\mathrm{vol}}\varphi|\le C_{\mathrm{vol}}\delta\|\varphi\|_{H^1}$
with $C_{\mathrm{vol}}$ the resulting product of the geometry, slice, centering and slave
bounds. Using Proposition~\ref{prop:flux_right_inverse}, put $z=\mathcal
R\Phi_{\mathrm{vol}}\varphi$. Then $\varphi-z$ is in the constrained complement and
$\|z\|_{H^1}\le t\|\varphi\|_{H^1}$, $t=C_{\mathrm{right}} C_{\mathrm{vol}}\delta$. For
$t\le1/2$ expand $Q$ at $\varphi-z$. The coefficient of $\|\varphi\|_{H^1}^2$ is bounded from
below by
\[
 c_0(1-t)^2-M(2(1+t)t+t^2)
 \ \ge\ c_0-(2c_0+7M/2)t .
\]

Reduce $\delta_0\le\delta_2$ so that N5 applies, $t\le1/2$ and
$\tfrac12(2c_0+7M/2)t+C_{\mathrm{rem}} C_{\mathrm{slave}}^2\delta\le c_0/4$
throughout $0<\delta\le\delta_0$. Since $E'$ has the reference volumes, the Lagrangian
difference equals $P(E)-P_*$. It is at least $(c_0/4)\|\varphi\|_{H^1}^2\ge
c_0\|\Psi\|_{H^1}^2/(4C_{\mathrm{slave}}^2)$. Zero deficit forces $\Psi=0$ after alignment. The
converse holds by translation invariance. In the homeomorphism formulation restore also the
initial translation.

Changed points lie in the sweep by the ambient isotopy. Its absolute Jacobian is at most
$2J_0|\Psi|$. Edges and vertices sweep zero volume. Thus $D(E)\le
d(E^\prime,\Ecal^*)\le2\int_{\Sigma^*}|\Psi|$, counting each swept interface once.
Cauchy--Schwarz gives
\[
 D^2\le4P_* C_{\mathrm{slave}}^2\|\varphi\|_{H^1}^2,\qquad
 P-P_*\ge c_L(\alpha)D^2,\quad c_L(\alpha)=c_0/(16P_* C_{\mathrm{slave}}(\alpha)^2).
\]
Combining the bounds for the fixed equilibrium gives
\[
 \frac{c_0}{16P_*}\ge\frac{\PubConstCZeroLo}{16\cdot\PubConstPStarHi}
 >\PubConstCLPrefactorLo>0 .
\]
This proves the claimed quantitative estimate.
\end{proof}

\section{Global Paired Calibration and Unrestricted \texorpdfstring{$L^1(\T^3)$}{L1(T3)} Local Minimality}\label{sec:l1_minimality}

We pass from the stratified class to arbitrary finite-perimeter partitions by two selections. A
paired calibration bounds the distance of the first selected partitions by $O(m^{-5})$,
which is small compared with the $O(m^{-3})$ volume of a comparison ball. Regularity on those balls and recovery of the labelled graph give a finite
slope. A second selection then yields the quadratic bound.

The $\PubConstGoalCGatesTotal$ strict interval comparisons in Goal~C
certify the geometric constants in C2-B1--C2-B4 and C2-G1--C2-G2
listed in Section~\ref{sec:stratified}. These bounds supply inputs
to the analysis in Sections~\ref{sec:regularity}--\ref{sec:l1_minimality}.
Regularity, calibration, centering and the two selections each require
a separate analytic argument. Figure~\ref{fig:proof_dag_gates} displays
the non-circular dependency structure linking Goals~A, B, and~C together
with the certified safety margins across all $\PubConstGoalCGatesTotal$
Goal~C comparisons.

\begin{figure}[tbp]
\centering
\includegraphics[width=\textwidth]{fig4_proof_dag_and_goal_c_gates.pdf}
\caption{Global proof architecture and Goal~C geometric certification.
(a)~Non-circular dependency graph showing that Goal~B coercivity uses
only Goal~A right-inverse existence and material bounds, that full-ball
uniqueness (Theorem~\ref{thm:goal_b_uniqueness}) is a terminal
consequence of the invariant \code{++++} sector with no feedback to
Goal~B or Goal~C, and that Goal~B ($c_0>0$) combines with Goal~C's
geometric gates and analytic proofs to establish
Theorems~\ref{thm:stratified_c1alpha} and~\ref{thm:main}(ii).
(b)~Certified strictly positive lower safety margins across all $196$
gate-specific $\PubConstArbBits$-bit Arb comparisons in
C2-B1--C2-B4 and C2-G1--C2-G2 (supplemented by $219$ common geometry
and pin checks and $22/22$ rejected adversarial mutation tests).}
\label{fig:proof_dag_gates}
\end{figure}

\subsection{G1. Eight paired calibration fields}

\begin{theorem}[Global paired calibration]\label{thm:paired_calibration}
There are fields $\xi_b\in C^{0,\beta}\cap W^{1,5}(\T^3;\R^3)$ with $\xi_c-\xi_d=\nu_{cd}$ on
the reference interfaces and $|\xi_c-\xi_d|\le1$ throughout $\T^3$ for all $28$ unordered pairs.
Every labelled finite-perimeter partition, with arbitrary volumes, satisfies
\[
 P(E)-P_*\ge-C_5D(E)^{4/5},\qquad C_5=2^{7/5}\max_b\|\divg\xi_b\|_5 .
\]
\end{theorem}
\begin{proof}
We use the paired calibration principle of Lawlor and Morgan~\cite{lawlor_morgan1994}, allowing
an integrable divergence error. Here $p_c$ in the next two paragraphs denotes a vector at a
vertex, independent of the scalar pressures.

Use globally fixed chamber labels and the ray $t_c$ opposite label $c$ at a T point. The four
vectors $p_c=-\sqrt{3/8}\,t_c$ sum to zero, with $p_d-p_c=\nu_{cd}$ by the side convention. Set
$\bar\xi_c=-p_c=\sum_{d\ne c}\nu_{cd}/4$ over the incident labels and all absent fields zero.
Incident pairs have norm one, mixed pairs $\sqrt{3/8}$ and the rest zero. This formula is
intrinsic at each of the $\PubConstNumVerts$ points, with no frame transported around a loop.

On each of the $\PubConstNumEdges$ oriented edges let $J$ be the incident triple, $i_\pm$ the
extra label at either end, and $\tau$ the oriented tangent. Choose disjoint arclength
cutoffs $\psi_\pm\in[0,1]$ equal to one near their respective ends and supported in the end
quarters. With $a=\sqrt{2/3}/4$, set
\[\begin{aligned}
 w_c&=\tfrac13\sum_{d\in J\setminus\{c\}}\nu_{cd},\qquad c\in J,\\
 \bar\xi_c&=w_c-a(\psi_--\psi_+)\tau,\qquad c\in J,\\
 \bar\xi_p&=3a(\mathbf1_{p=i_-}\psi_--\mathbf1_{p=i_+}\psi_+)\tau\ (p\notin J).
\end{aligned}\]
Balance gives $w_c-w_d=\nu_{cd}$, $w_c\perp\tau$, $|w_c|^2=1/3$. At the first end
$-p_c-w_c=p_{i_-}/3=-a\tau$ and the extra field is $3a\tau$, with reversed signs at the last.
Reversing orientation exchanges the cutoffs and the signs. The formula covers $i_-=i_+$ without
double-counting. For the single active value $\psi$, the squared distances for two incident,
incident and active extra, incident and inactive, active extra and inactive, or two inactive
labels are respectively
\[
 1,\quad 1/3+2\psi^2/3,\quad 1/3+\psi^2/24,\quad 3\psi^2/8,\quad 0.
\]
Thus periodic seams and repeated extra labels give the same traces. No global choice of a lift
for the 1-skeleton is involved.

On each face project a fixed planar basis vector to $\nu^\perp$ and normalize. Its projected
length is at least $|\nu\cdot n_f|>0$. Complete with a cross product. Express all eight traces
in this one orthonormal frame with first axis $\nu_{cd}$ and harmonically extend
\emph{coefficients} on the projected disk. On the boundary the $c,d$ first components are
$\pm1/2$ and their two remaining components agree, by the formulas above. Uniqueness gives the
exact jump throughout. For any two labels the squared norm of the coefficient difference has
Laplacian twice the sum of squared coefficient gradients. The maximum principle and pointwise
orthonormality prove all 28 constraints everywhere on the disk. Extending Cartesian components
harmonically would lose the prescribed varying normal.

R4 gives edge and frame oscillation $O(r^\beta)$ from a corner, first and second derivative
bounds $O(r^{\beta-j})$ for $j=1,2$ in arclength, with uniform rescaled constants. Repeat the N3
barrier with $q=\beta$ after subtracting the corner value. Scaled local boundary estimates give
$|D\bar\xi|\le C r^{\beta-1}$ up to either side, since the rescaled data have bounded
$C^{1,\sigma}$ norm after division by $r^\beta$. The same order holds after restoring the frame.
Integrating on comparable shells, using the value estimate on separated shells and common traces
on the fan gives global $C^{0,\beta}$.

The Goal A embedded coning construction gives unique radial boundary points
$y=z+R(\omega)\omega$ in each site lift. Positive unit support $\sigma$ implies $R\ge\sigma$ and
on smooth pieces $|D_{\mathbb S^2}R|\le R_{\max}^2/\sigma$ by implicit differentiation. The
radial projection of a face has everywhere invertible differential up to each side by the same
support. The inverse is continuous by compactness. Gluing the piecewise bounds on the sphere
gives a Lipschitz inverse, for example by weak differentiation across the piecewise Lipschitz
arcs and the bounded gradients. A lift of diameter below 2 projects injectively and locally
isometrically. It need not preserve all pairwise distances.

Extend \emph{every} label inside this chamber by
$\xi_p(z+r\omega)=(r/R(\omega))\bar\xi_p(y)$, and set zero at the site. The factor is the same
for every pair and lies in $[0,1]$. This proves all pairwise inequalities inside the eight
chambers. On common chamber boundaries the factor is one on both sides. Lipschitz dependence of
$R$ and the angular parametrization gives H\"older continuity by comparing first radii, then
angles at the smaller radius. Finitely many transverse fan charts glue these estimates (one can
split a segment in a flattened polyhedral fan into finitely many subsegments).

In polar differentiation $1/r$ cancels the radial prefactor. The derivative is bounded by a
constant times $1+\dist_{\mathbb S^2}(\omega,\Omega_T)^{\beta-1}$ for the finite set of vertex
directions. The singularities in a chamber run along rays of codimension two. The decisive
integral is $\int_0^1 s^{1-5(1-\beta)}ds<\infty$, since $5(1-\beta)<2$. The radial factor
integrates against $r^2dr$. There is no inverse distance to a Y edge. Weak derivatives glue with
no jump across edge cones and chamber faces. Equivalently excise thin tubes about the finite
rays and balls about the sites, whose boundary areas tend to zero against the bounded fields,
before integrating by parts. This proves the supercritical $W^{1,5}$ estimate.

Periodic convolution gives smooth approximants converging uniformly and in $W^{1,5}$. Apply the
defining BV integration formula to each labelled set, pass to the limit against its finite
perimeter measure and the volume characteristic function, and use the two-phase decomposition of
a finite Caccioppoli partition almost everywhere on its reduced interfaces. Each unordered pair
contributes at most its area and exactly its area for the reference. Write $E'$ for an optimal
translate of $E$. Then
\[
 P-P_*\ge\sum_b\int(\mathbf1_{E_b'}-\mathbf1_{C_b^*})\divg\xi_b
 \ge-2^{7/5}\max_b\|\divg\xi_b\|_5 D^{4/5}=-C_5D^{4/5}.
\]
The last factor is $8^{1/5}2^{4/5}$. No volume assumption or Gauss--Green assertion on an
arbitrary topological boundary is needed.
\end{proof}

\subsection{G2. Two Almgren correction families and the first selection}

\begin{proposition}[Dual Almgren volume correction]\label{prop:dual_almgren}
There are two families of seven smooth fields with a common correction estimate for partitions
$\Fcal$ sufficiently close to $\Ecal^*$ in $d$. Each family restores any sufficiently small
zero-sum volume defect $\Delta V$ by a diffeomorphism supported in that family, at a cost in
perimeter increase and distance bounded by $C P(\Fcal)|\Delta V|_2$. Every closed ball of radius
at most $.1$ misses one family.
\end{proposition}
\begin{proof}
\emph{Certified supports (C2-G2).} Write $r=r_A$ in the material estimates.

Take the \emph{true graph point} $p$ over the common site foot for each face. $F_2$ has zero height
there by its symmetry, $F_3$ is its own mirror filling. Their points are the site midpoints. On $F_1$
the height at the fixed foot differs from $\sqrt5/4$ by less than .065. Indeed the center V10
projected coordinate is $((b_k-2a_k)/\sqrt5,0)$ and the interval between it and zero is in the
face by the fan center at $(-.04,0)$. Its length is below .45. Add $.45(.11)$ to the height
discrepancy at V10. For the true graph add $2.8r$ in height and $.108(2.8r)$ to return from the
transported foot to the fixed foot inside the disk. This still leaves a strict margin. Both
adjacent sites are therefore at axial distances exceeding .49 from $p$ in all cases.

\emph{Whole-ball clearance.} In the abstract coning join the closed graph disk of radius
$R_d=\PubConstFluxRadius$ to both sites. Its two solid cones occupy a neighborhood of $p$ by the
Goal A homeomorphism. The frontier is swept out by the disk rim and includes the apexes. At
fraction $t$ from a site to the rim the projected radius is $R_dt$. For $t\ge.6$ this is at
least .084. For $t<.6$ the axial distance to $p$ is at least $.4(.49)-R_d(.172)>.084$ since the
variation of the rim height is bounded along a disk radius. Every shifted lift of such a
frontier is also far away, because $p$ and the frontier point are both in their common site's
radius-.89 lift, so any nonzero period costs at least $2-1.78$. Therefore the entire open
radius-.084 ball meets only this graph disk and the two chambers. Each closed radius-$1/20$ ball
has clearance at least .034 to singular strata and to \emph{all} other interfaces, including
translated copies. A smooth cutoff in its interior is positive on an open face patch, so its
normal flux is strictly positive.

Use the quarter-unit midpoint convention of the geometric estimates. The exact signed actions
give the following lists. In T1 the first three entries are $F_1$ and the last is $F_3$. In T2 the
first four are $F_1$. All remaining entries are $F_2$.

\begin{center}
\small
\begin{tabular}{@{}cllrr@{}}
\toprule
Tree & Midpoint keys & Label pairs & $\det B$ & $\|B^{-1}\|_F^2$\\
\midrule
T1 & \texttt{061 270 243 312 576 165 440} & \texttt{06 05 16 24 35 27 45} & $+1$ & $15$\\
T2 & \texttt{021 645 610 524 125 316 572} & \texttt{06 17 04 13 27 24 35} & $+1$ & $22$\\
\bottomrule
\end{tabular}
\end{center}
The midpoint keys identify the faces. For a column of $B$ take
$e_{\mathrm{high}}-e_{\mathrm{low}}$ and delete row 0. Direct integer elimination gives the last
two columns of the table. Equivalently, remove a leaf other than 0 and expand along its row
recursively, and obtain inverse rows up to sign as indicators of the components away from 0 on
deleting each edge. The determinant gives rank seven and hence connectivity, so each family is a
tree. No face is repeated. The full $\PubConstNumFaces$-column incidence matrix times its
transpose has characteristic polynomial $x(x-12)(x-16)^6$.

For each pair of stamps compute the componentwise shortest residues $\Delta_i$ modulo 8. A true
center distance lower bound is
\[
 \tfrac14\sqrt{\sum_i\Delta_i^2}-.065(\mathbf1_{F_1,\mathrm{left}}+\mathbf1_{F_1,\mathrm{right}}).
\]
Subtract $.10$ for the two ball radii. The minima of these expressions over the 21 unordered
pairs in each family exceed $.382$, and over all 49 cross pairs exceed $0.584>0.2$. Thus every
closed test ball of radius $\le .1$ misses one whole family. Shift both families with the
aligned reference.

\smallskip\noindent\textit{Uniform volume correction.}\enspace
Use smooth nonnegative bumps supported strictly inside each selected ball, positive near the
center. Multiply by the fixed plane normal pointing from the higher to the lower label and
divide by its positive outgoing flux from the higher label. Only one interface meets the ball.
The divergence theorem therefore gives exactly the above volume columns.

Call the seven resulting fields $X_j$. Let $F_t$ compose their flows for times $t_j$ in column
order. The seven volume increments on any partition $\Fcal$ are integrals of $\det DF_t-1$ on
its chambers. At $t=0$ their differential differs from the reference matrix in norm by at most
$14\max_j\|\divg X_j\|_\infty d(\Fcal,\Ecal^*)$ in aligned coordinates. Second derivatives are
uniformly bounded on a fixed parameter box by compactness and smoothness of the flows. Multiply
by the reference inverse and shrink the proximity and parameter box so the deviation from
identity has norm below $1/2$. Explicitly let $B$ be the reduced incidence matrix, $H(t)$ the
seven increments, and $\Delta V$ the required seven changes. The map $t\mapsto t+B^{-1}(\Delta
V-H(t))$ has derivative norm $<1/2$ and maps the closed ball of radius $2\|B^{-1}\|\,|\Delta V|$
to itself for small defects. Its fixed point restores prescribed small volume defects with
$|t|\le C|\Delta V|_2$ by contraction. The last volume follows by total volume. This verifies
the uniform part of the Almgren argument directly, even for oscillatory finite-perimeter data.

Cofactor bounds give $P(F_t\Fcal)-P(\Fcal)\le C_P P(\Fcal)|\Delta V|_2$. Integrating the
derivative of a smooth approximation to each indicator along the inverse path $F_{st}^{-1}$,
changing variables with bounded Jacobian and taking a strict BV limit gives
$d(F_t\Fcal,\Fcal)\le C_D P(\Fcal)|\Delta V|_2$. No uniform perimeter upper bound follows from
proximity alone. Fix $\varepsilon_{\mathrm{vf}}>0$ and a positive defect radius small enough for
both families with the same bounds $C_P,C_D$.
\end{proof}

\smallskip\noindent\textit{Comparison on shrinking balls.}\enspace
Compactness of translations and $L^1$ continuity of translations attain the infimum, and the
triangle inequality gives $|D(E)-D(F)|\le d(E,F)$. Minimize $P+mD$ on equal volumes with
$D\le\varepsilon_1=\varepsilon_{\mathrm{vf}}/2$. A bounded minimizing sequence is BV compact
componentwise. The partition and volumes pass to the limit, and lower semicontinuity gives
existence. Comparison with the reference and Theorem~\ref{thm:paired_calibration} give $P\le
P_*$ and $D\le C_5^5m^{-5}$, including zero. Take $m$ large so $D\le\varepsilon_1/2$.

For a partition $\Fcal$ differing from the minimizer $E$ compactly inside $B_r$, with smaller
perimeter and $r\le r_m\le .1$, $d_0=d(E,\Fcal)\le4\pi r^3/3$, $|\Delta V|_2\le 2d_0$,
$P(\Fcal)\le P_*$. Larger perimeter needs no correction for the comparison inequality. Use the
missed tree of Proposition~\ref{prop:dual_almgren} in the aligned coordinates. Take
$r_m=c_{\mathrm{sc}}/m$ small enough that the uncorrected replacement is in the volume box and
$d_0(1+2 C_D P_*)<\varepsilon_1/2$. Here $c_{\mathrm{sc}}>0$ is a fixed sufficiently small
number, also making $2d_0$ smaller than the defect radius. The corrected replacement is
admissible. Its distance to $E$ is at most $(1+2C_D P_*)d_0$ and its perimeter increase at most
$2C_P P_*d_0$. Subtraction of the common exterior perimeter yields
\[
 P(E;B_r)\le P(\Fcal;B_r)+\Lambda_m d_0,\qquad
 \Lambda_m=2 C_P P_*+m(1+2 C_D P_*).
\]
Test changes compactly contained in the ball, enlarging slightly within the allowed radius if
necessary. In units of $r_m$ the constant is $\Lambda_m r_m$ and the test radius is 1. The bound
$\widehat\Lambda=c_{\mathrm{sc}}(2 C_P P_*+1+2 C_D P_*)$ is independent of $m$. Use periodic
lifts, so tests at every center of the rescaled space are valid.

\subsection{G3. Closed support, set comparison and scaling}

Let $R\le .1$ be the comparison radius and $\Lambda$ the distance coefficient, with $\Lambda
R\le\widehat\Lambda$. This holds for $R=r_m$ above and for the fixed-radius selection of G8. Use
periodic lifts, scaling lengths by $1/R$, volumes by $R^{-3}$ and areas by $R^{-2}$. Thus the
comparison coefficient in those units is $\Lambda R$.

\smallskip\noindent\textit{Infiltration before set comparison.}\enspace
In scaled units let $v(s)$ be the volume of any proper nonempty subset of labels inside a ball
of radius $s<1$. For almost every $s$, absorb it into an outside label with the largest internal
contact area. There are at most seven choices. This removes at least a seventh of the relative
perimeter of the union and costs at most $v'(s)$ on the spherical seam. Test in a slightly
larger ball. Euclidean isoperimetry on the cut union gives
\[
 c_3 v^{2/3}\le 7\widehat\Lambda v+8v',\qquad c_3=(36\pi)^{1/3}.
\]
Assume $0<\rho<1$ and $v(\rho)<\min((c_3/(14\widehat\Lambda))^3,(c_3/96)^3)\rho^3$, omitting the
first bound for zero constant. Wherever $v>0$ below $\rho$, $(v^{1/3})'\ge c_3/48$. Consequently
$v(\rho/2)=0$. Indeed if $v(\rho/2)>0$, integration gives $v(\rho)^{1/3}\ge c_3\rho/96$, a
contradiction. Every interface point has at least two present labels, since otherwise a
neighborhood is pure. Apply the estimate to any present label and its complement to get two
lower volume fractions. The reference has uniform fractions on its closed incident sides from
the finite transverse charts.

Use the closed support $K=\operatorname{spt}|D\Ecal|$ of the sum of perimeter measures, and the
closed label supports of $\mathbf1_{E_b}\,dx$. In an open ball off $K$ exactly one label is
present by BV constancy. Infiltration gives two uniform positive volume fractions at every
support point on sufficiently small balls. Relative isoperimetry gives $P(B_r)\ge c r^2$. A
subset of $K$ null for perimeter is then $\Hm^2$-null by covering in open sets of arbitrarily
small perimeter measure and the five-ball lemma. Thus $K$ agrees with the union of reduced
interfaces up to $\Hm^2$-null sets, has Radon area equal to cluster perimeter locally and is
reduced in the set-theoretic sense that every centered ball has positive area. These assertions
lift periodically.

\smallskip\noindent\textit{Passing to arbitrary Lipschitz deformations.}\enspace
Return temporarily to physical units. Let $W=\{f\ne I\}$, $\operatorname{diam}(W\cup
f(W))=r<R/3$ for a Lipschitz map of $\R^3$. The empty case is immediate. Around a point of $W$
both sets are contained in the closed $r$-ball. Work in the lift. Truncate \emph{all eight}
pieces in a good larger Euclidean ball of radius between $1/2$ and 1, denoted $B$, where the map
is identity near the cut. Push forward their oriented volume currents. They are integral with
integer multiplicities $n_b$, and $\sum n_b=\mathbf1_B$ by boundary commutation and constancy
for compactly supported top-dimensional currents. Equivalently the degree of the ball is
unchanged. Define the odd carriers $A_b=\{n_b\in 2\Z+1\}$ and assign overlaps in label order by
$F_b=A_b\setminus\bigcup_{j<b}A_j$. They cover
$B$ almost everywhere because the sum is odd there. They agree with the original partition
outside $\overline B_r$.

Each parity carrier has finite perimeter, with reduced boundary contained up to null sets in the
image of the original reduced boundary by Leonardi--Maggi~\cite[Proposition A.1]{lm2017}. One
can see this from the integer BV multiplicity, the Lipschitz parity function on integers and
domination of the derivative by the pushforward boundary mass. Disjointification creates no new
interfaces outside the union by the BV set operations. Inside $B_{3r}$ the new interface measure
is thus bounded by the area of $(K\setminus W)\cup f(K\cap W)$ there. There is an unchanged
collar, so project this local competitor, leaving the rest unchanged. Since $R\le1/6$, the
needed chart projects isometrically. Allow overlap of the image with the fixed part and bound the penalty by $\Lambda |B_{3r}|$. More precisely,
\[
 \begin{aligned}
 \Hm^2(K\cap B_{3r})
 &\le \Hm^2((K\setminus W)\cap B_{3r})+
       \Hm^2(f(K\cap W))+\Lambda |B_{3r}|.
 \end{aligned}
\]
Since $W\subset B_{3r}$ and $|B_{3r}|=36\pi r^3$, this proves
\[
 \Hm^2(K\cap W)\le\Hm^2(f(K\cap W))+36\pi\Lambda r^3.
\]
This local proof avoids applying a theorem about finite chamber volumes globally to an infinite
periodic lift. No upper bound on the Lipschitz constant of $f$ enters.

\begin{lemma}[Uniform Theorem A Input at Scale $R$]\label{lem:uniform_theorem_a}

In coordinates centered at any point of the periodic lift and divided by $R$, \emph{every}
selected support satisfies the hypotheses of Leonardi--Maggi~\cite[Theorem A,
(2.7)--(2.9)]{lm2017} with
\[
 L=36\pi\widehat\Lambda,\qquad \rho_0=1/3 .
\]
Here $\rho_0$ is a dimensionless test cutoff unrelated to N3. There are common positive
$\varepsilon_0,\tilde\alpha,C_0$ and a common monotonicity coefficient $\lambda$. In a chart
with scaled radius $t$ furnished by that theorem the physical derivative and inverse derivative
are bounded by $C_0$ and their H\"older seminorms by $C_0 R^{-\tilde\alpha}$ in ordinary
unweighted scaled-coordinate norm, or by $C_0(tR)^{-\tilde\alpha}$ with the chart itself
normalized to radius one. In particular the latter weaker estimate suffices at every fixed ratio
$t$.
\end{lemma}

\begin{proof} Closedness, Radon area and positive area on centered balls were proved above. For
a deformation of scaled diameter $s<1/3$ conjugate by the dilation. The area error after
division by $R^2$ is $36\pi\Lambda (sR)^3/R^2\le Ls^3$. This is exactly (2.7) for all such maps,
uniformly in $m$. We use the three-dimensional formulation in Theorem A. Its opening quantifiers
fix $\tilde\alpha,\varepsilon_0\in(0,1)$ and $C_0\ge1$ before the choice of set, $L$ and
$\rho_0$. Part (a) gives $\lambda=\lambda(L,\rho_0)$ making $\Hm^2(K\cap B_s(x))/s^2+\lambda s$
nondecreasing. Write $\theta_K(x)$ for its limit at zero, with $K$ here the scaled set. It also
gives at each point a centered minimal cone and a radius $0<s<\rho_0/2$ satisfying (2.8) with
equal density. For part (b), one may prescribe \emph{any} centered model $X'$ at such a radius
if
\[
 \theta_{X'}\le\theta_K(x),\qquad
 \varepsilon=\frac{\operatorname{hd}_{x,s}(K,x+X')}{s}
      +\frac{\Hm^2(K\cap B_s(x))}{s^2}+\lambda s-\theta_K(x)
      \le\varepsilon_0 .
\]

Here $\theta_{X'}=\Hm^2(X'\cap B_1)$, and $\operatorname{hd}_{x,s}$ is the maximum of the
suprema of distance of points of either set inside $B_s(x)$ to the other set. Part (b) gives a
cone $X$ of density $\theta_K(x)$ with $\operatorname{hd}_{0,1}(X,X')\le C_0\varepsilon$ and
normalized distance from $K$ to $x+X$ at scale $t<s/C_0$ bounded by
$C_0\varepsilon(t/s)^{\tilde\alpha}$. Thus $X$ is the tangent model. For $t\le s/C_0$, (2.9)
supplies a $C^{1,\tilde\alpha}$ diffeomorphism $\Phi$ on $B_{2t}(0)$ with $\Phi(0)=x$,
$B_{t/C_0}\subset\Phi^{-1}(B_t(x))$ and $B_t(x)$ covered. Inside that ball it carries the cone
and its triple locus onto the set and its triple locus. Its norm and inverse norm are controlled
by $C_0$.

For the explicit conversion first center the scaled coordinates so $x=0$. If the physical center
is $x_{\mathrm{ph}}$ the chart and inverse are
\[
 \Phi_{\mathrm{ph}}(z)=x_{\mathrm{ph}}+R\Phi(z/R),\qquad
 \Phi_{\mathrm{ph}}^{-1}(w)=R\Phi^{-1}((w-x_{\mathrm{ph}})/R).
\]
The centered sup norms multiply by $R$, first derivatives are unchanged at corresponding points,
and derivative seminorms multiply by $R^{-\tilde\alpha}$ exactly. Equivalently use
$\widehat\Phi(z)=t^{-1}\Phi(tz)$, with seminorm multiplied by $t^{\tilde\alpha}$, and return
with length $tR$. Restrict to $t<1$. Thus uniform estimates in a fixed fraction of the test ball
have the claimed dependence and no hidden $m$ dependence.

We use the additive formulation of \cite[Theorem A]{lm2017}, including the classification by
planes, Y cones and tetrahedral cones in dimension three. Its monotonicity input comes from
\cite[(3.13), Proposition 3.14]{david2010} and its decay and parametrization input from
\cite[Theorem 12.8 and Corollary 12.25]{david2010}.
\end{proof}

\smallskip\noindent\textit{A simultaneous area and distance test.}\enspace
\emph{Good radius.} Align translations. For $\rho$ with $2\rho<R$, coarea on $(\rho,2\rho)$
chooses $s$ there with half the sum of spherical discrepancies at most $D/\rho$, ordinary BV
traces and no perimeter mass on the sphere. Paste the reference inside $B_s$ and test on
$B_{2\rho}$. Across the cut one pays exactly one unit per changed label location. Cancel the
annulus, obtaining
\[
 P(E;B_\rho)\le P(E;B_s)\le P_* (B_s)+D/\rho+\Lambda D .
\]
Here $P_*(B_s)$ is local reference perimeter with the \emph{same center}. At $\rho=\tau R$ the
normalized error is $O(D/\rho^3)$ since $\Lambda R$ is bounded. It is $O(\tau^{-3}m^{-2})$ for
$r_m=c_{\mathrm{sc}}/m$, and $o(1)$ for any fixed positive $\rho$ in G8. Use $s$ in both
denominators. Replacing it by $\rho$ in the main term would lose the density threshold.

\subsection{G4. Simultaneous localization by labels}

For both applications $D/R^3\to0$. Infiltration in G3 and the lower reference fractions are
independent of the selection index.

For $h=C D^{1/3}$ with $C$ sufficiently large, $h/R\to0$. A competitor label support point
farther than $h$ from that reference closed chamber contradicts infiltration and the total
discrepancy. Reversing the roles uses the reference lower volume fractions. An interface point
far from the reference interface has a single reference label throughout its ball and no other
competitor label in the half ball. Conversely a ball at a reference interface contains two
reference labels in fractions bounded below, hence both competitor labels and an interface. This
proves bilateral Hausdorff distance $O(h)$ and purity in reference cores. When $D=0$ use
equality of the BV partitions directly.

A stronger simultaneous localization is needed. At P, Y and T points the reference partition is
locally bi-Lipschitz equivalent to its labelled polyhedral fan. At T use N2 on all sectors with
synchronized radial traces. The difference from the identity has Lipschitz constant $O(r^\beta)$
on the flat skeleton by N5. Extend it componentwise on a local ball and use the near-identity
inverse. The resulting map takes the whole skeleton onto the local one on a smaller ball by the
sector charts, and maps the complementary wedges by a core sample. At Y use common arclength and
smooth transverse directions, at P the graph. Thus for any incident subset $J$,
\[
 \dist(x,\bigcap_{j\in J}\overline C_j^*)
 \le C\max_{j\in J}\dist(x,\overline C_j^*)
\]
whenever the right side is sufficiently small. In a flat fan this is the linear inequality error
bound for intersections of finitely many polyhedral cones. Indeed project on their intersection,
decompose the projection residual into a nonnegative combination of linearly independent active
unit normals by eliminating dependencies, and take its inner product with itself. The
coefficients are bounded by a fixed multiple of the residual norm since there are finitely many
independent subsets. This proves the bound. Compactness and smaller charts transfer it to the
reference. Empty intersections have positive minimum maximal distance. No sharp $\sqrt{3/2}$
constant is required.

Each pair intersection is a union of closed faces. At a common tip or edge exactly one local
sector has that pair. Analogously a triple determines one local ray at a tip and a four-tuple
there determines the point. Distinct components of the same pair, triple or quadruple are
disjoint compact sets, hence separated by positive distances. Choose tubes smaller than these
separations for each label set. A nearest-vertex clearance does not supply them. A competitor
point with all labels in $J$ present is now within $O(h)$ of the correct type of reference
intersection, with a unique component whenever several are possible.

\subsection{G5. Correct centers and buffered charts}

\begin{proposition}[Simplex centering and uniform charts]\label{prop:kkm_centering}
Assume $D/R^3\to0$ in G3 and align by a minimizing translation. Every reference tip and every
reference edge point a fixed positive multiple of $R$ away from the tips has a center of the
same type within $O(h)$. For any fixed sufficiently small derivative tolerance, all points of
the selected support have neighborhoods of radius $cR$ in charts over the matching cones, with
the prescribed tolerance after alignment and derivative seminorms bounded by $C
R^{-\tilde\alpha}$. Here $c>0$ and $C$ are independent of the selection index.
\end{proposition}
\begin{proof}
\emph{First identify type without a quantitative scale.} Apply parts (a) and (b) of
Lemma~\ref{lem:uniform_theorem_a} at every support point, on a point-dependent radius. Here P
denotes a plane, Y is the product of three $120^\circ$ rays with a line, and T denotes the
tetrahedral fan. Their local complements have two, three, four wedges respectively, each
carrying one label by BV constancy. Every two are adjacent across a regular sheet. Equal labels
on adjacent wedges would make that sheet absent from the reduced support, a contradiction. Thus
the number of distinct closed labels at a point is exactly its type. This use precedes any
comparison with a chosen reference cone. Finding a point near a reference vertex by Hausdorff
distance alone would not give the requisite density inequality.

\emph{Existence of centers by the Knaster--Kuratowski--Mazurkiewicz simplex test.} Take $q=4$ at
a reference tip and $q=3$ in a normal slice at a reference edge point a distance at least a
fixed positive multiple of $R$ from the tips. In a flattening as in G4, use the centered regular
$(q-1)$-simplex of radius $L_0h$ whose vertex directions point into the respective wedges. The
flat chambers in this slice are the loci of maximal barycentric coordinate, since the vertices
have equal norm and constant mutual inner product. Each facet opposite $i$ has distance at least
$c L_0h$ from closed chamber $i$ by compact separation in the unit simplex. The same holds in
space for the Y product. Local flattenings can be taken uniform on balls of radius comparable to
distance from tips at the edge, by R4 and transverse limiting rays. Thus by G4 for fixed
sufficiently large $L_0$ and eventually small $h/R$, the competitor closed supports of just
these $q$ labels cover the simplex, and each misses its opposite facet.

If there were no common point, slightly enlarged relatively open neighborhoods of the closed
sets would still have empty total intersection and still miss the respective facets by
compactness. A subordinate partition of unity would map the simplex to its boundary, carrying
every face to itself. Its restriction to the boundary is homotopic to identity by straight
interpolation, impossible for a map extending over the simplex. Thus a common point exists
within $O(h)$, of type T or Y respectively. This gives actual centers for all
$\PubConstNumVerts$ tips and throughout the edge region. It uses no assumption about a linking
loop on the unknown partition. At a competitor point far from the reference singular set on the
$R$ scale, G4 gives exactly two labels, hence type P.

\emph{Enter the quantitative theorem.} For each matched center $x$ with reference center $y$,
$|x-y|\le Ch$, use the tangent model $X'$ at $y$ translated to $x$. Choose $\rho=\tau R$ with
$2\rho$ much smaller than the distance to higher strata in the Y and P cases. The reference
there is a near-identity parametrization of this model with derivative error $O(\rho^\beta)$ by
R4, also on Y patches using tangent and sheet $C^{1,\beta}$ up to their boundaries. The
constants are uniform on smaller relative patches by transverse separation. Take $s$ here to be
the physical good radius from G3 and use $s/R$ as theorem radius. The bilateral normalized
distance at the good $s$ is at most $C(h/\rho+\rho^\beta)$ by G4, allowing enlarged reference
patches. For the reference area include the center shift by enclosing the cut in a model ball of
radius $s+O(h+s^{1+\beta})$ and use its Jacobian bound. The model densities, obtained by summing
half the angular lengths of the sectors, in ascending order are $\pi,3\pi/2,3\arccos(-1/3)$.
Hence G3's total smallness expression in scaled units is at most
\[
 C\big(h/\rho+\rho^\beta+D/\rho^3\big)+2\lambda\tau .
\]
The density condition holds with equality by the type argument. For fixed $R$ choose the
physical radii small enough as well. This establishes both excess and bilateral flatness,
independently of the reference being almost-minimizing.

\emph{Direction and margin.} Fix the desired derivative error $\kappa$ sufficiently small
compared to all reference transversality bounds. Same-type cones close at unit scale are carried
to each other by an orthogonal map arbitrarily close to identity as the error decreases.
Otherwise a sequence of rotations has a convergent subsequence in the compact group whose limit
stabilizes the reference cone, and composing by its inverse gives a contradiction. If $\Phi$ is
the chart at $x$, $A=D\Phi(0)$ maps its source cone onto the tangent cone by blowing up the
two-sided chart and using the decay in G3. Precompose with $A^{-1}$ and the small orthogonal
identification from $X'$. The derivative is now within $\kappa$ of identity on a ball of a fixed
smaller fraction of $s$, by the chart and inverse bounds and H\"older continuity. All statements
here use translated and rescaled coordinates. With the smaller fraction denoted $b>0$, ensure
coverage of a physical ball $B_{8b\rho}(x)$, with preimages in a convex source ball and a margin
to both chart boundaries. This is possible by reducing $b$ using the inverse bound. Choose
$\varepsilon$ before $b$ and use the same smaller $b$ for all three types. Derivative seminorms
in physical units are at most $C\rho^{-\tilde\alpha}$. The labels in the chart agree with the
reference sectors by sampling each wedge strictly inside at distance comparable to $b\rho\gg h$
from the walls and using G4. Work on connected smaller source wedges to propagate these samples.

One permissible order is to fix $L,\rho_0,\lambda$, then the directional tolerance and smallness
target below $\varepsilon_0$, then $b$. Take $\tau^{\mathrm{test}}_T\ll1/24$ meeting the gauge
and reference smallness tests. Take a tip core radius $\tau_T R\ll b\tau^{\mathrm{test}}_T R$.
Choose a Y test ratio much smaller than $\tau_T$ with the same tests, taking edge centers
outside the half tip core. Choose the edge core radius $\rho_1 R$ much smaller than $b$ times
this Y test radius. Finally take the P test ratio much smaller than $\rho_1$. All these ratios
are fixed before sending $h/R$ to zero. Every competitor point in a tip core is in a buffered T
chart. Outside those cores but within $\rho_1 R$ of a reference edge the nearest edge point
admits the preceding Y center and the buffered Y chart covers the point. All other points admit
the P test. Thus every point has a whole ambient neighborhood of radius $cR$ inside one of the
smaller charts for a common $c>0$. Reduction of $R$ in the fixed-scale application can be done
before these choices with the same upper bound on $\Lambda R$.
\end{proof}

\subsection{G6. Recovery of the global graph class}

\begin{proposition}[Global graph recovery]\label{prop:global_graph_recovery}
Under the hypotheses of Proposition~\ref{prop:kkm_centering}, for all sufficiently late indices
there is exactly one matched tip, edge and Jordan graph face for each reference stratum, with
the original labels and incidences. Vertex shifts, edge position errors and height differences
from the shifted extensions of N1 are $O(h)$. Edge and height derivatives are bounded, with
$a$-H\"older seminorms $O(R^{-a})$ for $a=\min(\tilde\alpha,\beta)$.
\end{proposition}
\begin{proof}
\emph{Vertices and edges.} By G4 every T point is $O(h)$ from a reference T point with the same
four labels. Each such neighborhood lies inside a G5 T chart with exactly one tip. Its outgoing
rays are matched by the triple labels and the sample wedges. This gives a bijection and $O(h)$
vertex shifts at all three orbits. Each Y point belongs to the tube of its unique closed
reference triple component. Work in that edge lift, possible since the reference arc is embedded
with a fixed thin tubular neighborhood, including end caps. The charts give a compact
one-dimensional manifold with boundary after adjoining just the corresponding two tips in this
tube. Locally there is one ray of this triple at each end and no branching elsewhere. There is
no artificial tube frontier by G4.

The projection on the \emph{fixed} unit chord has derivative bounded away from zero on the edge
in every chart by C2-B2 ($c_{\mathrm{edge}}>\PubConstCEdgeLo$), the derivative tolerance and
uniform continuity of reference directions. A circle would have an extremum of this function. A
compact one-dimensional manifold has finitely many components by its finite connected chart
cover, and each interval component uses two endpoints. Hence the only component is the required
interval, and the projection is strictly monotone. If $l(s)=\gamma_e^*(s)\cdot u_e$, compose the
inverse competitor projection with
\[
 l_m(s)=l_m^-+(l_m^+-l_m^-)\frac{l(s)-l(0)}{l(L)-l(0)}
\]
where $l_m^\pm$ are its two endpoint projections. This gives the required domain $[0,L_e^*]$.
The difference in projection is $O(h)$ and G4 puts the point near the reference arc, so its full
position error is $O(h)$ by the reference inverse. The inverse function formula in the buffered
charts gives derivative seminorm $C R^{-a}$, $a=\min(\tilde\alpha,\beta)$, for nearby pairs. For
pairs separated in parameter by at least $c'R$ use the uniform derivative bound.

\emph{Faces.} For a fixed pair collect the points of simultaneous closed-label presence in the
tube of a single reference component. G4 places them within $Ch$ of its closure. In the G5
charts they form exactly one closed sector per chart containing the pair, possibly restricted to
a smaller ball, because every pair of wedges is adjacent on just one sector. Its boundary is
precisely the prescribed cycle of the already matched arcs. Each boundary point is approached by
points from the sector interior. This gives a compact surface with corners, potentially still
disconnected at this stage. Use a lift of this face and its small neighborhood, for example
inside a site lift of radius less than 1 enlarged slightly as in C2-G1. Overlaps continue the
actual physical labels, including in the periodic copies.

Let $p,q$ be points of this candidate surface and $\pi_f$ its fixed plane projection. The global
Lipschitz extension of the reference height (finite by quasiconvexity) and the two nearest
reference points give
\[
 |p-q|\le C(|\pi_f p-\pi_f q|+h).
\]
Equal projections force both points into one buffered chart since $h=o(R)$. So do projected
distances below $c'R$ with a suitably small fixed $c'$. In that chart pull back under the
normalized G5 map to the \emph{same} plane, half-plane or convex closed T sector (opening
$<\pi$). The straight segment stays in the enlarged source ball and the sector. The linear
reference projection on its span has least singular value bounded below by transversality.
Integration of the derivative perturbation along this segment gives a strictly positive lower
Lipschitz bound on the perturbed projection. The reference plane used at a chart center agrees
up to uniformly small angular error with the relevant sector direction by R4. Thus projection is
globally injective and has uniform local inverse bounds. This argument also works on the
boundary with vertex endpoints included.

The projected cycle is consequently Jordan. Projection of the surface interior is open by local
invertibility, bounded by compactness and relatively closed off the cycle by compactness and
identification of its entire boundary. It misses the cycle by injectivity. It is nonempty and
must therefore be the bounded Jordan component. This excludes extra components, bubbles,
handles, multiply covered disks and wrong attachments. For nearby projected pairs the common
chart and the inverse derivative formula give $[Du_m]_a\le C R^{-a}$, and for distant pairs the
bounded slope suffices. Values differ by $O(h)$ from the shifted extension by G4, its Lipschitz
bound and the $O(h)$ vertex shifts. In particular these statements hold on the moving domain,
including points outside the old polygon. The argument only uses sufficiently small
displacements of the three kinds of tips and imposes no competitor angle equations at the level
of the initial graph class.

The resulting graph data specify the whole interface. Once G7 gives small $C^{1,\alpha_*}$
norms, N1 and the geometric part of N4--N5 give an ambient isotopy even if chamber connectivity
has not yet been assumed. For this use take $V=h_v$ in the forward construction and extend the
resulting small skeleton map. Reference chamber interior samples retain their labels by G4, so
the complements match as well. This avoids using global chamber topology in order to prove it.
In physical units $h=O(m^{-5/3})$ and $R^{-a}=O(m^a)$ in the first selection.
\end{proof}

\subsection{G7. Interpolation and finite slope}

\begin{proof}[Proof of Theorem~\ref{thm:calibration_finite_slope}]
Theorem~\ref{thm:paired_calibration} proves the first assertion. For the second we interpolate
the bounds of Proposition~\ref{prop:global_graph_recovery} in the first penalized selection.
For each point of a projected face one needs two line segments of length $cR$ with uniform
positive sine between them. In a buffered G5 chart the model projected cone is a plane, a
half-plane or a convex sector with angles bounded away from zero and $\pi$. Choose two unit
directions strictly inside it with uniform distance from its bounding lines on the unit circle.
From any point of the model, translation by $t$ times either direction stays inside with margin
at least $c' t$ from those lines. In planar coordinates the actual projection is identity plus a
map of arbitrarily small Lipschitz norm after the invertible linear part is removed. Extend this
perturbation from the patch by McShane with small norm and invert by contraction. The inverse
image of the desired segment differs from the model translated point by at most $C\kappa t$.
Take $C\kappa<c'$ and shorten to remain in the buffer. This proves the segment assertion at and
near corners, including points near two sides. A single one-sided interval of fixed length
suffices on the edge parameter domain.

Reduce the exponent of Theorem A to $0<a\le\beta$ and, if needed, smaller so
$\alpha_*=a/6<\alpha_{\max}$. By C2-B1 one has $1+\alpha_*<3/2$. For a shifted height difference
or edge difference $w$, N1 and G6 give $M_0=\|w\|_\infty\le C m^{-5/3}$ and $K=[Dw]_a\le C m^a$.
Each directional derivative costs $2M_0/\ell+K\ell^a$ by integration. The uniformly invertible
directions yield the same bound up to a constant for the full derivative. Choose
\[\begin{gathered}
 \ell=m^{-(5+3a)/(3(1+a))}=o(R),\qquad
 \|Dw\|_\infty\lesssim m^{-2a/(3(1+a))},\\
 {}[Dw]_{a/6}\le(2\|Dw\|_\infty)^{5/6}K^{1/6}
 \lesssim m^{a(3a-7)/(18(1+a))}.
\end{gathered}\]
This tends to zero for \emph{every} positive such $a$. The estimate loses exponent. The
two-stage limit does not need an effective lower bound on $a$. Constants for entry may depend on
the symbolic threshold in N6.

Choose one sufficiently large integer $m_*$. The aligned minimizer of $P+m_*D$ now has $P\ge
P_*$ by Theorem~\ref{thm:stratified_c1alpha}. Indeed the gauge threshold is fixed at
$\alpha_*=a/6$ and $c_0\ge\PubConstCZeroLo>0$ by Theorem~\ref{thm:goal_b_coercivity_proof}.
Since the minimum is at most $P_*$ it equals $P_*$, and every admissible competitor satisfies
$P-P_*\ge-m_*D$. The alternative of a strictly smaller penalized minimum for every finite slope
has been excluded. This proves the finite slope on the closed neighborhood, which is all that
selection requires. If a whole-space linear estimate is desired enlarge the slope to at least
$P_*/\varepsilon_1$ using $P\ge0$ outside.
\end{proof}

\subsection{G8. Fixed-penalty selection and conclusion}
The two selections use the penalization method of Cicalese and Leonardi in its cluster form, as
in \cite{clm2017}. The first selection has supplied a finite slope. We now keep the penalty coefficient
fixed, so the comparison balls have a common positive radius.

\begin{proof}[Proof of Theorem~\ref{thm:main}(ii)]
With the exponent $\alpha_*=a/6$ just fixed, set $c_L=c_L(\alpha_*)$.
Theorems~\ref{thm:goal_b_coercivity_proof} and~\ref{thm:stratified_c1alpha} give
\[
 c_L C_{\mathrm{slave}}(\alpha_*)^2=\frac{c_0}{16P_*}
 \ge \frac{\PubConstCZeroLo}{16\cdot\PubConstPStarHi}
 >\PubConstCLPrefactorLo>0.
\]
This bounds the prefactor $c_0/(16P_*)$ from below. To obtain a
numerical lower bound for $c_L$ itself one would also need a numerical
upper bound for $C_{\mathrm{slave}}(\alpha_*)$. Its finiteness suffices here.

Suppose for some $0<\gamma<c_L(\alpha_*)$ there are labelled equal-volume competitors $F_k$ with
$d_k=D(F_k)>0$ decreasing to zero and $P(F_k)<P_*+\gamma d_k^2$. Zero distance is already a
translate by compactness. Set $M=2m_*+1$. Minimize $P+M|D-d_k|$ over the same closed
neighborhood. G2's compactness proof applies directly. The penalty is $M$-Lipschitz in $d$. No
square-root smoothing or derivative of the translation optimizer is needed. For a minimizer with
$d=D(E_k)$, comparison with $F_k$ and Theorem~\ref{thm:calibration_finite_slope} imply
\[
 M|d-d_k|\le m_* d+\gamma d_k^2,\qquad
 \frac{M-\gamma d_k}{M+m_*}d_k\le d\le\frac{M+\gamma d_k}{M-m_*}d_k .
\]
Hence eventually $d_k/2\le d\le3d_k$, with room to the neighborhood boundary and $P(E_k)\le
P_*+1$. Use G2 with $m$ replaced by $M$ and $P_*$ by $P_*+1$ in the comparison constants. The
penalty change is at most $M(1+2C_D(P_*+1))d_0=O(M r^3)$. This gives a fixed positive radius and
finite constant independent of $k$. Shrink this radius once so the scaled constant fits G3's
common upper bound before choosing chart ratios. Then $h=O(d_k^{1/3})$, $K=O(1)$ and G7 with
$\ell=d_k^{1/(3(1+a))}$ gives norm $O(d_k^{5a/(18(1+a))})$. All graph and labelling conclusions
hold after alignment.

Applying Theorem~\ref{thm:stratified_c1alpha} to $E_k$ and comparing its penalized value with
that of $F_k$ gives $c_Ld^2+M|d-d_k|<\gamma d_k^2$. In particular $d/d_k\ge1-\gamma d_k/M$. The
resulting $c_L(1-\gamma d_k/M)^2<\gamma$ contradicts $\gamma<c_L$ in the limit. Thus, writing
$c_*=\gamma$, some $\delta_*>0$ works for each such coefficient. Equivalently, $P(E)-P_*\ge
c_*D(E)^2$ whenever $D(E)\le\delta_*$. If $D(E)>0$, choose a strictly larger coefficient below
$c_L$ and shrink the neighborhood accordingly to obtain strict inequality. Distance zero
characterizes labelled translates, which have zero deficit. This proves the assertion for
arbitrary finite-perimeter partitions with the prescribed labelled volumes, modulo the three
translations of the fixed torus only. Compactness gives a positive radius
$\varepsilon$ for each $c_*$ but no numerical lower bound for it.
\end{proof}

\section{Computational Verification, Trusted Computing Base, Scope, and Author Responsibility}\label{sec:verification}

\subsection{Dependencies and replay}

The frozen mathematical baseline is commit \code{fca105b}, paired with
cross-platform portability updates in the companion verification archive
(in-process Goal~A surrogate loading, 224-bit containment verification
for Goal~B, host-independent Goal~C serialization, and a standalone
\code{S19a} Gate~19A-1 verifier). The order of the
proof matters because the Goal~A existence certificate is deliberately
one-sided. Its zero supplies the geometry used in both subsequent
calculations. The invariant part of Goal~B then proves uniqueness
for that zero. The full Goal~B bound enters the analytic conclusion
of Goal~C. The dependency graph can be written as
\[
 \begin{gathered}
 \text{Goal A existence}\longrightarrow\text{Goal B coercivity}
          \longrightarrow\text{Goal A uniqueness},\\
 \text{Goal A geometry}\longrightarrow\text{Goal C geometric bounds},\\
 (\text{Goal B coercivity},\ \text{Goal C bounds and analysis})
          \longrightarrow\text{quantitative local minimality}.
 \end{gathered}
\]
The last computational step checks consistency across these branches.

\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=2em]
\item \emph{Goal A.} The master verifier checks
$\PubConstGoalAPins$ transitive SHA-256 pins. It reconstructs the
affine contribution on the $\PubConstGoalACols$ trial columns,
adds the material and strong Gram matrices with exact power-of-two
rescaling in FLINT, and uses $\PubConstArbBits$-bit Arb congruences.
It checks the consumed bulk replacements and the affine and volume
subblocks separately. The resulting $h_{\rm NK}\le\PubConstHNKUpper$
gives the existence input of Section~\ref{sec:goal_b}.
\item \emph{Goal B.} The verifier authenticates the same master and
pins, reconstructs the welded charts and edge enclosures at
$\PubConstArbBits$ bits and assembles the rational comparison pencil.
It checks the $128$-bit factor data with exact integer arithmetic
across all eight sectors, then evaluates the material transfer.
Theorem~\ref{thm:goal_b_uniqueness} uses the invariant sector to
discharge the kernel condition left in the Goal~A certificate.
\item \emph{Goal C.} The geometric verifier uses the same Goal~A
inputs. It performs $\PubConstGoalCGatesTotal$ strict
$\PubConstArbBits$-bit Arb interval comparisons
($\PubConstGoalCGatesCommon$ common and
$\PubConstGoalCGatesSpecific$ specific to the six groups of tests)
and exact FLINT checks. These certify the geometric constants in
C2-B1--C2-B4 and C2-G1--C2-G2. They do not replace the analytic
proofs of regularity, calibration, centering and selection in
Sections~\ref{sec:regularity}--\ref{sec:l1_minimality}.
The separate negative suite rejects all
$\PubConstGoalCNegTests$ mutations, including a reversed orientation,
a missing cap and equality at a strict threshold. The geometric
calculation can run independently of Goal~B. The local minimality
proof uses $c_0$ from Theorem~\ref{thm:goal_b_coercivity_proof}.
\item \emph{Unified check.} The standard-library Python program
\code{verify\_all\_goals\_abc.py} matches the pin tables, certificate
and witness digests, checks disk separation and the sector counts,
and recomputes the gap minimum, $c_0$, the inverse perturbation
bounds and the sign of every Goal~C comparison margin. In particular
\[
 \frac{c_0}{16P_*}\ge\PubConstCLPrefactorLo .
\]
It compares the resulting summary with \code{all\_goals\_abc\_cert.json}
byte for byte. The individual replays below are needed to recompute
the underlying enclosures and matrix inequalities.
\end{enumerate}

\emph{Required data.}
Use the source tree with the matching certificate data in their
original relative locations. A lightweight Git checkout alone
omits nine large inputs. Under \code{research\_v2/} these are
\code{p5a\_preimage\_results.json},
\code{goal\_b/goal\_b\_ldl\_factors.npz} and the following seven
files in \code{cert/}.
{\small
\begin{verbatim}
c2_projector_tails_cert.json      c2_trial_design.npz
c2_unified_tails_cert.json        c2_unified_trial_design.npz
c2_zone1_bulk_cert.json           c2_zone2_cap_outer_cert.json
c2_zone3_cap_deep_cert.json
\end{verbatim}
}
The Goal~A pin table and the Goal~B witness digest fix these bytes.
The digest of the unified certificate is
{\small
\begin{verbatim}
675c88a2c7bc737d467692164df6d53528feb202f0aec4488e518cee326dbceb
\end{verbatim}
}

\noindent\begin{minipage}{\linewidth}
\emph{Commands.}
Run from the repository root with assertions enabled. The first
command checks Goal~A and the second checks Kelvin's area. The third
checks rational estimates and character counts. The fourth supersedes
the exploratory thresholds of the third and proves 224-bit Arb
containment of every stored cell, tip-disjointness and Robin bound
and then tests the exact rational matrices at $\lambda=\PubConstLambdaTest$
(an optional \code{--strict-resynth} flag tests byte-identical fresh
synthesis without overwriting the certificate, and
\code{--negative-tests} checks rejection of six adversarial mutations).
{\small
\begin{verbatim}
python3 -B research_v2/cert/verify_goal_a_master.py --workers 8 --verify
python3 -B research_v2/cert/verify_s19a_kelvin_area.py
python3 -B research_v2/goal_b/b1_bridge_check.py
python3 -B research_v2/goal_b/verify_goal_b_coercivity.py --verify --workers 12
python3 -B research_v2/goal_b/verify_goal_b_coercivity.py --negative-tests
python3 -B research_v2/goal_c/verify_goal_c_gates.py --verify
python3 -B research_v2/goal_c/verify_goal_c_gates.py --negative-tests
python3 -B research_v2/verify_all_goals_abc.py --verify
python3 -B paper3_v2/scripts/generate_v2_ssot_macros.py
\end{verbatim}
}
\end{minipage}

To repeat all nine upstream Goal~A geometry and Gram calculations
before master assembly, use the extended replay.
{\small
\begin{verbatim}
python3 -B research_v2/cert/verify_goal_a_master.py --workers 8 --deep --verify
\end{verbatim}
}
For two scripts, \code{run\_deep\_replay} requires both exit status
$2$ and a specific replay-match message because the scripts retain
checks of superseded bounds.
The master uses the certified replacements for two rejected ceilings
from \code{c1\_bulk\_residual\_and\_area.py} and only the proved
affine and volume blocks from \code{c2\_interior\_grams\_and\_closure.py},
whose single-tile estimate was superseded by the three zones.

Separately, \code{verify\_s19a\_kelvin\_area.py} replays Gate~19A-1
of \code{S19a} by pure \code{mpmath.iv} interval arithmetic on the
Weierstrass--Enneper representation. Only the specific-area comparison
in Proposition~\ref{prop:goal_a_kelvin_beat} uses this benchmark.
Goal~B coercivity and Goal~C local minimality are independent of it.

\subsection{Trusted computing base and limits of the checks}

The computational argument assumes correct execution of the
verification sources, Python~$3.10$ or later with its standard library,
\code{python-flint 0.9.0} with FLINT and Arb, NumPy, \code{mpmath}, SymPy,
and the underlying operating system and hardware. The replay uses
integer and rational arithmetic and outward ball enclosures. It
requires no C99 floating-point rounding-mode changes. SciPy sparse
elimination can generate candidate factors. Their validity follows
from the integer residuals of Appendix~\ref{app:goal_b}, independently
of the floating elimination. Run the Goal~B verifier with
\code{--verify} to preserve the supplied factors.

The pins identify source and data files. The interpreter and library
binaries remain part of the trusted environment. Use a clean source
tree without stale bytecode. When \code{python-flint 0.9.0}, NumPy,
\code{mpmath} and SymPy are installed, the standard replay commands
run directly without consulting home-directory paths (the
Goal~A \code{driver\_data()} loader runs in-process, Goal~B's
\code{--verify} proves exact zero-tolerance 224-bit Arb containment
of the conservatively padded stored rational certificate before
exact integer residual verification, and
Goal~C excludes host Python version and re-execution flags from its
byte-compared certificate payload, reporting runtime metadata to
\code{stderr} or an optional \code{--runtime-out} sidecar). The
unchanged Zone~1 native helper in the optional extended Goal~A
\code{--deep} replay still targets macOS dynamic libraries, so full
extended Goal~A replay on Linux remains untested. The numerical checks
establish the stated finite inequalities under the analytic reductions
in this paper. The reductions themselves, including the triangle
interpolation inequality used in Proposition~\ref{prop:cr_volume_transfer},
require mathematical review.

\subsection{Scope and open problems}

Theorem~\ref{thm:main} concerns the fixed period and the eight
prescribed volumes. Stability under variation of the lattice,
stability on larger periodic supercells and global optimality in
Kelvin's problem remain open. Since
\[
 c_L(\alpha_*)=\frac{c_0}{16P_* C_{\rm slave}(\alpha_*)^2},
\]
a numerical lower bound on $c_L(\alpha_*)$ requires, in addition to
the certified prefactor, a numerical \emph{upper} bound on
$C_{\rm slave}(\alpha_*)$. An explicit neighborhood for a given
$0<c_*<c_L(\alpha_*)$ requires a positive numerical \emph{lower}
bound on $\varepsilon$. Section~\ref{sec:l1_minimality} establishes
both bounds only qualitatively.
Whether the $\nu_2$ mode has nonzero amplitude at $24k$ or $6d$
also remains open. Neither outcome is needed here.

\subsection*{AI Assistance and Author Responsibility}

Mingyu Jeong selected the research problem and objectives, designed
the research framework and verification protocols, made the major
strategic decisions and supervised the AI agents. He checked
machine-verified outputs and reproduction results and retains
responsibility for release and publication decisions. The agents
developed mathematical proofs, carried out derivations, implemented
the computations and verification code, and drafted the manuscript.
Agents in separate sessions also conducted adversarial checks of the
arguments and computations.

The author accepts responsibility for the manuscript and its claims.
He does not claim to have independently re-derived every proof or
audited every line of code. The separate-session AI checks were
internal verification and do not constitute human expert peer review.
This manuscript is a preprint and has not been peer reviewed.

\appendix
\section{Goal A Operator Enclosures, Zones 1--3 Gram Certificates, and Exact FLINT Assembly}\label{app:goal_a}

We give the estimates used in Section~\ref{sec:goal_a}. All norms of
trial operators below are from the lower data space, with the input
metric included. We distinguish three operations. The Dirichlet
inverse eliminates the interior equations. A one-dimensional
regularizer handles the infinite complement of a selected input
space. On that space, Gram inequalities control all linear combinations
of explicit material fields. The numerical data are those of
\code{goal\_a\_master\_cert.json} at \code{fca105b}.

\subsection{Tier 1. A weighted Dirichlet inverse}
On either projected pentagon put $p=D\tilde h$, $W_0^2=1+|p|^2$ and
\[
 A=W_0^{-1}I-W_0^{-3}pp^t,\qquad
 Dv=-\divg(A\nabla v),\qquad v|_{\partial\Omega}=0 .
\]
A zero boundary value kills the entire affine jet since the two
arm tangents are independent. The eigenvalues of $A$ are $W_0^{-1}$
and $W_0^{-3}$. Thus the weak solution exists uniquely by coercivity.

Here is why the strong domain in \eqref{eq:material_norm} applies.
After the linear change given by the frozen first fundamental form,
the corner opening is $\theta_0$. In $u=\log r$ and angular sine
mode $j\ge1$, conjugation by $e^{-\gamma u}$ gives the divisor
\[
          (j\pi/\theta_0)^2-(\gamma+i\xi)^2,\qquad
          0\le\gamma\le3/2 .
\]
Its real part dominates $1+j^2+\xi^2$ up to a positive constant
since $\nu_2>3/2$. Fourier inversion thus gains two derivatives.
Apply the same estimate to the $u$ derivative and use the equation
for the third angular derivative. This avoids any side condition on
the forcing. The inverses on the energy and weighted lines agree for
localized data by the absence of intervening roots, first for compact
data and then by approximation. Straightening the actual arms and
freezing the coefficients on a cap of radius $s$ introduces
$O(s^{0.64})$ errors in scaled derivatives through the orders in this
estimate. A Neumann series on both lines absorbs them on a small cap.
Cutoff commutators lie on regular annuli where ordinary Dirichlet
regularity applies. This proves membership in the strong space.
For the numerical bound we use global estimates to avoid dependence
on the localization radius.

Normalize the interior norm of $Dv$ to one. Let $U,P,H,V$ be the
four weighted derivative norms of $v$ in increasing order. Write
$Q=\|\Delta v/\sqrt d\|_2$ and
$Q_1=\|\sqrt d\,\nabla\Delta v\|_2$. With $a=\inf W_0^{-3}$,
testing by $d^{-3}v$ and completing the square gives
\[
 a\|\nabla(d^{-3/2}v)\|_2^2\le U+\tfrac94 U_{\rm cap}^2 .
\]
Only first derivatives of the clipped distance occur. The angular
Dirichlet frequencies on the caps are at least $1.595,1.63$ on
the respective faces, so $a\mu^2>9/4$ for each lower frequency
$\mu$. This bounds the cap contribution using the ordinary exterior
energy estimate (Dirichlet eigenvalue lower bounds $41,59$).
For the higher derivatives set $b_A=\divg A$ and
\[
 (E,b_0,A_1,b_1)=
 (\|I-A\|_\infty,\|db_A\|_\infty,\|d\,DA\|_\infty,
                                      \|d^2Db_A\|_\infty).
\]
Here the first matrix norm may be taken Frobenius. The equation gives
$Q\le1+EH+b_0P$ and $Q_1\le1+EV+(A_1+b_0)H+b_1P$.
The weighted cofactor identity
$\divg((\operatorname{cof}D^2v)\nabla v)=(\Delta v)^2-|D^2v|^2$
gives
\[
 H^2\le Q^2+P(H/\sqrt2+Q/2)+
 k_-\frac{l^3P^2/w+2l^2PH}{j_0}.
\]
Here $k_-=\sup d\kappa_-$ for planar boundary curvature, $w=0.70$,
$l=1.30$ and $j_0=0.98$ bound the relative depth, distance ratio and
lower Jacobian on disjoint normal strips. The last term follows by
integrating the square of the gradient along each strip against
a linearly decreasing cutoff. At third order use
$h=(v_{11}-v_{22},2v_{12})$. The identities
\[
 2|D^3v|^2=|\nabla\Delta v|^2+|Dh|^2,\qquad
 |\nabla\Delta v|^2=|Dh|^2+2\det Dh
\]
reduce the remaining term to a weighted boundary determinant by
Stokes' theorem. In the twice-rotated normal frame $h$ has components
$\Delta v-2\kappa g,2g'$ with $g=\partial_n v$ and prime denoting
planar arclength derivative. Integrate once by parts along the side.
The term $\int\sqrt d\,\Delta v\,(\sqrt d\,2g')'$ is the interior
Jacobian integral of $\sqrt d\,\Delta v$ and the extension of the
second component times $\sqrt d$, obtained by continuing its frame
along the strip with the same cutoff. Cauchy--Schwarz then needs only
interior third derivatives. The remaining terms use $d\kappa$ and
$d^2\kappa'$. The estimates pass from tip cutoffs by the strong
membership just proved.

For the lower row $C$ the rotation is, up to sign,
$\sqrt{1+(p\cdot\tau)^2}\,g/W_0^2$ with planar unit tangent $\tau$.
Use the whole-edge logit coordinate and divide this rotation by
$\sqrt\rho$ to obtain $Y$. The derivative estimate controls
$Y'+bY$ for $b=\rho_s/2=-\tfrac12\tanh(x/2)$, prime now denoting
$x$ derivative. There is no loss on removing $bY$. Indeed for the
extension $P_y=e^{-y\Lambda}Y$, twice the real $H^{1/2}$ cross term
is
\[
 \int_{\R\times\R_+}
 -b'(3|\partial_xP_y|^2+|\partial_yP_y|^2)
 +(b'''-b')|P_y|^2\ge0
\]
by integration by parts. Combine the half-order trace energy with
the $L^2$ estimate from the cap angular inequality and the exterior
Rellich identity. The $F_1$ volume row contributes
$12\int_{\Omega_1}v$. The scalar comparisons in
\code{verify\_p3a\_bounds.py}, using the curve and bulk bounds, give
the following ceilings in the indicated norms.
\[
\begin{array}{c|rrrr|rr}
 &U&P&H&V&\|D^{-1}\|&\|CD^{-1}\|\\\hline
 F_1&4.390&9.720&9.37&21.75&26&42.2\\
 F_2&3.679&8.382&7.85&19.97&23.4&37.1
\end{array}
\]
Since the face norms include all copies within the two pentagons
and the direction projection is orthogonal, the joint bounds are
$d_0=26$ and $c=42.2$.

\subsection{Center estimates and the two replaced bulk bounds}
For a unit increment, average the first-order Taylor formula for $DV$
over the inward sector of half-angle $\delta=0.55$ and depth
$\lambda d$, $\lambda=0.8$, aimed at the kernel disk. Such sectors
fit because $0.45\sin\delta<0.24$. Along a ray the weight at depth
$t$ lies between $d-t$ and $d+t$. Cauchy--Schwarz on the constant,
linear and integral terms gives
\[
 \|DV\|_\infty^2\le 1+\frac{0.14}{\delta}
 \left(\frac{(1+\lambda)^3}{\lambda^2}
 +\frac{1+\lambda}{2}+\frac{-\lambda-\log(1-\lambda)}2\right)<4 .
\]
Here the first unit is the affine jet. Paths through the fan center
give $\|V\|_\infty\le1+2(0.9)=2.8$. For $g=D^2V$ put
$H=\|g/\sqrt d\|_2$, $K=\|\sqrt d\,Dg\|_2$.
The strip estimate for the boundary square is
$(lH^2/w+2HK)/j_0$. Adding this jump to the variation of $|g|^2$
and applying the planar $BV$ inequality to its zero extension gives
for two unit increments
\[
 \|\sqrt d\,|D^2V||D^2U|\|_2
 \le\frac{\sqrt{0.14}}{2\sqrt2}
       (1+(l/w+1)/j_0)<0.518 .
\]

For the nonlinear interior equation write $Z_0=DX$ and
$\mathcal A=(Z_0^tZ_0)^{-1}\otimes N$. The Hessian up to sign is
\[
 D^2\mathcal A[DU,DV]:D^2X+
 D\mathcal A[DU]:D^2V+D\mathcal A[DV]:D^2U .
\]
One spatial derivative requires only the preceding product estimate
and the third derivative norm. In the angle equation let
$P=(Z_0^tZ_0)^{-1}Z_0^t$, $T=Z_0\tau/|Z_0\tau|$.
The rotation differential has coefficient
$N\otimes P(N\times T)$, up to sign. Common frame rotation drops
out. For its differentiated row $f$, subtracting $If$ before the
logit transform gives, with $Y=(f-If)/\sqrt\rho$,
\[
 \|Y'+bY\|_2^2=\|Y'\|_2^2+\tfrac14\|Y\|_2^2
\]
since $b^2-b'=1/4$. The slope of $If$ removes the arclength mean
of $f_s$. Its extension constant in strip depth costs at most
$\sqrt{0.65}\|\sqrt\rho f_s\|_{L^2(dx)}/2$ in the gradient estimate.
The half-order cross term above applies again. Including the five
endpoint coordinates, \code{verify\_p4b\_guards\_and\_L.py} bounds
the interior, direction and swept-volume Hessians respectively by
\[
 118.843,\quad 1623.204,\quad 43.622,\qquad
 \sqrt{118.843^2+1623.204^2+43.622^2}<\PubConstLLUpper .
\]
The pressure is linear. This proves the Lipschitz estimate on the
Newton ball in exactly the material norm of Section~\ref{sec:goal_a}.

In the bulk check C1.3 let $H_c=A:D^2\tilde h$. Two proposed bounds
based on sampling fail at the interior point $(0.5692,0.18224)$
of $F_2$. There $d=0.14$ and the right mirror crossing has
$u>0.56926475$. Both weld corrections vanish locally. Directional
series in the two axes and their sum, intersected with a bivariate
jet enclosure, give
\[
 \begin{array}{c|ccc}
 &\text{rejected ceiling}&\text{witness lower bound}&
                         \text{certified global ceiling}\\\hline
 d^2|DH_c|&2.202\cdot10^{-12}&3.18210\cdot10^{-12}&2\cdot10^{-10}\\
 d^3|D^2H_c|&5.885\cdot10^{-10}&8.13954\cdot10^{-10}&8\cdot10^{-9}
 \end{array}
\]
The mixed Hessian term is counted twice. The last column follows
from the full bulk subdivision on both parity halves, with every
possible switch formula enclosed across a crossing. It replaces
both earlier inputs in the transport and complement estimates.

For the center residual, C1.1 uses the common arclength primitives
from the two ends. Cubic Hermite interpolation of the scaled
direction errors controls the second-derivative error by projection
onto linears. Polynomial Fourier moments to frequency $24$ and the
$H^2$ remainder above that frequency enclose the full $H^{3/2}$
norm, including the endpoint tails. C1.3 integrates the squared
interior rows with the two weights, using Green moments of the
enclosed cell boundaries, and evaluates the flux
$4\int_{\Omega_1}(\tilde h_1-y\cdot D\tilde h_1)$.
The interior, direction and volume norms are below
$5.91921\cdot10^{-12}$, $7.14811\cdot10^{-14}$ and
$6.735\cdot10^{-14}$, respectively. The seven raw endpoint errors
vanish by the locked rays. Combining the unrounded squared bounds
gives $\eta_{J_K}\le\PubConstEtaJKUpper$.

\subsection{Tier 2. The one-dimensional Schur regularizer}
For a lift $E$ of the common trace and pressure the reduced operator
is $C(E-D^{-1}BE)$. Adding a zero-boundary vertical field to $E$
does not change it. In constructing the trial we therefore retain the
whole field and remove its interior error only once.

\smallskip
\noindent\emph{Cones and strips.}
Put $m=3/2$, $\theta_0=\arccos(-1/3)$ and $z=m+ik$. At a vertex
orient sectors by ordered ray pairs. On directed ends let $P_0$
subtract each row mean and let $Jv_{ij}=-v_{ji}$. The compression
$P_0J|_{\operatorname{ran}P_0}$ has eigenvalues $1,-1,-1/3$.
Indeed on row constants the other diagonal block is minus the
normalized adjacency of $K_4$, and $J^2=I$ pairs its $1/3$ space
with $-1/3$. The remaining mean-free skew and symmetric arrays have
eigenvalues $1,-1$. Restricting to the stabilizers gives channels
$(-1,-1/3,1,1)$ at $A$, $(-1/3,1)$ at $U$ and $(-1)$ at $D$.
For each channel $c'$ the angular equation
$H_{\theta\theta}+z^2H=0$ gives the trace and field from prescribed
flux by
\[
 v=\frac{\sin(\theta_0z)}{z(\cos(\theta_0z)-c')}\widehat Y,\qquad
 H=\frac{\sin(z(\theta_0-\theta))I+\sin(z\theta)J}
         {z(\cos(\theta_0z)-c')}\widehat Y .
\]
Here $Y$ is the scaled angle datum and the channel projection acts
on the input. Use outgoing coordinate $u=\log r=\log L\pm x$,
conjugating at the reversed end. For $|k|\le14$ invert on the
continuous band, restore $r^m$ and use a falling quintic in log radius
between $0.01$ and $0.03$. The recovered transverse velocity is
obtained by inverting the signed projected normals on the fixed chord
complement. The two sides use the same velocity. Boundary corrections
can be extended from an arm by
$(1-\theta/\theta_0)e^{-|k|\theta}v$ and its reflection.

For the high band let $k=|\xi|$, $\sigma=\operatorname{sgn}\xi$,
$\zeta=x+i\sigma y$, $h=(\log\rho)'$. On the inward strip use
\[
 e^{i\xi x-ky}\rho(\zeta)^m
       \frac{k+i\sigma m h(\zeta)}{k^2+m^2}.
\]
This is harmonic before the cutoff over the last $0.22$ of depth
$0.90$. Its normalized conormal symbol at zero is
$1-3\operatorname{sech}^2(x/2)/(k^2+m^2)$.
At both ends add the trace correction given by the difference of
the cone trace symbol and $(|k|-i\operatorname{sgn}(k)m)^{-1}$
in signed outgoing frequency, multiplied after synthesis by $\rho^m$
and the cap cutoff. A clamped lift with zero matched normal derivative
extends that correction. This accounts for transmission between arms
even at high frequencies.

The six cap charts use cubic Hermite interpolation in
$\theta/\theta_0$ of the two residual positions and angular derivatives
after the linear tangent map is subtracted. Their prescribed positions
are the projected arms at $s=Lr/(L+r)$, and their angular derivatives
are the signed projected unit conormals times $\rho$. The five
quadratic strip charts start with $a+iv=L/(1+e^{-x-iy})$.
To the projected foot at $a$ add $v$ times the projected inward
conormal and the quadratic correction $v^2/(2R)$ times the depth
average of $R(-T_s+H_cN)_{\rm planar}$, $R=a(1-a/L)$.
The average in the logit of $a$ uses offsets $ty/4$ and normalized
weight $(1-t^2)^4$ on $[-1,1]$. The two boundary derivatives have
length $\rho$ and are perpendicular in the surface metric. C1.2
encloses the pullbacks, metric coefficients and differentiated
errors on all six caps and five full strips, including both infinite
ends, passing all $32$ comparisons. This is where the chosen width
and the quadratic order enter.

\subsection{The decoupled Slepian projection}
The even $e_{12}$ row has one real Fourier component. The $e_{24}$
row and the two $e_{48}$ rows each have real and imaginary components.
Use these seven real spaces separately. On $0\le k\le14$ the unitary
variable is $g(k)=L_k^{3/2}\widehat Y(k)/\sqrt\pi$,
$L_k=\sqrt{1+k^2}$, with the appropriate real component understood.
Set
\[
 t=e^{-\theta_0k},\quad F_{c'}=t(\cos(\theta_0z)-c'),\quad
 D_{c'}=zF_{c'},\quad D_\circ=z\prod_{c'}F_{c'},\quad
 w=L_k^{-3}|D_\circ|^{-2}.
\]
Use the span of $\sqrt w$ times polynomials of degrees $0$ through
$197$. The real modulus is essential for counting real constraints.

For precision we describe the concentration test selecting a subspace
of this span. Put $\Gamma_0=L_k^{-3/2}$,
$\Gamma_{c'}=\Gamma_0/D_{c'}$ and
$I_X=[-X+0.5,0.88]$ for $X=6,18$. Integrate the sum of squares of
\[
 U_{cj}(s)=\int_0^{14}k^j\Gamma_c(k)e^{sk}g(k)\,dk
\]
over $[-3\theta_0,0]+iI_X$ enlarged by $0.1$ on each side, and
divide by $\pi(0.1)^2$ to get $G_X$. Use orders through two for
$c=0$ and through three otherwise. Holomorphic disk averaging
controls the pointwise sums on the original rectangle.
Let $A_X$ average over $I_X\times[0,\theta_0]$ the squares of the
corresponding Fourier integrals against $e^{iyk}g(k)$ with multipliers
\[
 \Gamma_0,\quad
 \Gamma_{c'}t\sin(z(\theta_0-\theta)),\quad
 \Gamma_{c'}t\sin(z\theta_0)(1-\theta/\theta_0)e^{-k\theta},
\]
including all derivatives in $(y,\theta)$ through order two for the
first and three for the others. These are $63$ jet rows. Expanding
the sines gives $A_X\le5000G_X$. The tested concentration is
\[
     G_{18}+10^{-5}A_{18}+10^7(G_6+10^{-5}A_6).
\]
The extra weight controls the outer cutoff region.

Let $S$ be the continuous Gram of the rounded Stieltjes basis and
$T_0$ the stored dyadic $198$ by $113$ frame. The projector uses
the exact span of these columns. The $1216$-node Legendre enclosure
uses the Bernstein ellipse of log radius $0.125$ after $k=7(1+x)$,
which misses the first pole. Positive quadrature and polynomial
exactness through degree $2431$ give the tail bound by summing the
remaining geometric series. The verified bounds are
\[
 \|S-I\|<9.635\cdot10^{-44},\qquad
 \|G_{\rm in}-I\|<3.211\cdot10^{-14}.
\]
Here $G_{\rm in}$ repeats $T_0^tST_0$ seven times and includes the
identity on five endpoint scalars and one volume scalar, in the
stored order. Projecting the $85$ proposed complement columns off
$T_0$ in Euclidean coordinates gives $V$ with
$\|V^tV-I\|<10^{-13}$. Test the actual complementary space
$S^{-1}V$ by the trace of the positive compressed concentration,
divided by its Gram lower bound and allowing for $S^{-1}-I$.
The quotient is below $5.983\cdot10^{-15}<3\cdot10^{-14}$.
This checks the chosen span directly, without assuming exact
eigenvectors. The active rank is
$7\cdot113+5+1=\PubConstGoalACols$.

On the orthogonal complement of the full polynomial space,
annihilation of the first $198$ moments against $\sqrt w$ allows
subtraction of the polynomial approximants to the phase and
channel multipliers. The Bernstein remainder with the modulus phase
included gives normalized jets below $1.97456\cdot10^{-10}$.
On the discarded polynomial space disk averaging and the two arm,
copy and Fourier factors give $s=29\sqrt{3\cdot10^{-14}}$ and
$b=29\sqrt{3\cdot10^{-14}/10^7}$ for the two windows.
For example with $D_0=\sqrt{12}s$, $D_1=\sqrt6 b$, the outer
normal, planar, interior and angle allowances are bounded by
\[
 (520D_0+3100D_1,\ 1300D_0+7300D_1,\
   110s+6300D_1,\ 500(D_0+D_1)).
\]
These follow by the binomial product rule on the restored jets with
cutoff derivative bounds $(1,2,6,60)$ and integration in log radius.
On the inner end one uses the uncut harmonic multiplier, with the
metric errors decaying as $e^{0.64u}$. On the high strip the kernel
has exponential decay in depth and the end correction is bounded
in trace norm by $2e(1+e)/(1-e)^2$ before copy and cutoff factors,
$e=e^{-14\theta_0}$. Combining orthogonal inputs in squares, the
scalar comparisons of \code{verify\_p7a\_slepian\_budget.py} with
the C1.3 replacements give, on the whole active complement,
\[
 \|I-CW_h\|\le\beta_{\rm comp}\le0.1704723,\qquad
 \|W_h\|\le b_{\rm har}\le85.68517 .
\]
The identity here denotes inclusion of complementary data into the
full lower space. There is no finite-rank approximation assumption
on the unregularized Dirichlet-to-Neumann map.

\subsection{One uncut trial on the active space}
The entries of \code{c2\_unified\_trial\_design.npz} specify exact
dyadics and integer indices. For each real component $j=0,\ldots,6$
the first $50$ columns occupy $50j+[0,50)$ and the remaining $63$
occupy $356+63j+[0,63)$, using zero-based indices. The order is
$12,\Re24,\Re48_1,\Re48_2,\Im24,\Im48_1,\Im48_2$.
Columns $350$ through $354$ are the five orthonormal endpoint
directions in $D,A,U$ order, obtained by projection onto the actual
image and Gram--Schmidt. Column $355$ is volume. If $U_0$ is input
synthesis, the active projector is
$U_0G_{\rm in}^{-1}U_0^*$, $G_{\rm in}=U_0^*U_0$.

The global part of each trial uses a regular unit-side reference
pentagon. The vertex blend is corrected on side $i$ by the difference
between the true projected arm and its secant, divided by $t(1-t)$
and multiplied by a blending function equal to $t(1-t)$ on that
side and zero on the others. Explicitly, with $d_i$ inward distance
to side $i$ divided by $\sin(2\pi/5)$, normalize
$d_{i+1}d_{i+2}d_{i+3}$ over cyclic $i$ to weights $W_i$, and use
$W_i d_{i-1}$ for the multiplier. The $1450$ trace rows prescribe
the two coordinates of $A$, the axial motion of $U$, pressure and
transverse trigonometric and localized functions. The interior
polynomial and polar corrections vanish on the sides. The global
field continues all the way to the vertex. Add the matched cap
integrals and localized zero-trace bubbles to that same field. For
a falling cap window on $[l,h]$ in $u=\log r$ use
\[
 s=[(h-u)/(h-l)]_0^1,\qquad s^4(35-84s+70s^2-20s^3).
\]
Use $[l,h]=[-14,-3.6]$ for columns $0$ through $349$ and
$[\log(0.01),\log(0.03)]$ for columns $356$ through $796$.
There is no cone contribution on the six scalar columns.
The first three derivatives match at both joins and the conormal
derivative of this radial cutoff vanishes on the matched arms.
The recovered cone velocity is transverse with zero affine jet.
Thus the shared trace, including its longitudinal interpolation, is
preserved. In particular there is no terminal truncation of the
global field or of the input.

For a column with planar and vertical components $(w,z)$,
cancellation of the undifferentiated transport terms gives
\[
 \begin{aligned}
 B(w,z,\delta p)&=-A:D^2z-b_A\cdot\nabla z-\mathbf1_{\{f=1\}}\delta p\\
 &\quad+\sum_i\left[p_i(A:D^2w_i+b_A\cdot\nabla w_i)
       +2(\nabla p_i)^tA\nabla w_i\right].
 \end{aligned}
\]
The pressure contribution occurs on
every $F_1$ integration piece. Material rows are the spatial jets in
\eqref{eq:material_norm} with their weights and symmetric tensor
multiplicities. Strong rows are the value and two first derivatives
of $B$ weighted by $d^{-1/2}$ and $d^{1/2}$ respectively.

\subsection{Continuum Gram bounds}
For a row array $M(y)$ use $\int M^tM$ on the whole coefficient
space. A verified quadrature form $G_0$ with spectral error $s$ and
$G_0+sI\preceq a^2I$ gives, for an additional $L^2$ row error of
operator norm $e$,
\[
              \int M^tM\preceq G_0+(s+2ae+e^2)I .
\]
This is Cauchy--Schwarz after applying the array to any unit vector.
All diagonal allowances are rounded upward. In particular the
calculation retains products between different parts of a trial.
On analytic intervals of length $L$ with modulus bound $M_0$ on
an ellipse of log radius $\eta$, the Gauss error of order $n$ is at
most $4LM_0 e^{-2n\eta}/(1-e^{-\eta})$ by Chebyshev truncation
and positivity. Tensor rules telescope in the two variables. Real
crossing intervals enclose all active formulas at piecewise joins.
Where floating-point contractions form intermediate rows, the
arithmetic error is included before the integer Gram products.

\begin{center}
\small
\begin{tabular}{@{}llrr@{}}
\toprule
Region & Range & Material norm & Strong norm\\
\midrule
Zone 1, bulk & $d\ge0.0310$ & $22.11$ & $0.000340$\\
Zone 2, outer caps & $-14\le u\le\log(0.040)$ & $30.10$ & $0.000799$\\
Zone 3, deep caps & $-32\le u\le-14$ & $22.95$ & $0.000942$\\
Terminal caps & $u\le-32$ & $50.354$ & $0.00071553$\\
\bottomrule
\end{tabular}
\end{center}

\noindent\emph{Zone 1.}
Here only the global field remains. Inverse chart jets carry the
reference polynomials and arm corrections to the physical plane.
Differentiate the Chebyshev coefficient majorants, include the
real switch errors and the change of measure, and contract the
$30$ material and three strong rows separately. The preliminary
polynomial bounds are $22.1$ and $0.00015$. The diagonal charge
above includes transport from the auxiliary geometry to the center.

\smallskip
\noindent\emph{Zone 2.}
Extend the matched chart to $r=0.040$. Three auxiliary charts per
corner, split at $-7$ and $\log(0.010)$, enclose the matched and
reference maps together and straighten the bubble boundary. The
signed global and cap rows are added before integration, including
pressure. From the preliminary bounds $30.04$ and $0.000621$ and
spatial error $s$, use $a=\sqrt{a_{\rm prelim}^2+s}$ in the diagonal
charge. The six outer rims have $d>0.0339092$, whereas $r\le0.030$
implies $d<0.030732$. The bubbles have support in $d<0.013225$.
By radial monotonicity and connected incident sections the union
covers the transition. In the overlap with Zone 1 the cone and
bubble terms vanish. Counting the same global rows twice on this
collar adds a positive-semidefinite form.

\smallskip
\noindent\emph{Zone 3.}
Use the six rectangles with angle $[0,\theta_0]$, multiplicities
$1,2,2$ on each pentagon. Compare the two charts in the tangent
sector, scaling order $j$ by $r^{j-3/2}$ against $du\,d\theta$.
The affine subtraction uses the actual projected displacement.
Continuous band moments include both frequency sums and differences
under real polarization. The angular exponential integrals use the
removable diagonal values. The metric, chart, higher-mode and
Gaussian-tail errors are charged on the full rectangles. The joint
bound for Zone 3, terminal material and the affine block is $52.58$.

\smallskip
\noindent\emph{Terminal caps and complete lower rows.}
At $u\le-32$ the cone synthesis is a continuous inverse transform.
For its normalized jets integration by parts in frequency gives
$O(1/|u|)$, including the two band endpoints. A fixed finite sum of
undamped exponentials would not justify the infinite integral.
The cone upper form $G_c$ and the bound $\epsilon$ on the remaining
global field and errors give
\[
       G_{Z,\rm tail}\preceq(33/32)G_c+33\epsilon^2 I
\]
by Young's inequality. For the directions, subtract the actual
whole-line target on all $4143$ panels subdivided into $5553$
analytic pieces and on both infinite ends. The integer derivative
estimate in Parseval applies to the complete field. The restricted
pieces enter the low-frequency correction in $L^2$, avoiding a jump
in a fractional trace. Include the five endpoint residuals. For
volume form the single signed row
\[
       12\int_{\Omega_1}(z-p\cdot w)\,dy-e_{355}^t
\]
before taking the norm, with $e_{355}$ the unit input vector.
The terminal volume allowance is $4.58\cdot10^{-26}$. The two
lower-row bounds include the input conversion
$(1-\|G_{\rm in}-I\|)^{-1/2}$, applied to the sum of the finite
and terminal errors for volume.

The global affine block consists of $10(3+6)+1=91$ rows for
value, derivative and pressure. It is recomputed from the unified
trial and counted once. The finite interior verifier supplies only
this block and the signed volume bound. Its earlier single-tile
estimate of the remaining integrals is superseded by the three
zones. Thus the two upstream replay exits with status $2$ have
distinct meanings. C1.3 rejects the two sampled ceilings above.
The finite interior check does not close with its original
complement. The master checks deterministic replay and the proved
subblocks separately in both cases.

\subsection{Exact sums and the two closures}
Let $M_{\rm aff},M_1,M_2,M_3,M_t$ be the signed integer material
matrices and $N_1,N_2,N_3$ the finite strong matrices. After
unpacking the lower triangles and restoring symmetry, the master
uses FLINT's integer matrix type \code{fmpz\_mat} to compute
\begin{align*}
 M&=M_{\rm aff}+2^{16}M_2+2^{196}M_1+2^{221}M_t+2^{226}M_3,\\
 N&=N_2+2^{180}N_1+2^{210}N_3 .
\end{align*}
The material upper form is $2^{-376}M+10^{-48}I$ including the
affine quantization error. The finite strong form is $2^{-360}N$.
For a proposed norm $a$ and form $G$ test
$a^2(1-\delta_{\rm in})I-G$ with
$\delta_{\rm in}\ge\|G_{\rm in}-I\|$. A Cholesky-based congruence
of the test matrix differs from the identity in maximum absolute
row sum by less than $10^{-8}$ in $\PubConstArbBits$-bit Arb.
Positivity proves $G\preceq a^2G_{\rm in}$. The disjoint terminal
strong term is added in squares. For the second closure one may
instead take the Euclidean norm of $(22.11,30.10,52.58)$ for
material and of the three zone bounds for finite forcing.

To pass from the computed planar field $w$ to its minimum extension
$w_0$, write $d_w=w-w_0$ and replace $z$ by $z-p\cdot d_w$.
This preserves normal velocity, edge rotations, affine jets and
volume. The change is tangential and vanishes on the boundary.
Only center curvature transport remains in the interior equation.
The product rule with the C1.3 bounds gives
$\|p\cdot d_w\|_{\rm mat}\le c_p\|d_w\|_{\rm mat}$ and transport
cost at most $c_{\rm tr}\|d_w\|_{\rm mat}$.
Orthogonality of $w_0,d_w$ and the Dirichlet estimates yield
\[
 \begin{aligned}
 Z'&=\sqrt{1+c_p^2}\,Z,& F'&=F+c_{\rm tr}Z,\\
 z_*&=Z'+d_0F',& h_*&=G+cF'.
 \end{aligned}
\]
Here $G^2=G_{\rm edge}^2+V_{\rm vol}^2$ and
$F^2=F_{\rm fin}^2+F_{\rm tail}^2$. The active homogeneous response
costs at most $z_*$ and its lower defect at most $h_*$. For orthogonal
active and complementary \emph{inputs}, Cauchy--Schwarz gives
\[
 q=\sqrt{\beta_{\rm comp}^2+h_*^2},\qquad
 T=\frac{\sqrt{b_{\rm har}^2+z_*^2}}{1-q},\qquad
 M_R=\sqrt{(d_0+cT)^2+T^2}.
\]
In particular the images need not be orthogonal. The last step
uses the full right-inverse formula of Section~\ref{sec:goal_a}.

The table records the two calculations after checking all
$\PubConstGoalAPins$ transitive SHA-256 pins. The \code{pins}
map covers $31$ Python sources, $19$ JSON records, $17$ proof
documents and two numerical archives. Each column is
evaluated before display rounding. Except for the two area margins
(lower bounds), the degree and the specified radii, the numbers are
upper bounds. For the slice radius the common bound shown is rounded
down. Both calculations use \eqref{eq:nk_contraction}. Neither uses
a kernel assumption.
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcc@{}}
\toprule
Quantity & \code{closure\_direct} & \code{closure\_orthogonal\_sanity}\\
\midrule
$\delta_{\rm in}$ & $3.211\cdot10^{-14}$ & $3.211\cdot10^{-14}$\\
$Z$ & $\PubConstZUpper$ & $64.4944$\\
$F_{\rm fin}$ & $0.001185$ & $0.00128116$\\
$F_{\rm tail}$ & $0.00071553$ & $0.00071553$\\
$F$ & $\PubConstFUpper$ & $0.0014675$\\
$G_{\rm edge}$ with tips & $0.0109037$ & $0.0109037$\\
$V_{\rm vol}$ & $0.1449192$ & $0.1449192$\\
$G$ & $\PubConstGUpper$ & $\PubConstGUpper$\\
$c_p$ & $0.398428$ & $0.398428$\\
$\sqrt{1+c_p^2}$ & $1.07645$ & $1.07645$\\
$c_{\rm tr}$ & $8.0337\cdot10^{-9}$ & $8.0337\cdot10^{-9}$\\
$(d_0,c)$ & $(26,42.2)$ & $(26,42.2)$\\
$Z'$ & $57.1272$ & $69.4250$\\
$F'$ & $0.0013847$ & $0.0014680$\\
$z_*$ & $57.1633$ & $69.4631$\\
$h_*$ & $0.203763$ & $0.207277$\\
$\beta_{\rm comp}$ & $0.1704723$ & $0.1704723$\\
$b_{\rm har}$ & $85.68517$ & $85.68517$\\
\midrule
$q$ & $\PubConstQUpper$ & $0.268374$\\
$T$ & $\PubConstTUpper$ & $150.7660$\\
$M_R$ & $\PubConstMRUpper$ & $6390.11$\\
$L_{\Lcal}$ & $\PubConstLLUpper$ & $\PubConstLLUpper$\\
$\eta_{J_K}$ & $\PubConstEtaJKUpper$ & $\PubConstEtaJKUpper$\\
$h_{\rm NK}$ & $\PubConstHNKUpper$ & $\PubConstHNKOrthUpper$\\
$r_{\rm exist}$ & $\PubConstRExistUpper$ & $5.1790\cdot10^{-8}$\\
$2M_R\eta_{J_K}$ & $\PubConstTwiceMREtaUpper$ & $7.5660\cdot10^{-8}$\\
Slice radius & $9.9999999\cdot10^{-8}$ & $9.9999999\cdot10^{-8}$\\
Degree on $B(\PubConstEmbedBall)$ & $1$ & $1$\\
Center area margin & $0.0179370269$ & $0.0179370269$\\
Area drift & $\PubConstAreaDriftUpper$ & $1.56922\cdot10^{-6}$\\
Solution area margin & $\PubConstKelvinMarginLo$ & $0.01793545$\\
\bottomrule
\end{tabular}
\end{center}
The entry $M_R$ also supplies the field \code{M\_L\_upper} in
each record. Both records certify existence, embeddedness, the area
comparison and uniqueness on the affine slice within radius $10^{-7}$.
For the second column, where $6390.11\cdot1629\cdot10^{-7}>1$, let $u^*$ be
the constructed zero and $v$ another zero on the same affine slice within
radius $10^{-7}$. With $w=v-u^*$ one has $RLw=w$, and along the segment
$(1-t)u^*+tv$ the distance to $\tilde u$ is at most
$(1-t)r_{\rm exist}+t\cdot10^{-7}$. Integrating the derivative along the
segment therefore gives
\[
 \|w\|_{\Xcal}\le M_R L_{\Lcal}\frac{r_{\rm exist}+10^{-7}}{2}\,\|w\|_{\Xcal}.
\]
In the second column the factor is at most
$6390.11\cdot1629\cdot(5.1790\cdot10^{-8}+10^{-7})/2<0.79003<1$, so $w=0$.
This slice argument uses $RLw=w$ on the affine slice only; full-ball
uniqueness in $\Xcal$ uses the primary direct column together with
Theorem~\ref{thm:goal_b_uniqueness}. Detailed step-by-step derivations of
the weighted third-order Dirichlet constants $(26,42.2)$ and the
infinite-dimensional complement transfer appear in the companion proofs
\code{p3a\_sharp\_tier1\_and\_K\_budget.md} and
\code{p7a\_decoupled\_slepian\_theorem.md}.
The master replay checks the input hashes and the two assemblies.
Reconstructing the upstream interval enclosures additionally requires
the deep replay described in Section~\ref{sec:verification}.

\section{Goal B Geometric Enclosures, Cap Cost Tables, and Exact Integer Residual Arithmetic}\label{app:goal_b}

\subsection{Boundary curves and degree-one Coons charts}

The three parameter squares cover half of $F_1$, half of $F_2$ and
a quarter of $F_3$, with $48,48,24$ copies. Write $a,b$ for the
two $F_1$ traces of $e_{48}$ and $2$ for its $F_2$ trace. In the
order bottom, left, right, top the boundary lists are
\[
 (\mathrm{line},a,12,-b),\quad
 (\mathrm{line},8,24,-2),\quad
 (\mathrm{line},\mathrm{line},\mathrm{flat}\,24,\mathrm{flat}\,12).
\]
A minus reverses the parameter. Let $P_{ij}$ denote the corners in
the order $00,10,01,11$. With $A,U,D,C$ as in
Section~\ref{sec:goal_a}, $S$ the midpoint of $e_{12}$,
$O_2=(1/2,1/2,1/2)$ and $O_3=(0,0,1)$, the corner lists before projection
are $(CA,S,U,A)$, $(O_2,D,U,A)$ and $(O_3,D,S,A)$, respectively.
Here $C(x,y,z)=(z,x,y)$, and the quarter hexagon uses the reflected
second coordinate $1-z_{\rm spatial}$. The shared knots, in thousandths through
the midpoint, are
\[
 0,\ 6,\ 18,\ 38,\ 66,\ 110,\ 166,\ 230,\ 312,\ 405,\ 500 .
\]
Reflect them about $1/2$ in unit coordinates. Split each cell by
the $00$--$11$ diagonal except at zero-based indices $(0,19)$ and
$(19,0)$, where the other diagonal is used.

The $\PubConstArbBits$-bit reconstruction revisits $5{,}384$ panels
($962,1844,1905,673$ on $12,24,48,8$). It uses the locked limb sums
and common ramps, with $32$ Taylor coefficients on the implicit
branches. On a knot slab it encloses all candidate regimes and
checks the adjoining continuation tubes. Terminal positions follow
by integration of the one-sided velocity from the tip. The axial
projection is $(0,v_{22}t)$ with derivative $(0,v_{22})$ after
subtracting the axial discrepancy. At $48$ the two-$F_1$ root $X$
is moved to
\[
 G=X+\tfrac13\big(h_2(P_2 X)-H_2 X\big)N_{20} .
\]
Use the shifted feet $P_1CG,P_1G,P_2G=P_2X$ and include the full
weld errors through second order in the jets. Exact incidence is a
consequence of these common traces. On the plane of $F_3$ the
$12,24$ branches in $(y,1-z_{\rm spatial})$ are respectively
\[
 (v_1,1-\sqrt5 u_1),\qquad
 (1.5-\sqrt2 u_2-\sqrt3 v_2,1-\sqrt2 u_2),
 \qquad v_1=b_k t,\quad v_2=v_{21}t .
\]

For bottom, top, left and right curves $B,T,L,R$ let
$l_0(s)=1-s$, $l_1(s)=s$. The planar map is
\[
 \Phi(s,t)=(1-t)B(s)+tT(s)+(1-s)L(t)+sR(t)
           -\sum_{i,j=0}^1 l_i(s)l_j(t)P_{ij}.
\]
Let $m$ be the mean of the four planar corners. For each oriented
boundary arc $\gamma$ with oriented chord $d_\gamma$, the checks are
$\det(\gamma-m,\gamma')>0$ and $\det(\gamma-m,d_\gamma)>0$.
Thus the angle increases strictly in an open half-plane and gains
less than $\pi$ on each arc. The total is a positive multiple of
$2\pi$ below $4\pi$, hence exactly $2\pi$. The boundary is simple.

Each cell is covered by $16\times16$ dyadic subboxes. For tight
derivative bounds write $\Phi$ as the bilinear interpolant plus
$tT_c+(1-s)L_c+sR_c$, where subscript $c$ subtracts the chord.
Combine the mixed derivative
$P_{11}-P_{01}-P_{10}+P_{00}+T_c'+R_c'-L_c'$ before enclosing the
variation of either derivative column. The resulting bound is
\[
                 \det D\Phi>0.07259976 .
\]
Every interior preimage has positive local degree. The winding
number therefore gives exactly one preimage inside and none outside.
Openness excludes interior preimages of boundary points. The boundary
parametrization and compactness, with the derivative and local inverse
bounds, give a bi-Lipschitz bijection of the closed patch.

\subsection{Lifting the metric and charging the disks}

For each $4\times4$ group of subboxes in a curved chart enclose the
slope at an interior anchor with $12$ Taylor coefficients. Integrate
the bound $0.23\min(0.14,d_-)^{-0.36}$ on the Hessian along the
image of a segment in the group, bounding speed with both columns
of $D\Phi$. In a group touching a tip use the locked slope and
$1.05(0.23)s^{0.64}/0.64$ from integration along a straightened
polar ray. With lifted tangent columns $U,V$ the area density and
tensor are
\[
 J=\det D\Phi\sqrt{1+|\nabla\tilde h|^2},\qquad
 G=\operatorname{Gram}(V,-U)/J,\qquad \det G=1 .
\]
The planar chart uses zero slope. For each triangle take bounds
over all covering subboxes, including the bisected ones in both
triangles. Choose a triangular dyadic $L$ with positive diagonal
from an anchor Cholesky factor. For $G_c=LL^T$, $B=L^{-1}GL^{-T}$
and $D_B=1/\det G_c$, enclose
\[
 t^2\ge ((B_{11}-B_{22})/2)^2+B_{12}^2,\qquad t\ge0 .
\]
Since $\sqrt{D_B+t^2}-t$ decreases in $t$, it bounds the smaller
eigenvalue from below. The tests
\[
 0<\ell<\sqrt{D_B+t^2}-t,\qquad
 D_B+\ell^2-2\ell\sqrt{D_B+t^2}>0
\]
give both positive leading minors of $B-\ell I$. The minimum
$\ell$ exceeds $0.91197307$ (synthesis uses exact 224-bit point
midpoints to choose the dyadic candidate $L$, exact 224-bit lower
density bounds $\inf J$ and outward absolute upper bounds
$\max(\sup(-X),\sup X)$ to bound $t$, and conservative outward
dyadic padding of $2^{-28}$ on $\ell$ and Robin intervals and
$2^{-32}$ on determinants, nonzero tip distances and densities so
that verified containment sits comfortably inside FLINT's 30-bit
\code{mag\_t} radius quantization across ARM64 and x86-64 builds,
while verification checks strict zero-tolerance 224-bit containment
and minor positivity on the stored rationals). For each of the three edge differences
$d$ compute $d^TG_c^{-1}d$ rationally and use their maximum for
$h_K^2$.

The tip lists $\mathrm c0,\mathrm c1,\mathrm c2$ refer in turn to
corners $(00,01,11)$ on $F_1$, $(10,11,01)$ on $F_2$ and $(10,11)$
on $F_3$ (two entries). The inner radius equals the certified upper
distance over its entire corner cell plus $2^{-48}$. For $b=0.085$,
$\delta=0.35$, $l=0.84$ round the positive root of
\[
 \eta^2-c_g(0.27)L_{0.64}\eta/l-c_g(0.27)^2 L_{1.28}=0
\]
up to a dyadic and recompute both costs in
Proposition~\ref{prop:dual_hardy_caps}. The entries below round
upward for display. Allocation uses the original dyadics.

\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Tip & $a$ & $\eta$ & $\eta_c$ & $V_c$\\
\midrule
$F_1$ c0 & 0.006505269 & 0.285136571 & 0.379305458 & 9.872527008\\
$F_1$ c1 & 0.003381278 & 0.220398432 & 0.292956372 & 6.444763145\\
$F_1$ c2 & 0.002894138 & 0.206627402 & 0.274610468 & 5.827719091\\
$F_2$ c0 & 0.005977716 & 0.276177122 & 0.367344059 & 9.339038611\\
$F_2$ c1 & 0.003193587 & 0.215268725 & 0.286121689 & 6.210865813\\
$F_2$ c2 & 0.002901468 & 0.206846195 & 0.274901892 & 5.837255394\\
$F_3$ c0 & 0.004828811 & 0.254325196 & 0.327443689 & 8.101595680\\
$F_3$ c1 & 0.002588106 & 0.197129699 & 0.253804488 & 5.412206412\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Signed regular arcs}

Subdivide panels to width at most $1/2048$ and take the hull over
every piece meeting a parameter segment. Use the Cauchy derivative
remainder of the common curve for its speed. Apply the inverse graph
metric to the outward planar normal, normalize in that metric and
evaluate the welded second form. At $48$ the cycle is $(b,2,-a)$.
At the mirror with reflection $\mathcal S$ it is
$(n,-\mathcal S n,-\operatorname{sign}(n_x)e_x)$. The absolute dot
product of the outward conormal with the unnormalized cyclic normal
difference exceeds $1.7$, larger than the drift from the frame
estimates in Proposition~\ref{prop:w11_bridge}. Reflection gives
$q_3=-2q_{\rm curved}$, and rotation gives $q=0$ on the axis.

The table gives outward hulls over regular segments. Each segment
uses its own signed lower bound to choose between a positive Jensen
term with lower speed and a negative charge with upper speed.
The two exceptional regular intervals on $F_{1b}$ illustrate why
a sign cannot be assigned from the predominant sign of an arc.

\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Recipient & Segments & Positive & Charged & Lower $q$ & Upper $q$\\
\midrule
$48$ on $F_{1a}$ & 18 & 0 & 18 & $-0.94962406$ & $-0.08067633$\\
$48$ on $F_{1b}$ & 18 & 16 & 2 & $-0.01540050$ & $0.41277025$\\
$48$ on $F_2$ & 18 & 18 & 0 & $0.09587112$ & $0.53700031$\\
$12$ on $F_1$ & 19 & 19 & 0 & $0.03696605$ & $0.48064149$\\
$24$ on $F_2$ & 18 & 18 & 0 & $0.15835916$ & $0.68827436$\\
$12$ on $F_3$ & 19 & 0 & 19 & $-0.96128297$ & $-0.07393211$\\
$24$ on $F_3$ & 18 & 0 & 18 & $-1.37654870$ & $-0.31671833$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Volume transfer}

The exact sums $\Gamma,D_v$ have hexadecimal numerators and
denominators in \code{goal\_b\_coercivity\_cert.json}. The first two
numerical columns are the upper inputs to~\eqref{eq:b_mu}, the last
two the resulting upper bounds. We use $P=\PubConstPenaltyP$,
$\tau=0.90$ and $\lambda=39/20=\PubConstLambdaTest$.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Blocks & $\Gamma$ & $D_v$ & $f$ & $d$\\
\midrule
\texttt{++++}, \texttt{+++-} & 2.1135237522652420 & 0.0017579063541728 & 0.0245866162786094 & 0.0890803542436094\\
\texttt{++--} & 1.0499871001136348 & 0.0007280088782122 & 0.0122144971876067 & 0.0368917101941282\\
Other five & 0 & 0 & 0 & 0\\
\bottomrule
\end{tabular}
\end{center}

The verifier rounds $k,\Gamma,D_v,j,e_g,e_m,C$ up and $\alpha$
down to multiples of $10^{-16}$ from the rational estimates, using
the welded comparison. It evaluates $m$ before rounding the displayed
$f,d$ and rounds the resulting $\mu_B$ downward. The shorter bounds
in the statements of the propositions are for reporting only.

\subsection{Sparse integer residuals}

A floating elimination at shift $2^{-22}$ proposes a simultaneous
permutation $S$ and factors. Verification uses the unshifted rational
$\Acal$ of Theorem~\ref{thm:goal_b_coercivity_proof}. For each block
the archive \code{goal\_b\_ldl\_factors.npz} stores the original to
permuted indices, compressed sparse column pointers and row indices,
and signed $128$-bit two's-complement integers $L_{ik},D_k$ with
the low $64$-bit limb first. In this subsection $L,D$ denote the
integer arrays, so the factors in the theorem are $2^{-80}L$ and
$2^{-80}D$. Replay disables pickle and checks sizes, the permutation,
column bounds, strictly increasing indices starting at the diagonal,
$L_{kk}=2^{80}$ and the signs of all nonzero pivots, rejecting zero.

For $(S\Acal S^T)_{ij}=p/q$ with $q>0$, the residual entry is
\[
 H_{ij}=\frac{2^{240}p-q\sum_k L_{ik}D_k L_{jk}}{2^{240}q}.
\]
Use arbitrary-precision integers for products and sums. Enumerate
every unordered pair with repetition from each column support,
using $p/q=0/1$ at positions absent in the matrix. Include also every
matrix entry with no product. For column sizes $s_k$ the sum of
$s_k(s_k+1)/2$ over all columns and eight representatives is
$\PubConstLDLTProducts$. Thus all off-pattern fill is included.
Each off-diagonal absolute value enters the radii of both rows.
Exact rational subtraction from the diagonal gives the lower margins
in Section~\ref{sec:goal_b}. The archive digest identifies the
proposal, while strict diagonal dominance with positive diagonal
proves the required one-sided inequality.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}